\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{xcolor}

\makeatletter
\newcommand{\FloatBarrier}{\ifx\@deferlist\@empty\else\clearpage\fi}
\makeatother
\usepackage{fancyhdr}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=teal!70!black,urlcolor=blue!60!black,
  pdftitle={Exact Spectral Transfer Kernels and an Intrinsic Entropy-Precision Frontier in Modular Crossed-Product Observer Algebras},
  pdfauthor={Whetstone Math},
  pdfsubject={Mathematical Physics; Operator Algebras; Quantum Information Geometry; Semiclassical Quantum Gravity},
  pdfkeywords={modular crossed product, Type III1 factor, Type II1 factor, Araki relative entropy, Bogoliubov-Kubo-Mori metric, quantum clocks, observer algebras, de Sitter entropy, Lean 4},
  pdfcreator={LaTeX},
  pdfproducer={pdfTeX}
]{hyperref}
\usepackage{microtype}

\pdftrailerid{}
\numberwithin{equation}{section}

\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\thepage}%
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Dom}{\operatorname{Dom}}

\newcommand{\id}{\mathbf{1}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}

\newcommand{\fT}{\mathfrak{T}}
\newcommand{\fE}{\mathfrak{E}}
\newcommand{\sT}{\mathscr{T}}
\newcommand{\lPl}{\ell_{\mathrm{Pl}}}
\newcommand{\Shor}{S_{\mathrm{hor}}}
\newcommand{\EC}{E_C}

\title{\bfseries Exact Spectral Transfer Kernels and an Intrinsic\\
Entropy--Precision Frontier in Modular\\
Crossed-Product Observer Algebras}

\author{Whetstone Math\\
{\small Independent Research Group}\\
\texttt{\small whetstone@outside-context.dev}}
\date{December 2026}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
Dressing a $\sigma$-finite von Neumann algebra with a positive-energy quantum clock via
Takesaki's modular crossed product yields a finite observer algebra $\widehat{\cM}$ with
normalized trace---the Chandrasekaran--Longo--Penington--Witten (CLPW) Type~$\mathrm{II}_1$
algebra of a de~Sitter static patch when the matter algebra is Type~$\mathrm{III}_1$. We
develop a non-asymptotic theory of second-order Araki relative-entropy information geometry
on $\widehat{\cM}$ for arbitrary normal clock states, without boundedness, invertibility,
smoothness, or finite-entropy hypotheses.

In Part~I, we show that a finite-energy clock acts as a spectral filter governing two
\emph{distinct} second-order problems around the intrinsic matter Bogoliubov--Kubo--Mori (BKM)
metric $g_{\mathrm{BKM}}$ (measuring relative-entropy curvature accuracy rather than
operational SLD/Bures Cram\'er--Rao estimation error): in the forward product lift,
factorized perturbations contract the observed Hessian strictly below $g_{\mathrm{BKM}}$ via
an explicit transfer kernel $K_{\rho_C}(s)$, whereas in the separate reverse
$\cE_+^*$-constrained problem, tangent-level minimum-BKM lifting over all tangents reproducing
the dressed matter response pushes the minimal cost strictly above $g_{\mathrm{BKM}}$ to a
dual kernel $K_P^{\mathrm{opt}}(s)$ with an exact feasibility criterion and matching
inverse-square lower bounds in mean clock energy. In Part~II, we solve the unrestricted
variational clock-optimization problem natively inside $(\widehat{\cM},\tau)$ using the
tracial entropy deficit $\Delta S = \EC - H(P)$: this yields a genuinely KL-controlled sharp
fixed-frequency $\sqrt{\Delta S}$ local ceiling near the tracial state and determines the
exact unrestricted high-accuracy leading asymptotics over \emph{all} normal clocks on
$L^2(\R_+)$,
$\lim_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{prod}}(\varepsilon;y)=\sqrt{J_* A_y}$
and $\lim_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{opt}}(\varepsilon;y)=\sqrt{J_* B_y}$,
where the leading $\varepsilon^{-1/2}$ term is mean-energy-driven and inherits the classical
half-line Dirichlet Airy constant $J_* = \frac{16}{27}|a_1|^3$. Supporting technical tools
include a non-dominated strong-BKM second-order limit, an unbounded affiliated-observable
extension, and a bounded unitary obstruction. A companion Lean~4 package machine-checks
auxiliary scalar, convexity, and Bochner-integral inequalities; all operator-algebraic
crossed-product, Tomita--Takesaki, and variational compactness proofs are established
analytically in the text.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

\subsection{Motivation and Physical Picture}
\label{sec:motivation}

In relativistic quantum field theory, the local algebra $\cM$ of observables inside a causally
complete spacetime subregion is generically a hyperfinite Type~$\mathrm{III}_1$ von Neumann
factor, possessing neither a semifinite trace nor intrinsic density operators. As established by
Witten~\cite{Witten2022,Witten2023} and Chandrasekaran, Longo, Penington, and
Witten~(CLPW)~\cite{CLPW2023} (and extended to black holes and general subregions
in~\cite{CPW2022,JSS2023,KLS2023}), dressing $\cM$ to an observer's positive-energy clock via
Takesaki's modular crossed product~\cite{Takesaki1973,Haagerup1978} and compressing onto
non-negative clock energy yields a finite Type~$\mathrm{II}_1$ observer algebra
\begin{equation}
  \widehat{\cM} \;:=\; e_+\big(\cM \rtimes_{\sigma^\omega} \R\big)e_+,
  \qquad e_+ := \id_{[0,\infty)}(x),
  \label{eq:intro_Mhat}
\end{equation}
carrying a canonical normalized trace $\tau(\id) = 1$ and renormalized von Neumann entropies
$S_\tau(\Phi) = -\tau(\hat\rho\ln\hat\rho) \in [-\infty, 0]$ that match generalized entropy up
to an additive state-independent constant.

Whereas \emph{first-order} variations of generalized entropy govern the semiclassical Einstein
equation and entanglement equilibrium~\cite{Jacobson2016,CGM2016,JSS2023}, \emph{second-order}
variations of Araki's relative entropy~\cite{Araki1976,Araki1977} define the
Bogoliubov--Kubo--Mori (BKM) quantum Fisher metric
\begin{equation}
  g_{\mathrm{BKM}}(y) \;=\; \int_{\R} K_{\mathrm{BKM}}(s)\, d\mu_y(s),
  \qquad K_{\mathrm{BKM}}(s) \;:=\; \frac{s}{e^s - 1},
  \label{eq:intro_gBKM}
\end{equation}
which is dual in holography and semiclassical gravity to gravitational canonical
energy~\cite{HollandsWald2013,LashkariVanRaamsdonk2016} and governs local modular susceptibility
in QFT~\cite{Chatterjee2026}. Throughout this paper, ``precision'' or ``accuracy'' refers
strictly to fractional proximity to this BKM relative-entropy curvature $g_{\mathrm{BKM}}(y)$,
rather than operational parameter-estimation precision in the quantum Cram\'er--Rao sense: on
arbitrary (including Type~$\mathrm{III}$) von Neumann algebras, Fr\"ob and
Much~\cite{FrobMuch2026} establish the sharp operational quantum Cram\'er--Rao bound via the
SLD (Bures) quantum Fisher information $g_{\mathrm{SLD}}$, which is the minimal Petz monotone
metric and lies strictly below $g_{\mathrm{BKM}}$ on noncentralizer directions
($g_{\mathrm{SLD}}(y) < g_{\mathrm{BKM}}(y)$, Proposition~\ref{prop:petz_and_deficit}(1));
BKM departure is therefore a well-defined geometric curvature criterion, not automatically a
bound on optimal measurement variance. Physically, a disturbance that shifts the matter modular energy
by~$s$ must be compensated by the observer's clock shifting by~$s$, so the observer resolves the
excitation only to the extent that the clock wavefunction overlaps with its $s$-translate. A
perfect clock would require a flat energy distribution of infinite mean energy; any realistic
clock on $L^2(\R_+)$ has an energy floor at $x = 0$ and acts as a non-trivial spectral
filter on the matter BKM metric.

This paper develops a non-asymptotic theory of second-order relative-entropy information
geometry on $\widehat{\cM}$ for \emph{every} $\sigma$-finite von Neumann algebra $\cM$ in
standard form and \emph{every} normal clock state $\rho_C$ on $L^2(\R_+)$, without boundedness,
invertibility, smoothness, or finite-entropy restrictions on the clock energy density
$P \in L^1(\R_+)$. Two complementary questions organize the analysis:
\begin{enumerate}
  \item \textbf{Forward spectral transfer vs.\ reverse minimum-BKM tangent lifting:} For a
    general normal clock $\rho_C$, what is the second-order transfer kernel $K_{\rho_C}(s)$ for
    forward factorized perturbations, and---as a distinct reverse-DPI variational problem---what
    is the minimum relative-entropy cost $H_P^{\mathrm{opt}}(y)$ over all arbitrarily entangled
    tangents on $\widehat{\cM}$ that reproduce the dressed matter response on $\cE_+(\cM)$?
  \item \textbf{Intrinsic CLPW entropy--precision trade-off:} Because our operator-algebraic
    kernel formulas hold for arbitrary $\sigma$-finite von Neumann algebras in the $G_N \to 0$
    crossed-product regime, invoking an external horizon-size scale $\Shor$ to penalize clock
    energy would introduce gravitational backreaction only by hand. Inside the CLPW
    Type~$\mathrm{II}_1$ de~Sitter algebra~\cite{CLPW2023}, however, the maximum-entropy
    tracial state $\Phi_{\mathrm{eq}}$ is empty de~Sitter with thermal Gibbs clock
    $P_{\mathrm{eq}}(x) = e^{-x}\id_{x\ge 0}$ (in $\beta_{\mathrm{dS}} = 1$ units,
    \cite[eq.~(2.13)]{CLPW2023}, with $S_{\max} = S_\tau(\id) = 0$). For a general $(\cM,\omega)$,
    any clock state $\rho_C$ incurs an intrinsic tracial entropy deficit relative to $\tau_\omega$:
    \begin{equation}
      \begin{aligned}
        \Delta S(\rho_C) &\;:=\; S_{\max} - S_\tau(\Phi_0) \;=\; -S_\tau(\Phi_0) \\
        &\;=\; D_{\mathrm{KL}}(P \| P_{\mathrm{eq}})
        \;=\; \int_0^\infty P(x)\ln\!\big(e^x P(x)\big)\,dx \;\in\; [0, \infty],
      \end{aligned}
      \label{eq:intro_DeltaS}
    \end{equation}
    which equals minus eq.~(3.17) of~\cite{CLPW2023} when $(\cM, \omega)$ is instantiated as
    the de~Sitter static-patch algebra in the Bunch--Davies vacuum ($\Phi = \Psi_{\mathrm{dS}}$,
    $x = -x_{\mathrm{CLPW}} \ge 0$, where $S_\tau(\Phi_0) = -D_{\mathrm{KL}}(P\|P_{\mathrm{eq}})$
    holds without slow-variation approximation). In the $G_N \to 0$ crossed-product regime,
    $\Delta S(\rho_C)$ is an $O(1)$ algebra-intrinsic tracial bookkeeping quantity rather than a
    dynamical gravitational backreaction effect, and it depends only on the energy density~$P$
    (hence is blind to mixed-clock dephasing at fixed~$P$; Remark~\ref{rem:mixed_zero_deficit}).
    What is the sharp trade-off between $\Delta S(\rho_C)$ and fractional BKM curvature departure
    from $g_{\mathrm{BKM}}(y)$---separating the genuinely KL-controlled near-tracial regime
    ($\Delta S \to 0^+$) from the mean-energy-driven high-accuracy regime ($\varepsilon \downarrow 0$,
    where $\Delta S = \EC - H(P)$ is dominated by $\EC$)?
\end{enumerate}

Answering both questions for arbitrary normal clocks requires working directly in
$L^1(\cN_q, \tau)$ without two-sided operator-order domination: the reference density
$D = e^x P(x)$ on the support corner $\cN_q = q\widehat{\cM}q$ ($q = \id_{\{P>0\}}$) can vanish
on sets of positive measure, grow unboundedly at large $x$, and even carry infinite entropy
deficit ($S_\tau(\Phi_0) = -\infty$, e.g.\ for $P(x) = (1+x)^{-2}$). Even at $P_{\mathrm{eq}}$,
where $D = \id$ and $\Delta S(P_{\mathrm{eq}}) = 0$, a bounded unitary matter excitation can
yield $S_{\widehat{\cM}} = +\infty$ for all small $\epsilon \neq 0$
(Theorem~\ref{thm:unitary_obstruction}).

\subsection{Overview of Results and Structural Spine}
\label{sec:main_results}

To keep the operator-algebraic kernel theory clearly separated from the variational clock
frontier and technical domain extensions, the paper is organized into two main parts followed
by supporting boundary extensions (plus discussion in Section~\ref{sec:discussion} and
verification appendices). All results hold for any $\sigma$-finite von Neumann algebra $\cM$ in
standard form with faithful normal state $\omega$, any normal clock state $\rho_C$ on
$L^2(\R_+)$, and any centered noncentralizer matter direction
$y \in \cM_{\mathrm{sa}} \setminus \cM_\omega$ (inducing the predual tangent
$\dot\varphi_y(b) := \langle\Omega, (JyJ)b\Omega\rangle$):

\paragraph{Part~I: Operator-Algebraic BKM Geometry and Exact Spectral Transfer Kernels
(Sections~\ref{sec:setup}--\ref{sec:correlated_entanglement}).}
\begin{enumerate}
  \item \textbf{Non-dominated strong-BKM limit (Section~\ref{sec:setup},
    Theorem~\ref{thm:nondom_limit}).} As the analytical foundation, we construct the
    complete real Hilbert space $(\fT_D, Q_D^{1/2})$ of finite-BKM $L^1$ tangents around an
    arbitrary faithful density $D = e^x P(x) \in L^1(\cN_q,\tau)_+$ and prove weak lower
    semicontinuity together with a Peano second-order limit under strong $\fT_D$-convergence,
    requiring no operator-order domination of the state path.
  \item \textbf{Forward factorized transfer kernel and harmonic-divergence deficit
    (Section~\ref{sec:factorized}, Theorem~\ref{thm:factorized_hessian},
    Proposition~\ref{prop:petz_and_deficit}).} For factorized perturbations
    $\varphi_\epsilon \otimes \rho_C$, the crossed-product relative entropy is $C^{2,1}$ with
    uniform cubic remainder $\le \frac{4}{3}\|y\|_\infty^3|\epsilon|^3$, second derivative
    $H_{\rho_C}(y) = \int_{\R} K_{\rho_C}(s)\,d\mu_y(s) < g_{\mathrm{BKM}}(y)$, and a
    harmonic-divergence deficit representation yielding the profile-independent lower bound
    $\varepsilon_P(s) \ge c(|s|)/(\EC + |s|/2)^2$.
  \item \textbf{Correlated geometry and reverse minimum-BKM tangent lifting
    (Section~\ref{sec:correlated_entanglement}, Theorems~\ref{thm:correlated_3x3}
    and~\ref{thm:optimal_recovery}, Proposition~\ref{prop:commutant_cloaking}).} Via a unitary
    $L^2$-implementation $W$, we contrast fixing the unobserved kinematical marginal (which
    permits Schur depression and commutant invariance) against enforcing the observed
    dressed-matter response $\tau(\eta\,\cE_+(b)) = \dot\varphi_y(b)$---a separate constrained
    problem for which factorized tangents are infeasible (Remark~\ref{rem:factorized_infeasible}).
    Minimizing $Q_D(\eta)$ over all tangents $\eta \in \fT_D$ yields the exact dual infimum
    $H_P^{\mathrm{opt}}(y) = \int_{\R} K_P^{\mathrm{opt}}(s)\,d\mu_y(s) > g_{\mathrm{BKM}}(y)$
    (feasible iff finite, with tangent-level Araki--Gibbs attainment) and a matching
    Chernoff--Young $1/\EC^2$ lower bound on $\Delta_P^{\mathrm{opt}}(s)$.
\end{enumerate}

\paragraph{Part~II: Unrestricted Variational Clock Optimization and Intrinsic Entropy-Deficit
Frontier (Section~\ref{sec:clpw_frontier}).}
\begin{enumerate}
  \setcounter{enumi}{3}
  \item \textbf{Pythagorean ceiling, near-tracial slope, and unrestricted sharp Airy
    asymptotics (Theorems~\ref{thm:clpw_pythagorean_pinning}, \ref{thm:clpw_frontier},
    and~\ref{thm:sharp_unrestricted_airy}, Proposition~\ref{prop:airy_optimizer}).}
    Measuring clock cost inside $(\widehat{\cM},\tau)$ by
    $\Delta S(\rho_C) = D_{\mathrm{KL}}(P\|P_{\mathrm{eq}}) = \EC - H(P)$ gives automatic
    finite energy, the Pythagorean bound $\Delta S \ge \phi(\EC)$, the genuinely KL-controlled
    sharp fixed-frequency near-empty-de~Sitter local upper slope
    $\sqrt{(e^{|s|}-1)/2}\,\sqrt{\Delta S}$ (with Remark~\ref{rem:mixed_zero_deficit} noting
    that $\Delta S$ is insensitive to mixed-clock dephasing), and non-asymptotic two-sided
    high-accuracy bounds. The principal variational advance is
    Theorem~\ref{thm:sharp_unrestricted_airy}, which removes all smoothness and fixed-shape
    assumptions to prove the \emph{exact unrestricted leading asymptotics} over all normal
    clocks on $L^2(\R_+)$:
    $\lim_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{prod}}(\varepsilon;y)=\sqrt{J_* A_y}$
    and $\lim_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{opt}}(\varepsilon;y)=\sqrt{J_* B_y}$,
    with $J_* = \frac{16}{27}|a_1|^3$ attained asymptotically by Airy and Airy--Gamma-$3$
    mixtures. Because $\Delta S = \EC - H(P)$ with $H(P) \le 1 + \ln \EC$, this leading
    $\varepsilon^{-1/2}$ law is mean-energy-driven (identical leading constants for
    $\Delta S_{\min}$ and $E_{C,\min}$, inheriting the classical half-line Airy constant $J_*$);
    the new content lies in lifting that bound to both nonlocal crossed-product BKM functionals
    over unrestricted normal clocks via tightness, one-sided mollification, Fatou's lemma, and
    exponential-tail mixtures.
\end{enumerate}

\paragraph{Supporting Domain Extensions (Section~\ref{sec:unbounded}).}
\begin{enumerate}
  \setcounter{enumi}{4}
  \item \textbf{Unbounded affiliated observables and unitary obstruction
    (Theorems~\ref{thm:unbounded_completion} and~\ref{thm:unitary_obstruction}).} As
    supporting technical boundary checks for Part~I, we construct the inside-$\cH$ completion
    $\cH_{\mathrm{BKM}}(\cM, \omega) = \cH_J \ominus \R\Omega$ realizing factorized transfer
    along $\tanh(\epsilon Y)$ for all centered affiliated $Y$ with $\Omega \in \Dom(Y)$, and
    exhibit a bounded block-triple unitary generator with finite tangent norm $Q_D(\eta_U) < \infty$
    yet $S_{\widehat{\cM}} = +\infty$ for all small $\epsilon \neq 0$, establishing sharpness of
    the strong-$\fT_D$ convergence hypothesis in Theorem~\ref{thm:nondom_limit}(2).
\end{enumerate}

\subsection{Relation to Prior Work, Especially Faulkner--Speranza (2024)}
\label{sec:prior_work}

Our analysis connects three lines of research in operator-algebraic quantum gravity and quantum
information geometry. Because the closest prior results appear in Section~5 of Faulkner and
Speranza~\cite{FaulknerSperanza2024}, we first make the relationship to that paper completely
explicit.

\paragraph{Direct comparison with Faulkner and Speranza~\cite{FaulknerSperanza2024}.}
In Section~5 of~\cite{FaulknerSperanza2024} (``Perturbative corrections to crossed product
entropy''), Faulkner and Speranza study classical--quantum product states $|\hat\Phi\rangle =
|\Phi, f\rangle$ in gravitational crossed products $\hat\cA = \langle e^{i\hat p h_\Omega} a
e^{-i\hat p h_\Omega}, \hat q\rangle$ with positive wavefunction $f$ ($g = |f|^2$). They
establish four foundational facts:
\begin{enumerate}
  \item The Petz recovery map for the inclusion $\iota : \cA \hookrightarrow \hat\cA$ with
    respect to $|\hat\Omega\rangle = |\Omega, f\rangle$ is the partial expectation
    $\iota_f^P(\hat a) = \langle f|\hat a|f\rangle$ (\cite[eq.~(5.8)]{FaulknerSperanza2024}), so
    every product state $|\Phi, f\rangle$ is the Petz-recovery image of $|\Phi\rangle$.
  \item By Uhlmann's monotonicity of relative entropy under the channel $(\iota_f^P)^*$, the
    subleading entropy correction
    $\Delta S_{\mathrm{FS}}(\rho_{\hat\Phi}) := S_{\mathrm{rel}}^{\cA}(\Phi\|\Omega) - S_{\mathrm{rel}}^{\hat\cA}(\hat\Phi\|\hat\Omega)$
    satisfies $\Delta S_{\mathrm{FS}}(\rho_{\hat\Phi}) \ge 0$
    (\cite[eqs.~(5.10)--(5.11)]{FaulknerSperanza2024}).
  \item Using the resolvent representation of $-\ln X$, they derive the exact representation
    $\Delta S_{\mathrm{FS}}(\rho_{\hat\Phi}) = \langle\Phi|G(h) - R(\Delta, h)|\Phi\rangle$
    with $R(\Delta, h) \ge 0$ a Kubo--Ando parallel-sum operator mean
    (\cite[eq.~(5.22)]{FaulknerSperanza2024}), giving
    $0 \le \Delta S_{\mathrm{FS}}(\rho_{\hat\Phi}) \le \langle\Phi|G(h)|\Phi\rangle$
    (\cite[eqs.~(5.23)--(5.24)]{FaulknerSperanza2024}).
  \item In the slow-clock limit $\epsilon_{\mathrm{clk}} \sim g'/g \to 0$, they prove that the
    first-order correction vanishes and compute the leading second-order term
    $S^{(2)}(\rho_{\hat\Phi}) = k_g \langle\Phi|h(\frac{1}{2} - \Delta R_2(\Delta))h|\Phi\rangle$
    (\cite[eq.~(5.28)]{FaulknerSperanza2024}) proportional to the clock Fisher information
    $k_g := \int (g')^2/g$ (\cite[eqs.~(5.29)--(5.31)]{FaulknerSperanza2024}), with
    $R_2(x) = (x\ln x + 1 - x)/(1-x)^2$.
\end{enumerate}

The present work builds directly on this monotonicity structure and connects to it explicitly
at the kernel level. In~\cite[eqs.~(5.23), (5.28)]{FaulknerSperanza2024}, the operator
$h_{\Omega|\Phi} := -\ln\Delta_{\Omega|\Phi}$ is the relative modular Hamiltonian of the
perturbed state $\Phi$ against the reference state $\Omega$ (so at $\Phi = \Omega$,
$h_{\Omega|\Omega} = K \neq 0$, whereas $h_\Phi := -\ln\Delta_\Phi$ annihilates $|\Phi\rangle$).
For a normalized Araki bounded perturbation $\Phi_\epsilon = \omega^{\epsilon h}$
($h \in \cM_{\mathrm{sa}}$, $\omega(h) = 0$, matching the $+\epsilon h$ Gibbs convention of
Section~\ref{sec:optimal_recovery}), Araki's relative-Hamiltonian identity~\cite{Araki1973}
reads
\[
  h_{\Omega|\Phi_\epsilon} - h_{\Phi_\epsilon} \;=\; \epsilon h - \big(\ln Z(\epsilon)\big)\id
  \qquad \Longrightarrow \qquad
  h_{\Omega|\Phi_\epsilon}|\Phi_\epsilon\rangle
  \;=\; \big(\epsilon h - \ln Z(\epsilon)\big)|\Phi_\epsilon\rangle
  \;=\; \epsilon h|\Omega\rangle + O(\epsilon^2),
\]
using $h_{\Phi_\epsilon}|\Phi_\epsilon\rangle = 0$ and $\ln Z(\epsilon) = O(\epsilon^2)$.
The corresponding first-order state tangent is given by the quadratic-form pairing
\[
  \dot\varphi^{\mathrm{Araki}}_h(a)
  \;=\; \int_0^1 \langle\Omega,\, h \Delta_\omega^t a\Omega\rangle\,dt
  \;=\; \Big\langle K_{\mathrm{BKM}}^\vee(K)^{1/2}\, h\Omega,\;
        K_{\mathrm{BKM}}^\vee(K)^{1/2}\, a\Omega\Big\rangle
  \qquad (a \in \cM),
\]
where $K_{\mathrm{BKM}}^\vee(s) := (1 - e^{-s})/s$; this pairing is well defined for all
bounded $h, a \in \cM$ because $\|K_{\mathrm{BKM}}^\vee(K)^{1/2} a\Omega\|^2 = g_{\mathrm{BKM}}^\vee(a) \le \|a\|_\infty^2$
(Theorem~\ref{thm:unbounded_completion}(2)). Equating this to our commutant-affine tangent
$\dot\varphi_y(a) = \langle JyJ\Omega, a\Omega\rangle = \langle e^{-K/2} y\Omega, a\Omega\rangle$
yields the exact BKM score transformation
\begin{equation}
  h\Omega \;=\; w(K)\,y\Omega,
  \qquad w(s) \;:=\; \frac{s}{2\sinh(s/2)} \;=\; \frac{s e^{-s/2}}{1 - e^{-s}},
  \label{eq:bkm_score_bridge}
\end{equation}
where $w \in \mathcal{S}_{\mathrm{even}}(\R; \R)$ has integrable Fourier transform, so
$h := (2\pi)^{-1}\int_{\R}\widehat{w}(t)\sigma_t^\omega(y)\,dt \in \cM_{\mathrm{sa}}$ is a
well-defined bounded self-adjoint observable whenever $y \in \cM_{\mathrm{sa}}$ is bounded (and
for this filtered score $h\Omega = w(K)y\Omega \in \Dom(K_{\mathrm{BKM}}^\vee(K))$, the pairing
reduces directly to $\langle K_{\mathrm{BKM}}^\vee(K)h\Omega, a\Omega\rangle = \langle e^{-K/2}y\Omega, a\Omega\rangle$).
Since $w(s)^2 K_{\mathrm{BKM}}^\vee(s) = K_{\mathrm{BKM}}(s)$, we obtain
$K_{\mathrm{BKM}}(s)\,d\mu_y(s) = K_{\mathrm{BKM}}^\vee(s)\,d\mu_h(s)$, where the unweighted
measures $d\mu_y$ and $d\mu_h$ each obey KMS symmetry $d\mu(-s) = e^{-s}d\mu(s)$ (so both
weighted measures are even). Meanwhile, writing $f_{\mathrm{FS}}(x) := \frac{1}{2} - x R_2(x)$,
direct algebra gives the exact scalar kernel identity
\begin{equation}
  \frac{1}{2}\Big[f_{\mathrm{FS}}(e^{-s}) + e^{-s} f_{\mathrm{FS}}(e^{s})\Big]
  \;=\; \frac{1 + e^{-s}}{4} - \frac{s e^{-s}}{2(1 - e^{-s})}
  \;=\; \frac{1}{2}\, c(|s|)\, K_{\mathrm{BKM}}^\vee(s) \qquad (s \in \R),
  \label{eq:fs_kernel_match}
\end{equation}
continuously extended to $0$ at $s = 0$. Heuristically substituting the vector action
$h_{\Omega|\Phi_\epsilon}|\Phi_\epsilon\rangle = \epsilon h|\Omega\rangle + O(\epsilon^2)$ and
formally replacing $\Delta_{\Phi_\epsilon}$ by $\Delta_\omega$ inside the unbounded function
$f_{\mathrm{FS}}$ in Faulkner--Speranza's slow-clock coefficient~\cite[eq.~(5.28)]{FaulknerSperanza2024}
gives $\epsilon^2 k_g \langle\Omega|h(\frac{1}{2} - \Delta_\omega R_2(\Delta_\omega))h|\Omega\rangle$,
whose KMS-symmetrized spectral density agrees via~\eqref{eq:fs_kernel_match} with the
leading smooth-clock expansion of Proposition~\ref{prop:airy_optimizer} and
Corollary~\ref{cor:integrated_vs_pointwise} at $k_g = J(P_L)$. This comparison is strictly a
formal leading-order correspondence across reversed limits:~\cite{FaulknerSperanza2024}
takes the slow-clock limit first at finite matter perturbation in Type~$\mathrm{II}_\infty$,
whereas we take the second derivative at $\epsilon = 0$ first on the positive-energy corner
$e_+ = \id_{[0,\infty)}(x)$ and then $L \to \infty$.

As for the exact finite-perturbation representation~\cite[eqs.~(5.22)--(5.23)]{FaulknerSperanza2024}:
for a \emph{pure} positive clock wavefunction $f = \sqrt{g}$ on the uncompressed
Type~$\mathrm{II}_\infty$ crossed product, our harmonic-mean deficit~\eqref{eq:harmonic_deficit}
can be viewed as the second-order scalar shadow of the Kubo--Ando parallel-sum operator mean
$R(\Delta, h)$ (since the parallel sum of $P(u)$ and $e^s P(u+s)$ underlies the
$L(P(u), e^s P(u+s))^{-1}$ kernel weight). What does \emph{not} follow from~\cite[eq.~(5.23)]{FaulknerSperanza2024}
is: (a)~the compressed Type~$\mathrm{II}_1$ positive-energy corner $e_+ = \id_{[0,\infty)}(x)$,
where $x = 0$ introduces a sharp $\Omega(L^{-1})$ boundary-wall obstruction whenever
$P(0^+) > 0$; (b)~arbitrary \emph{mixed} clocks $\rho_C$ (where the product lift is no longer a
pure Petz-recovery image and mixed-state dephasing depresses $K_{\rho_C}(s) \le K_P(s)$, with
strict inequality at a fixed nonzero frequency $s_0$ determined by failure of collinearity of
the clock ensemble vectors $v(u)$ and $v(u+s_0)$ on a positive-measure subset of $\Omega_{s_0}$:
for example, a mixture of two pure clocks sharing $P$ with relative phase $e^{2\pi i x/s_0}$ is
genuinely mixed yet still attains $K_{\rho_C}(s_0) = K_P(s_0)$, whereas relative phase
$e^{i\pi x/s_0}$ annihilates $K_{\rho_C}(s_0)$; see Section~\ref{sec:factorized_hessian} and
Remark~\ref{rem:mixed_zero_deficit}); and (c)~the reverse $\cE_+^*$ minimum-BKM tangent-lifting
problem $K_P^{\mathrm{opt}}$ over correlated matter--clock tangents.

We extend this framework in five directions (summarized in Table~\ref{tab:prior_comparison}):
(i)~on the finite positive-energy corner $e_+ = \id_{[0,\infty)}(x)$, we derive the
non-asymptotic transfer kernel $K_{\rho_C}(s)$ for arbitrary normal (including mixed,
discontinuous, compactly supported, non-invertible, and infinite-entropy) clock states on
$L^2(\R_+)$, where boundary wall-strip losses at $x = 0$ impose an $\Omega(L^{-1})$ lower
obstruction whenever $P(0^+) > 0$;
(ii)~we treat the \emph{reverse} data-processing direction $\cE_+^* : \widehat{\cM}_* \to \cM_*$
and solve the minimum-BKM tangent-lifting problem over all arbitrarily entangled tangents
$\eta \in \fT_D$ reproducing $\dot\varphi_y$ on $\cE_+(\cM)$, obtaining the dual kernel
$K_P^{\mathrm{opt}}(s)$ and its exact feasibility criterion (Theorem~\ref{thm:optimal_recovery});
(iii)~we establish matching non-asymptotic $1/\EC^2$ lower bounds and Gamma-$3$ upper bounds
on both sides without spectral bandlimitation;
(iv)~combining both sides with the intrinsic tracial entropy deficit
$\Delta S(\rho_C) = D_{\mathrm{KL}}(P\|P_{\mathrm{eq}})$ yields both the sharp near-de~Sitter
local upper slope and the exact unrestricted high-precision leading asymptotics
$\lim_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,\Delta S_{\min}(\varepsilon; y) = \sqrt{J_* A_y}$
(resp.\ $\sqrt{J_* B_y}$) over all normal clocks (Theorems~\ref{thm:clpw_pythagorean_pinning},
\ref{thm:clpw_frontier}, and~\ref{thm:sharp_unrestricted_airy}); and
(v)~we prove the non-dominated $L^1$ strong-BKM limit, the inside-$\cH$ unbounded $\tanh(\epsilon Y)$
closure, and the block-triple unitary counterexample (Theorems~\ref{thm:nondom_limit},
\ref{thm:unbounded_completion}, and~\ref{thm:unitary_obstruction}).

\begin{table}[!htbp]
\centering
\caption{Comparison with the closest prior literature on crossed-product relative entropy, quantum reference frames, and BKM information geometry.}
\label{tab:prior_comparison}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}p{3.8cm}@{}}
\toprule
\textbf{Work} & \textbf{Setting \& Clocks} & \textbf{Core Result} & \textbf{What This Paper Adds} \\
\midrule
CLPW~\cite{CLPW2023} & de~Sitter Type~$\mathrm{II}_1$ corner; vacuum-clock \& slow $f(x)$ &
  Normalized trace, $\Phi_{\mathrm{eq}}$ max entropy, generalized entropy (eq.~3.17). &
  Arbitrary-$P$ second-order BKM kernels \& sharp unrestricted $\Delta S$--precision asymptotics. \\
Faulkner--Speranza \cite{FaulknerSperanza2024} (\S 5) & Horizon crossed product ($\mathrm{II}_\infty$); pure $f = \sqrt{g}$ (exact \& slow $g'/g \ll 1$) &
  Petz-image product states; DPI $\Delta S_{\mathrm{FS}} \ge 0$; exact Kubo--Ando formula (5.23); $O(k_g)$ term (5.28). &
  Explicit kernels $K_{\rho_C}, K_P^{\mathrm{opt}}$ on $\R_+$ (incl.\ mixed/irregular clocks); dual lifting; sharp Airy $\Delta S$ asymptotics. \\
Kirklin~\cite{Kirklin2025} & Horizon crossed product with null translations; dynamical cuts (QRF clocks) &
  Modified GSL beyond the semiclassical regime without UV cutoff, bounded below by cut/clock free energy. &
  Static second-order BKM curvature kernels on fixed $e_+$ corner and sharp unrestricted variational clock asymptotics. \\
De~Vuyst--Eccles--H\"ohn--Kirklin~\cite{DeVuystEcclesHoehnKirklin2025} & Multi-observer QRF crossed products; non-ideal / entangled clocks &
  Observer-dependent Type~$\mathrm{II}$ entropies; leading clock--field entanglement corrections. &
  Exact second-order relative-entropy Hessians ($3\times 3$ block, Schur depression, dual lifting kernel $K_P^{\mathrm{opt}}$). \\
Reible~\cite{Reible2025}, Chatterjee~\cite{Chatterjee2026} & Single von Neumann algebra $\cM$ (no clock) &
  Uhlmann monotonicity \& two-sided Bogoliubov inequality; Type~$\mathrm{III}$ BKM susceptibility. &
  Crossed-product clock transfer kernels, non-dominated $L^1$ strong-BKM limit, and unitary obstruction. \\
Fr\"ob--Much~\cite{FrobMuch2026} & Arbitrary (incl.\ Type~$\mathrm{III}$) von Neumann algebras (local QFT metrology) &
  Operational SLD (Bures) quantum Fisher information $g_{\mathrm{SLD}}$ via Uhlmann fidelity; sharp Cram\'er--Rao bound. &
  Complementary BKM relative-entropy Hessian $g_{\mathrm{BKM}}$ ($g_{\mathrm{SLD}} < g_{\mathrm{BKM}}$) under crossed-product clock dressing. \\
Zhong~\cite{Zhong2026}, Lin--Mondal~\cite{LinMondal2026} & Crossed product; slow-clock factorization / dynamical fluctuation GSL &
  Asymptotic slow-clock factorization; dynamical finite-width GSL from fluctuation theorems. &
  Static non-asymptotic finite-$\EC$ / finite-$\Delta S$ BKM transfer \& dual lifting bounds (exact Airy limit). \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Broader context.}
Witten~\cite{Witten2022,Witten2023}, CLPW~\cite{CLPW2023}, Chandrasekaran--Penington--Witten~\cite{CPW2022},
Jensen--Sorce--Speranza~\cite{JSS2023}, and Kudler-Flam--Leutheusser--Satishchandran~\cite{KLS2023}
developed the gravitational crossed-product paradigm and generalized entropy for de~Sitter,
black holes, and general subregions; extensions to edge modes, two-area algebras, and complete
horizon symmetry groups appear in~\cite{AliAhmadJefferson2023,KlingerLeigh2024,CaoFaulknerWang2025,KKS2026}.
Building on Faulkner and Speranza's boost-invariant crossed-product GSL~\cite{FaulknerSperanza2024},
Kirklin~\cite{Kirklin2025} imposed null-translation invariance via dynamical cuts (idealized
quantum reference frames locating a horizon cut) to prove a modified GSL valid to all orders
beyond the semiclassical regime and without a UV cutoff, with the generalized-entropy change
bounded below by the free energy of the clock/cut degrees of freedom. Whereas
Kirklin~\cite{Kirklin2025} studies first-order generalized-entropy evolution across dynamical
horizon cuts, our work fixes the positive-energy corner $e_+$ and analyzes static second-order
Araki relative-entropy curvature (BKM transfer kernels and variational clock frontiers).
From the perspective of quantum reference frames (QRFs) and the Wigner--Araki--Yanase (WAY)
measurement limitations~\cite{BartlettRudolphSpekkens2007,LoveridgeMiyaderaBusch2018}, the
positive-energy clock serves as a non-ideal covariant time reference frame; in the gravitational
crossed-product context, De~Vuyst, Eccles, H\"ohn, and Kirklin~\cite{DeVuystEcclesHoehnKirklin2025}
formulated observer-dependent gravitational entropies for general (possibly degenerate or
matter-entangled) QRF clocks and analyzed first-order clock--field entanglement corrections to
von Neumann entropy. Our analysis complements~\cite{DeVuystEcclesHoehnKirklin2025} by working at
second order in relative entropy (information geometry), separating kinematical-marginal
indeterminacy from observed-response lifting via $K_P^{\mathrm{opt}}(s)$
(Section~\ref{sec:correlated_entanglement}).
On the single-algebra side, Araki's relative entropy~\cite{Araki1973,Araki1976,Araki1977},
Uhlmann monotonicity~\cite{Uhlmann1977}, variational and $f$-divergence formulations on general
von Neumann algebras~\cite{Kosaki1986,Petz1988,Hiai2018}, and quantum information geometry via
monotone metrics and nonparametric Orlicz manifolds~\cite{Petz1996,LesniewskiRuskai1999,GrasselliStreater2001,Jencova2006}
underpin gravitational canonical energy~\cite{HollandsWald2013,LashkariVanRaamsdonk2016},
alongside Reible's exposition of relative-entropy monotonicity and the two-sided Bogoliubov
inequality for KMS states~\cite{Reible2025} and Chatterjee's Type~$\mathrm{III}$ BKM
susceptibility analysis~\cite{Chatterjee2026}. In a closely complementary metrological
direction, Fr\"ob and Much~\cite{FrobMuch2026} recently defined the SLD (Bures) quantum Fisher
information on arbitrary (including Type~$\mathrm{III}$) von Neumann algebras via Uhlmann's
transition probability and proved a sharp quantum Cram\'er--Rao bound for collective
measurements. Distinguishing their operational SLD precision limit ($g_{\mathrm{SLD}}$) from
our BKM relative-entropy curvature ($g_{\mathrm{BKM}}$, with $g_{\mathrm{SLD}} < g_{\mathrm{BKM}}$
on noncentralizer directions) is essential: our transfer kernels $K_{\rho_C}$ and
$K_P^{\mathrm{opt}}$ quantify geometric distortion of the relative-entropy Hessian on
$\widehat{\cM}$, not the minimum statistical variance attainable by optimal measurements on
$\cM$. In the crossed-product setting, Zhong~\cite{Zhong2026} established semiclassical
factorization of crossed-product relative entropy in the asymptotic slow-clock limit
$\EC \to \infty$, Mondal~\cite{Mondal2026} analyzed first-order JLMS matching for coherent
excitations, and Lin--Mondal~\cite{LinMondal2026} derived dynamical finite-width GSL
corrections from channel fluctuation theorems (whereas our results quantify static second-order
relative-entropy curvature from below and above $g_{\mathrm{BKM}}$). Remark~\ref{rem:4d_diamond}
briefly notes the external-budget balance alongside the Salecker--Wigner / Ng--van~Dam
quantum-clock literature~\cite{SaleckerWigner1958,NgVanDam2005}.

\FloatBarrier
\section{Crossed-Product Preliminaries and the Non-Dominated BKM Limit}
\sectionmark{Crossed-Product Preliminaries and BKM Limit}
\label{sec:setup}

Let $\cM$ be any $\sigma$-finite von Neumann algebra in standard form on a Hilbert space $\cH$
(inner product $\langle\cdot, \cdot\rangle$ linear in the second slot), equipped with a faithful
normal reference state $\omega(a) = \langle\Omega, a\Omega\rangle$, cyclic separating vector
$\Omega \in \cH$, Tomita operator $S_\omega = J\Delta_\omega^{1/2}$, modular operator
$\Delta_\omega = e^{-K}$ ($K := -\ln\Delta_\omega$ self-adjoint on $\cH$ with spectral measure
$E_K$ and $K\Omega = 0$), modular automorphism group
$\sigma_t^\omega(a) = \Delta_\omega^{it} a \Delta_\omega^{-it} = e^{-itK} a e^{itK}$, and
centralizer $\cM_\omega := \{a \in \cM : \sigma_t^\omega(a) = a\;\forall t \in \R\}$.

\subsection{Standing Conventions and Notation}
\label{sec:conventions}

We fix two standing conventions throughout:
\begin{enumerate}
  \item \textbf{Core symbols:} $S_\omega = J\Delta_\omega^{1/2}$ is the Tomita operator;
    $S_{\widehat{\cM}}(\cdot\|\cdot)$ is Araki relative entropy (extended unnormalized version
    $D_{\mathrm{un}}(\rho\|\sigma) := S_{\cN_q}(\rho\|\sigma) - \tau(\rho - \sigma)$);
    $\EC := \int_0^\infty x P(x)\,dx \in [0, \infty]$ is the clock mean positive energy;
    $\Delta S(\rho_C) := D_{\mathrm{KL}}(P\|P_{\mathrm{eq}}) = \int_0^\infty P(x)\ln(e^x P(x))\,dx \in [0, \infty]$
    is the CLPW generalized-entropy deficit from empty de~Sitter ($P_{\mathrm{eq}}(x) = e^{-x}\id_{x\ge 0}$);
    $d\mu_y(s) := d\langle y\Omega, E_K(s) y\Omega\rangle$ is the modular spectral measure of
    $K = -\ln\Delta_\omega$ on $y\Omega$; $\eta$ is reserved strictly for self-adjoint $L^1$
    tangents (unbounded operators affiliated with $\cM$ are denoted by capital letters such as
    $Y$); and $Q_D^{1/2}$ is the Hilbert norm on $\fT_D$.
  \item \textbf{Zero-denominator rules and quadratic forms:} We set
    $L(a, b) := (a-b)/(\ln a - \ln b)$ for $a, b > 0$ ($a \neq b$), $L(a, a) := a$, and
    $L(a, b) := 0$ whenever $a = 0$ or $b = 0$. In the harmonic divergence $I_\alpha(P; s)$,
    the integrand $(P(u)-P(u+s))^2/(\alpha P(u) + (1-\alpha)P(u+s))$ is defined as $0$ on
    $\{u : P(u) = P(u+s) = 0\}$. For $s \neq 0$, we set $K_P^{\mathrm{opt}}(s) := +\infty$
    whenever $\widetilde{K}_P(s) = 0$ (equivalently
    $\Omega_s := \{v \in \R : P(v) > 0,\; P(v+s) > 0\}$ has Lebesgue measure zero), and adopt
    $1/+\infty = 0$ so that
    $\Delta_P^{\mathrm{opt}}(s) := 1 - K_{\mathrm{BKM}}(s)/K_P^{\mathrm{opt}}(s) \in (0, 1]$
    and $\varepsilon_P(s) := 1 - K_P(s)/K_{\mathrm{BKM}}(s) \in (0, 1]$. For any nonzero centered
    $y \in \cM_{\mathrm{sa}}$, we define the fractional departures
    \[
      \fE_{\rho_C}(y) := 1 - \frac{H_{\rho_C}(y)}{g_{\mathrm{BKM}}(y)} \in [0, 1],
      \qquad
      \Delta_P^{\mathrm{opt}}(y) := 1 - \frac{g_{\mathrm{BKM}}(y)}{H_P^{\mathrm{opt}}(y)} \in [0, 1],
    \]
    together with the Petz quadratic forms $g_{\mathrm{SLD}}(y) := \int_{\R} K_{\mathrm{SLD}}(s)\,d\mu_y(s)$,
    $g_{\mathrm{BKM}}(y) := \int_{\R} K_{\mathrm{BKM}}(s)\,d\mu_y(s)$,
    $g_{\mathrm{RLD}}(y) := \int_{\R} K_{\mathrm{RLD}}(s)\,d\mu_y(s) = \|y\Omega\|^2$, and the
    dual matter form $g_{\mathrm{BKM}}^\vee(a) := \int_{\R} K_{\mathrm{BKM}}^\vee(s)\,d\mu_a(s)$,
    where $K_{\mathrm{BKM}}^\vee(s) := (1 - e^{-s})/s = e^{-s}/K_{\mathrm{BKM}}(s)$
    ($K_{\mathrm{BKM}}^\vee(0)=1$). On the centralizer $y \in \cM_\omega \setminus \{0\}$,
    $\fE_{\rho_C}(y) = \Delta_P^{\mathrm{opt}}(y) = 0$; all strict inequalities and
    entropy--precision theorems apply to noncentralizer directions $y \notin \cM_\omega$.
    Product states $\varphi \otimes \rho_C$ are products in the $\pi$-realization~\eqref{eq:cp_gens};
    under the unitary equivalence $e^{-ipK}$ to the $\{a\otimes\id,\, x - K\}$ picture
    of~\cite{Witten2022,CLPW2023}, they correspond to $e^{-ipK}(\xi \otimes f)$ (leaving the
    reference vector $\Omega \otimes f$ invariant).
\end{enumerate}

\subsection{Modular Crossed Product, \texorpdfstring{$L^p$--$L^q$}{Lp-Lq} Trace Transfer, and Positive-Energy Corner}
\label{sec:cp_and_transfer}

Form Takesaki's modular crossed product $\cM_\rtimes := \cM \rtimes_{\sigma^\omega} \R$ on
$\cH \otimes L^2(\R)$, where $x$ is position multiplication on $L^2(\R)$ and $p = -i\partial_x$
is conjugate momentum ($(e^{isp}\psi)(x) = \psi(x+s)$, $e^{itx} p e^{-itx} = p - t$), generated
by
\begin{equation}
  \pi(a) \;:=\; e^{ipK}(a \otimes \id)e^{-ipK} \quad (a \in \cM),
  \qquad
  \lambda(t) \;:=\; \id \otimes e^{itx} \quad (t \in \R),
  \label{eq:cp_gens}
\end{equation}
obeying covariance $\lambda(t)\pi(a)\lambda(-t) = \pi(\sigma_t^\omega(a))$ and containment
$\cM_\rtimes \subset \cM\,\bar\otimes\,\cB(L^2(\R))$, hence
$\cM' \otimes \id \subset (\cM_\rtimes)'$. By Haagerup's dual-weight
theorem~\cite{Takesaki1973,Haagerup1978}, $\cM_\rtimes$ carries a canonical faithful normal
semifinite trace $\Tr_\rtimes$ given on compactly supported bounded generators by
\begin{equation}
  \Tr_\rtimes\big(\pi(a) g(x)\big) \;=\; \omega(a)\int_{\R} e^{-x} g(x)\,dx.
  \label{eq:trace_def}
\end{equation}
Let $e_+ := \id_{[0,\infty)}(x) \in \cM_\rtimes$. Since
$\Tr_\rtimes(e_+) = \int_0^\infty e^{-x}\,dx = 1$, the positive-energy corner
$\widehat{\cM} := e_+ \cM_\rtimes e_+$ is a finite von Neumann algebra (a Type~$\mathrm{II}_1$
factor whenever $\cM$ is a Type~$\mathrm{III}_1$ factor~\cite{Takesaki1973,CLPW2023}) with
faithful normal normalized trace $\tau := \Tr_\rtimes|_{\widehat{\cM}}$.
In the conventions of CLPW~\cite{CLPW2023} (with inverse de~Sitter temperature $\beta_{\mathrm{dS}} = 1$),
our positive energy variable $x \ge 0$ corresponds to the observer energy $q = -x_{\mathrm{CLPW}} \ge 0$,
and $\tau(\id) = 1$ matches eq.~(2.10) of~\cite{CLPW2023}.

We define the \emph{compressed dressed-matter operator system}
\begin{equation}
  \cE_+ : \cM \to \widehat{\cM}, \qquad \cE_+(a) \;:=\; e_+ \pi(a) e_+.
  \label{eq:Eplus_def}
\end{equation}
Because clock translations $\id \otimes e^{isp}$ commute with $\pi(\cM)$ and the translates
$e^{-isp} L^2(\R_+)$ ($s \in \R$) exhaust $L^2(\R)$ densely, $\cE_+$ is a normal unital
completely positive (UCP) complete order embedding. It is not a $*$-homomorphism when
$\sigma^\omega$ is nontrivial, whereas on the centralizer $\cM_\omega$, $\pi(a) = a \otimes \id$
commutes with $e_+$, so $\cE_+|_{\cM_\omega}$ is a normal unital $*$-homomorphism onto
$e_+(\cM_\omega \otimes \id)e_+$.

For $1 \le p < \infty$, let $L^p(\cM_\rtimes, \Tr_\rtimes)$ denote the noncommutative $L^p$
space with norm $\|X\|_p = \Tr_\rtimes(|X|^p)^{1/p}$. A measurable scalar multiplier $h(x)$
belongs to $L^p(\cM_\rtimes, \Tr_\rtimes)$ iff
$\|h\|_p^p = \int_{\R} e^{-x} |h(x)|^p\,dx < \infty$.

\begin{lemma}[Extended $L^p$--$L^q$ Trace-Transfer and Polarized Spectral Identity]
\label{lem:lp_lq_transfer}
Let $a, b \in \cM$, and let $1 < p, q < \infty$ with $1/p + 1/q = 1$. For any measurable
scalar functions $h_1 \in L^p(\R, e^{-x}dx)$ and $h_2 \in L^q(\R, e^{-x}dx)$, identified with
their affiliated clock multiplication operators in $L^p(\cM_\rtimes, \Tr_\rtimes)$ and
$L^q(\cM_\rtimes, \Tr_\rtimes)$, the product $h_1(x)\pi(a^*)h_2(x)\pi(b)$ lies in
$L^1(\cM_\rtimes, \Tr_\rtimes)$ with
$\|h_1\pi(a^*)h_2\pi(b)\|_1 \le \|h_1\|_p \|a\|_\infty \|h_2\|_q \|b\|_\infty$, and
\begin{equation}
  \Tr_\rtimes\!\big(h_1(x)\pi(a^*) h_2(x)\pi(b)\big)
  \;=\; \int_{\R} d\langle a\Omega, E_K(s) b\Omega\rangle
        \int_{\R} du\, e^{-u}\, h_2(u-s)\, h_1(u).
  \label{eq:lp_lq_transfer}
\end{equation}
\end{lemma}

\begin{proof}
First assume $h_1$ is bounded with compact support and $h_2 \in C_c^\infty(\R)$. Expanding
$h_2(x) = (2\pi)^{-1}\int_{\R}\widehat{h}_2(t)e^{itx}\,dt$ (where
$\widehat{h}_2(t) := \int_{\R} e^{-itu}h_2(u)\,du$), and using
$\pi(a^*)e^{itx} = e^{itx}\pi(\sigma_{-t}^\omega(a^*))$, $K\Omega = 0$, and~\eqref{eq:trace_def},
\begin{align*}
  \Tr_\rtimes\!\big(h_1(x)\pi(a^*) e^{itx} \pi(b)\big)
  &= \langle\Omega, e^{itK} a^* e^{-itK} b\Omega\rangle \int_{\R} e^{-u} h_1(u) e^{itu}\,du \\
  &= \int_{\R} e^{-its}\, d\langle a\Omega, E_K(s) b\Omega\rangle \int_{\R} e^{-u} h_1(u) e^{itu}\,du.
\end{align*}
Multiplying by $\widehat{h}_2(t)/(2\pi)$ and applying Fubini's theorem
($\widehat{h}_2 \in \mathcal{S}(\R)$, $e^{-u}h_1 \in L^1(\R)$) yields~\eqref{eq:lp_lq_transfer}
on this core.

For general $h_1 \in L^p$ and $h_2 \in L^q$, noncommutative H\"older's inequality yields the
$L^1$ bound $\|h_1\pi(a^*)h_2\pi(b)\|_1 \le \|h_1\|_p \|a\|_\infty \|h_2\|_q \|b\|_\infty$. On the
right-hand side, classical H\"older's inequality in~$u$ gives, for every $s \in \R$,
\begin{align*}
  \left|\int_{\R} e^{-u} h_2(u-s) h_1(u)\,du\right|
  &= e^{-s/q}\left|\int_{\R} \big(e^{-(u-s)/q} h_2(u-s)\big)\big(e^{-u/p} h_1(u)\big)\,du\right| \\
  &\le e^{-s/q} \|h_1\|_p \|h_2\|_q.
\end{align*}
Using $e^{-s/q} \le 1 + e^{-s}$ ($s \in \R$, $q > 1$) together with the Tomita identity
\begin{equation}
  \int_{\R} f(s)\, d\langle b^*\Omega, E_K(s) a^*\Omega\rangle
  \;=\; \langle J e^{-K/2} b\Omega,\, f(K) J e^{-K/2} a\Omega\rangle
  \;=\; \int_{\R} e^{-s} f(-s)\, d\langle a\Omega, E_K(s) b\Omega\rangle
  \label{eq:tomita_quad}
\end{equation}
(valid since $a\Omega, b\Omega \in \Dom(\Delta_\omega^{1/2}) = \Dom(e^{-K/2})$ with
$J e^{-K/2}x\Omega = x^*\Omega$ and $JKJ = -K$), the total variation of
$(1 + e^{-s})d\langle a\Omega, E_K(s) b\Omega\rangle$ is bounded by
$\|a\Omega\|\|b\Omega\| + \|a^*\Omega\|\|b^*\Omega\| \le 2\|a\|_\infty \|b\|_\infty$.
Approximating $h_1 \in L^p(\R, e^{-x}dx)$ and $h_2 \in L^q(\R, e^{-x}dx)$ by $C_c^\infty(\R)$
functions passes cleanly to the limit on both sides of~\eqref{eq:lp_lq_transfer}.
\end{proof}

\subsection{Reference Densities, Spectral Cutoffs, and the Extended BKM Space \texorpdfstring{$(\fT_D, Q_D^{1/2})$}{(TD, QD1/2)}}
\label{sec:TD_space}

Let $\rho_C = \sum_r \lambda_r |f_r\rangle\langle f_r|$ be any normal state on $L^2(\R_+)$
($\lambda_r > 0$, $\sum_r \lambda_r = 1$, $\|f_r\|_2 = 1$, $\supp(f_r) \subset [0,\infty)$),
with Borel energy probability density $P(x) := \sum_r \lambda_r |f_r(x)|^2 \in L^1(\R_+)$
(zero-extended on $(-\infty, 0)$). Define the support projection $q := \id_{\{P > 0\}} \le e_+$
and the compressed finite von Neumann algebra $\cN_q := q \widehat{\cM} q$ with trace
$\tau|_{\cN_q}$. The reference state $\Phi_0 := (\omega \otimes \rho_C)|_{\widehat{\cM}}$ has
Radon--Nikodym density
\begin{equation}
  D \;:=\; \hat\rho_0 \;=\; e^x P(x) \;\in\; L^1(\cN_q, \tau)_+,
  \qquad \tau(D) = \int_0^\infty e^{-x}\cdot e^x P(x)\,dx = 1,
  \label{eq:D_def}
\end{equation}
which is faithful on $\cN_q$ without boundedness, invertibility, smoothness, or finite-entropy
assumptions. To handle unbounded or vanishing regions of $D$ uniformly, introduce the spectral
cutoff projections
\begin{equation}
  q_n \;:=\; \id_{[1/n,\, n]}(D) \;\in\; q L^\infty(\R_+) q \;\subset\; \cN_q \qquad (n \ge 1),
  \qquad q_n \uparrow q \text{ strongly},
  \label{eq:cutoffs}
\end{equation}
the compressed finite von Neumann algebras $\cN_n := q_n \cN_q q_n$ (with unit $q_n$), and the
cut-off reference densities $\sigma_n := q_n D q_n \in \cN_n$ obeying
$n^{-1} q_n \le \sigma_n \le n q_n$.

For positive normal functionals on $\cN_q$ with densities $\rho, \sigma \in L^1(\cN_q, \tau)_+$,
let $D_{\mathrm{un}}(\rho \| \sigma) := S_{\cN_q}(\rho \| \sigma) - \tau(\rho - \sigma) \in [0, \infty]$
denote the extended (unnormalized) Araki relative entropy~\cite{Araki1977,OhyaPetz1993}. It
coincides with $S_{\widehat{\cM}}(\rho \| \sigma)$ whenever $\tau(\rho) = \tau(\sigma)$ and
obeys monotone cutoff recovery:

\begin{lemma}[Cutoff Recovery for Extended Relative Entropy]
\label{lem:cutoff_recovery}
For every $\rho \in L^1(\cN_q, \tau)_+$, the sequence
$D_{\mathrm{un}}(q_n \rho q_n \| \sigma_n)$ increases monotonically to
$D_{\mathrm{un}}(\rho \| D)$ as $n \to \infty$.
\end{lemma}

\begin{proof}
Since $q_n \le q_{n+1}$ commutes with $D$, the unital trace-preserving pinching
$\cC_{n, n+1}(X) = q_n X q_n + (q_{n+1} - q_n) X (q_{n+1} - q_n)$ on $\cN_{n+1}$ gives
$D_{\mathrm{un}}(q_n \rho q_n \| \sigma_n) \le D_{\mathrm{un}}(q_{n+1} \rho q_{n+1} \| \sigma_{n+1}) \le D_{\mathrm{un}}(\rho \| D)$
by Uhlmann's monotonicity theorem and block additivity~\cite{Uhlmann1977,Araki1977,OhyaPetz1993}.
Conversely, $\|\rho - q_n \rho q_n\|_1 \le 2\|\rho^{1/2}\|_2 \|(q - q_n)\rho^{1/2}\|_2 \to 0$
(and $\|\sigma_n - D\|_1 \to 0$) by strong convergence $q_n \uparrow q$, so joint $L^1$-norm
lower semicontinuity of $D_{\mathrm{un}}$~\cite{Araki1977,OhyaPetz1993} gives
$\liminf_{n\to\infty} D_{\mathrm{un}}(q_n \rho q_n \| \sigma_n) \ge D_{\mathrm{un}}(\rho \| D)$.
\end{proof}

For any self-adjoint $\eta = \eta^* \in L^1(\cN_q, \tau)$, set $\eta_n := q_n \eta q_n \in L^1(\cN_n, \tau)$
and define
\begin{equation}
  Q_{\sigma_n}(\eta_n) \;:=\; \int_0^\infty \big\|(\sigma_n + \lambda q_n)^{-1/2} \eta_n (\sigma_n + \lambda q_n)^{-1/2}\big\|_2^2\, d\lambda
  \;\in\; [0, \infty],
  \qquad Q_D(\eta) \;:=\; \sup_{n \ge 1} Q_{\sigma_n}(\eta_n),
  \label{eq:QD_def}
\end{equation}
where $\|T\|_2^2 := +\infty$ if $T \notin L^2(\cN_n, \tau)$. For bounded $X \in \cN_n$, set
$\cL_{\sigma_n}(X) := \int_0^1 \sigma_n^{1-t} X \sigma_n^t\,dt \in \cN_n$.

\begin{proposition}[Completeness, Density, and Dual Operator $\cL_D$ on $(\fT_D, Q_D^{1/2})$]
\label{prop:TD_complete}
Set $\fT_D := \{\eta = \eta^* \in L^1(\cN_q, \tau) : Q_D(\eta) < \infty\}$. Then:
\begin{enumerate}
  \item \textbf{Variational duality and pinching monotonicity:} For every
    $\eta = \eta^* \in L^1(\cN_q, \tau)$ and $n \ge 1$,
    \begin{equation}
      Q_{\sigma_n}(\eta_n) \;=\; \sup_{X \in (\cN_n)_{\mathrm{sa}}} \Big\{ 2\tau(\eta_n X) - \tau\big(X \cL_{\sigma_n}(X)\big) \Big\},
      \label{eq:Qn_duality}
    \end{equation}
    and $Q_{\sigma_n}(\eta_n)$ increases monotonically in~$n$, so
    $Q_D(\eta) = \lim_{n\to\infty} Q_{\sigma_n}(\eta_n)$.
  \item \textbf{Continuous $L^1$-embedding, lower semicontinuity, and completeness:} Every
    $\eta \in \fT_D$ satisfies $\|\eta\|_1 \le Q_D(\eta)^{1/2}$. If $\eta^{(k)} \to \eta$ weakly
    against $\bigcup_n (\cN_n)_{\mathrm{sa}}$, then
    $Q_D(\eta) \le \liminf_{k\to\infty} Q_D(\eta^{(k)})$. Consequently, $(\fT_D, Q_D^{1/2})$ is
    a complete real Hilbert space continuously embedded in $L^1(\cN_q, \tau)_{\mathrm{sa}}$.
  \item \textbf{Density of bounded cutoff-supported elements:} The union
    $\bigcup_{n \ge 1} (\cN_n)_{\mathrm{sa}}$ is dense in $(\fT_D, Q_D^{1/2})$.
  \item \textbf{Complex-linear $L^1$-valued logarithmic-mean operator $\cL_D$:} For every
    $A \in \cN_q$, the Bochner integral $\cL_D(A) := \int_0^1 D^{1-t} A D^t\,dt$ converges in
    $L^1(\cN_q, \tau)$ with $\|\cL_D(A)\|_1 \le \|A\|_\infty$, satisfies
    $\cL_D(A)^* = \cL_D(A^*)$ and $q_n \cL_D(A) q_n = \cL_{\sigma_n}(q_n A q_n)$. For every
    $A \in (\cN_q)_{\mathrm{sa}}$, $\cL_D(A) \in \fT_D$ with
    \begin{equation}
      Q_D\big(\cL_D(A)\big) \;=\; \int_0^1 \tau\big(D^{1-t} A D^t A\big)\,dt \;=\; \tau\big(\cL_D(A)\, A\big) \;\le\; \|A\|_\infty^2,
      \label{eq:LD_norm}
    \end{equation}
    and obeys the Riesz pairing $\langle \eta,\, \cL_D(A)\rangle_{Q_D} = \tau(\eta A)$ for
    all $\eta \in \fT_D$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Fix $n \ge 1$ and write $\Phi_n(X) := \tau(X \cL_{\sigma_n}(X)) = \int_0^1 \|\sigma_n^{(1-t)/2} X \sigma_n^{t/2}\|_2^2\,dt$
on $(\cN_n)_{\mathrm{sa}}$. Since $n^{-1} q_n \le \sigma_n \le n q_n$, $\Phi_n$ is a continuous
coercive quadratic form on $L^2(\cN_n, \tau)_{\mathrm{sa}}$ whose inverse is
$\eta_n \mapsto \int_0^\infty (\sigma_n + \lambda q_n)^{-1}\eta_n(\sigma_n + \lambda q_n)^{-1}\,d\lambda$.
For $\eta_n \in L^2(\cN_n,\tau)_{\mathrm{sa}}$, Hilbert-space Legendre duality yields~\eqref{eq:Qn_duality};
for $\eta_n \in L^1 \setminus L^2$, both sides equal $+\infty$. Monotonicity in $n$ follows
because $q_n \le q_{n+1}$ commutes with $D$, so $(\cN_n)_{\mathrm{sa}} \subset (\cN_{n+1})_{\mathrm{sa}}$
with $\cL_{\sigma_{n+1}}(X) = \cL_{\sigma_n}(X)$ on $\cN_n$.

(2) Taking $X = t Y$ ($\|Y\|_\infty \le 1$, $t \in \R$) in~\eqref{eq:Qn_duality} and noting
$\tau(Y \cL_{\sigma_n}(Y)) \le \tau(\sigma_n)\|Y\|_\infty^2 \le 1$ gives
$|\tau(\eta_n Y)| \le Q_{\sigma_n}(\eta_n)^{1/2} \le Q_D(\eta)^{1/2}$, whence
$\|\eta\|_1 = \sup_n \|\eta_n\|_1 \le Q_D(\eta)^{1/2}$. Weak lower semicontinuity holds since
$Q_D$ is a supremum of continuous affine functionals. Completeness follows immediately from
$L^1$-completeness and lower semicontinuity, and the parallelogram law passes from $Q_{\sigma_n}$
to $Q_D$.

(3) For $\eta \in \fT_D$ and $m \ge n$, commutativity of $q_n$ with $D$ implies
$Q_{\sigma_m}(\eta_m) = Q_{\sigma_n}(\eta_n) + Q_{\sigma_m}(\eta_m - \eta_n)$, so sending
$m \to \infty$ gives $Q_D(\eta - \eta_n) = Q_D(\eta) - Q_{\sigma_n}(\eta_n) \to 0$. On each
fixed $\cN_n$, $Q_{\sigma_n}^{1/2}$ is equivalent to $\|\cdot\|_2$, in which $(\cN_n)_{\mathrm{sa}}$
is dense.

(4) For $A \in \cN_q$ and $t \in (0, 1)$, noncommutative H\"older's inequality
($p = 1/(1-t)$, $q' = 1/t$) gives $\|D^{1-t} A D^t\|_1 \le \|D^{1-t}\|_{1/(1-t)} \|A\|_\infty \|D^t\|_{1/t} = \|A\|_\infty$.
Since $\sigma_n^{1-t}(q_n A q_n)\sigma_n^t \to D^{1-t} A D^t$ in $L^1$ for every $t \in (0, 1)$,
$t \mapsto D^{1-t} A D^t$ is Bochner integrable in $L^1(\cN_q, \tau)$ with $\|\cL_D(A)\|_1 \le \|A\|_\infty$
and $q_n \cL_D(A) q_n = \cL_{\sigma_n}(q_n A q_n)$. For $A \in (\cN_q)_{\mathrm{sa}}$,
$Q_{\sigma_n}(q_n \cL_D(A) q_n) = \int_0^1 \tau(\sigma_n^{1-t} A \sigma_n^t A)\,dt \uparrow \tau(\cL_D(A) A) \le \|A\|_\infty^2$,
and passing $n \to \infty$ in $\langle \eta_n, \cL_{\sigma_n}(q_n A q_n)\rangle_{Q_{\sigma_n}} = \tau(\eta_n A)$
establishes the Riesz pairing.
\end{proof}

\subsection{Non-Dominated Second-Order Relative-Entropy Limit Theorem}
\label{sec:nondom_limit}

While variational and nonparametric Banach/Orlicz-manifold frameworks for relative entropy and
quantum $f$-divergences on general von Neumann algebras are well
established~\cite{Kosaki1986,Petz1988,GrasselliStreater2001,Jencova2006,Hiai2018}, elementary
second-order $L^1$ Taylor expansions around a faithful tracial density typically invoke
two-sided operator-order domination $(1 - c|\epsilon|)D \le \rho_\epsilon \le (1 + c|\epsilon|)D$,
which fails for unbounded affiliated observables (Section~\ref{sec:unbounded}) and general
positive paths around non-invertible clocks. The following theorem provides a direct
Hilbert-space criterion replacing operator-order domination with strong convergence in
$(\fT_D, Q_D^{1/2})$.

\begin{theorem}[Weak-Liminf and Strong-BKM Second-Order Entropy Limit]
\label{thm:nondom_limit}
Let $D \in L^1(\cN_q, \tau)_+$ be any faithful normal density (possibly unbounded and without
bounded inverse), and let $(\rho_\epsilon)_{|\epsilon| < \epsilon_0} \subset L^1(\cN_q, \tau)_+$
be any family of positive normal densities with $\rho_0 = D$ and difference quotients
$X_\epsilon := (\rho_\epsilon - D)/\epsilon \in L^1(\cN_q, \tau)_{\mathrm{sa}}$ ($\epsilon \neq 0$).
\begin{enumerate}
  \item \textbf{(Weak-convergence lower semicontinuity.)} If
    $\eta \in L^1(\cN_q, \tau)_{\mathrm{sa}}$ satisfies $\tau(X_\epsilon A) \to \tau(\eta A)$ as
    $\epsilon \to 0$ for every $A \in \bigcup_{n \ge 1} (\cN_n)_{\mathrm{sa}}$, then
    \begin{equation}
      \liminf_{\epsilon \to 0} \frac{2}{\epsilon^2}\, D_{\mathrm{un}}(\rho_\epsilon \| D)
      \;\ge\; Q_D(\eta) \;\in\; [0, \infty].
      \label{eq:weak_liminf}
    \end{equation}
  \item \textbf{(Strong-BKM exact Peano second-order limit.)} If $\eta \in \fT_D$ and
    $Q_D(X_\epsilon - \eta) \to 0$ as $\epsilon \to 0$, then
    \begin{equation}
      \lim_{\epsilon \to 0} \frac{2}{\epsilon^2}\, D_{\mathrm{un}}(\rho_\epsilon \| D)
      \;=\; Q_D(\eta).
      \label{eq:strong_bkm_limit}
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Fix $n \ge 1$ and $A \in (\cN_n)_{\mathrm{sa}}$. For $\rho_{\epsilon,n} := q_n \rho_\epsilon q_n$,
the Gibbs variational inequality on $\cN_n$~\cite{Araki1977,OhyaPetz1993} gives
\[
  D_{\mathrm{un}}(\rho_{\epsilon, n} \| \sigma_n)
  \;\ge\; \tau(\rho_{\epsilon, n}\,\epsilon A)
          - \tau\!\Big(e^{\ln\sigma_n + \epsilon A} - \sigma_n\Big),
\]
where $\ln\sigma_n \in (\cN_n)_{\mathrm{sa}}$ is bounded because $n^{-1} q_n \le \sigma_n \le n q_n$.
Using the Duhamel expansion
$\tau(e^{\ln\sigma_n + \epsilon A} - \sigma_n - \epsilon\sigma_n A) = \frac{\epsilon^2}{2}\tau(A \cL_{\sigma_n}(A)) + O(|\epsilon|^3)$
and Lemma~\ref{lem:cutoff_recovery}, multiplying by $2/\epsilon^2$ yields
\[
  \liminf_{\epsilon\to 0}\frac{2}{\epsilon^2} D_{\mathrm{un}}(\rho_\epsilon \| D)
  \;\ge\; \liminf_{\epsilon\to 0}\frac{2}{\epsilon^2} D_{\mathrm{un}}(\rho_{\epsilon, n} \| \sigma_n)
  \;\ge\; 2\tau(\eta_n A) - \tau\big(A \cL_{\sigma_n}(A)\big).
\]
Taking the supremum over $A \in (\cN_n)_{\mathrm{sa}}$ and $n \ge 1$ via
Proposition~\ref{prop:TD_complete}(1) proves~\eqref{eq:weak_liminf}.

(2) By part~(1), it suffices to prove the matching $\limsup$ bound. Fix $n \ge 1$ and
$\epsilon \neq 0$ small enough that $Q_D(X_\epsilon) < \infty$, so $q_n X_\epsilon q_n \in L^2(\cN_n,\tau)$
and $q_n \rho_\epsilon q_n \in L^2(\cN_n,\tau)_+$. We separate the three limiting steps cleanly.

\emph{Step 1 (Bounded spectral truncation and shift $\alpha \downarrow 0$).}
Using the spectral functional calculus of $q_n\rho_\epsilon q_n \in L^2(\cN_n, \tau)_+$, set
$\rho_{n,R} := (q_n\rho_\epsilon q_n)\id_{[0,R]}(q_n\rho_\epsilon q_n) + R\id_{(R,\infty)}(q_n\rho_\epsilon q_n) \in (\cN_n)_+$
($R > 0$) and shift by $\alpha q_n$ ($\alpha \in (0, 1)$). Along the strictly positive bounded
segment $D_{\epsilon,\theta,n,R,\alpha} := (1-\theta)\sigma_n + \theta(\rho_{n,R} + \alpha q_n) \in (\cN_n)_+$
($\theta \in [0, 1]$), $\theta \mapsto D_{\mathrm{un}}(D_{\epsilon,\theta,n,R,\alpha}\|\sigma_n)$
is $C^2([0, 1])$ with second derivative $Q_{D_{\epsilon,\theta,n,R,\alpha}}(\rho_{n,R} + \alpha q_n - \sigma_n)$,
so Taylor's integral formula gives
\[
  D_{\mathrm{un}}(\rho_{n,R} + \alpha q_n \| \sigma_n)
  \;=\; \int_0^1 (1-\theta)\, Q_{D_{\epsilon,\theta,n,R,\alpha}}(\rho_{n,R} + \alpha q_n - \sigma_n)\, d\theta.
\]
For every $\theta \in [0, 1)$ and $\lambda > 0$, operator monotonicity of inversion on
$D_{\epsilon,\theta,n,R,\alpha} \ge (1-\theta)\sigma_n \ge (1-\theta)n^{-1} q_n$ yields
$\|(D_{\epsilon,\theta,n,R,\alpha} + \lambda q_n)^{-1}\|_\infty \le ((1-\theta)/n + \lambda)^{-1}$,
so $(1-\theta)Q_{D_{\epsilon,\theta,n,R,\alpha}}(Z) \le n\|Z\|_2^2$ uniformly in $\alpha \in (0,1)$,
$R > 0$, and $\theta \in [0, 1)$. Sending $\alpha \downarrow 0$ at fixed $R > 0$,
$(D_{\epsilon,\theta,n,R,\alpha} + \lambda q_n)^{-1} \to (D_{\epsilon,\theta,n,R} + \lambda q_n)^{-1}$
in operator norm (where $D_{\epsilon,\theta,n,R} := (1-\theta)\sigma_n + \theta\rho_{n,R}$) and
$\rho_{n,R} + \alpha q_n - \sigma_n \to \rho_{n,R} - \sigma_n$ in $L^2(\cN_n,\tau)$, so dominated
convergence in $(\lambda, \theta)$ on the right together with joint $L^1$-lower semicontinuity
of $D_{\mathrm{un}}(\cdot\|\sigma_n)$ on the left gives
$D_{\mathrm{un}}(\rho_{n,R}\|\sigma_n) \le \int_0^1 (1-\theta)Q_{D_{\epsilon,\theta,n,R}}(\rho_{n,R}-\sigma_n)\,d\theta$.

\emph{Step 2 (Monotone cutoff $R \to \infty$ and affiliated-operator majorant).}
As $R \to \infty$, $0 \le \rho_{n,R} \uparrow q_n\rho_\epsilon q_n$ in $L^2(\cN_n,\tau)$ with
$\|\rho_{n,R} - \sigma_n\|_2 \le \|q_n\rho_\epsilon q_n\|_2 + \|\sigma_n\|_2$, and the resolvents
$(D_{\epsilon,\theta,n,R} + \lambda q_n)^{-1}$ decrease monotonically in operator order to the
bounded resolvent $(D_{\epsilon,\theta,n} + \lambda q_n)^{-1} \in (\cN_n)_+$ of the positive
self-adjoint affiliated operator
$D_{\epsilon,\theta,n} := (1-\theta)\sigma_n + \theta q_n\rho_\epsilon q_n \in L^2(\cN_n,\tau)_+$,
hence converge strongly on $L^2(\cN_n,\tau)$. Defining
$Q_A(Z) := \int_0^\infty \|(A + \lambda q_n)^{-1/2} Z (A + \lambda q_n)^{-1/2}\|_2^2\,d\lambda$
for any positive self-adjoint operator $A$ affiliated with $\cN_n$, combining dominated
convergence in $(\lambda,\theta)$ on the right with joint $L^1$-lower semicontinuity of
$D_{\mathrm{un}}(\cdot\|\sigma_n)$ on the left ($\rho_{n,R} \to q_n\rho_\epsilon q_n$ in
$L^1(\cN_n,\tau)$) yields
\begin{equation}
  \frac{2}{\epsilon^2}\, D_{\mathrm{un}}(q_n \rho_\epsilon q_n \| \sigma_n)
  \;\le\; 2\int_0^1 (1-\theta)\, Q_{D_{\epsilon,\theta,n}}(q_n X_\epsilon q_n)\, d\theta.
  \label{eq:taylor_cutoff_bound}
\end{equation}
Whenever a positive self-adjoint operator $A$ affiliated with $\cN_n$ satisfies $A \ge c B > 0$
in the quadratic-form sense for a boundedly invertible $B \in (\cN_n)_+$ and $c > 0$, operator
monotonicity of inversion yields
$R_\lambda := (A + \lambda q_n)^{-1} \le (c B + \lambda q_n)^{-1} =: S_\lambda$, so
$R_\lambda^{1/2} = C_\lambda S_\lambda^{1/2}$ for a contraction $C_\lambda$ ($\|C_\lambda\|_\infty \le 1$)
and $\|R_\lambda^{1/2} Z R_\lambda^{1/2}\|_2 \le \|S_\lambda^{1/2} Z S_\lambda^{1/2}\|_2$;
integrating over $\lambda > 0$ and rescaling $\lambda \mapsto c\lambda$ gives
$Q_A(Z) \le c^{-1} Q_B(Z)$. Applying this to $D_{\epsilon,\theta,n} \ge (1-\theta)\sigma_n$
gives the uniform-in-$n$ majorant
\begin{equation}
  (1 - \theta)\, Q_{D_{\epsilon,\theta,n}}(q_n Z q_n)
  \;\le\; Q_{\sigma_n}(q_n Z q_n) \;\le\; Q_D(Z) \qquad (\forall\, Z \in \fT_D,\; \theta \in [0, 1)).
  \label{eq:unif_majorant}
\end{equation}

\emph{Step 3 (Uniform-in-$n$ resolvent convergence on the dense core).}
Fix $\delta > 0$. By Proposition~\ref{prop:TD_complete}(3), choose $m \ge 1$ and
$W \in (\cN_m)_{\mathrm{sa}}$ with $Q_D(\eta - W)^{1/2} < \delta$. For all $n \ge m$,
$q_n W q_n = W$, so the triangle inequality for $((1-\theta)Q_{D_{\epsilon,\theta,n}})^{1/2}$
and~\eqref{eq:unif_majorant} give
\begin{equation}
  \big((1-\theta)\,Q_{D_{\epsilon,\theta,n}}(q_n X_\epsilon q_n)\big)^{1/2}
  \;\le\; \big((1-\theta)\,Q_{D_{\epsilon,\theta,n}}(W)\big)^{1/2}
          + Q_D(X_\epsilon - \eta)^{1/2} + \delta.
  \label{eq:triangle_W}
\end{equation}
With $R_{\epsilon,n,\lambda} := (D_{\epsilon,\theta,n} + \lambda q_n)^{-1}$ and
$R^D_{n,\lambda} := (\sigma_n + \lambda q_n)^{-1}$, three uniform-in-$n$ ($n \ge m$) estimates
hold for every $\lambda > 0$ and $\theta \in [0, 1)$:
\begin{enumerate}
  \item[(i)] $0 \le q_m R_{\epsilon,n,\lambda} q_m,\, q_m R^D_{n,\lambda} q_m \le ((1-\theta)\sigma_m + \lambda q_m)^{-1}$,
    so both $\|q_m R_{\epsilon,n,\lambda} q_m\|_\infty$ and $\|q_m R^D_{n,\lambda} q_m\|_\infty$
    are bounded above by $((1-\theta)/m + \lambda)^{-1}$;
  \item[(ii)] $\|R_{\epsilon,n,\lambda} - R^D_{n,\lambda}\|_1 = \theta\|R_{\epsilon,n,\lambda} q_n(\rho_\epsilon - D)q_n R^D_{n,\lambda}\|_1$,
    which is at most $\theta|\epsilon|\,Q_D(X_\epsilon)^{1/2}/\lambda^2$;
  \item[(iii)] $|\tau(W R_{\epsilon,n,\lambda} W R_{\epsilon,n,\lambda}) - \tau(W R^D_{n,\lambda} W R^D_{n,\lambda})|$
    is bounded above by
    \[
      2\|W\|_\infty^2 \min\!\left\{\frac{1}{((1-\theta)/m + \lambda)^2},\;
      \frac{\theta|\epsilon|\, Q_D(X_\epsilon)^{1/2}}{\lambda^2((1-\theta)/m+\lambda)}\right\}.
    \]
\end{enumerate}
Since $\int_0^\infty \tau(W R^D_{n,\lambda} W R^D_{n,\lambda})\,d\lambda = Q_{\sigma_m}(W) = Q_D(W)$
is independent of $n \ge m$, dominated convergence in $\lambda$ gives
$\sup_{n \ge m}|Q_{D_{\epsilon,\theta,n}}(W) - Q_D(W)| \to 0$ for each $\theta \in [0, 1)$,
with uniform majorant $(1-\theta)Q_{D_{\epsilon,\theta,n}}(W) \le Q_D(W)$. Taking
$\sup_{n \ge m}$ in~\eqref{eq:taylor_cutoff_bound} via Lemma~\ref{lem:cutoff_recovery},
squaring~\eqref{eq:triangle_W}, applying dominated convergence in $\theta \in [0, 1)$, and
letting $\delta \downarrow 0$ yields
$\limsup_{\epsilon\to 0}\frac{2}{\epsilon^2} D_{\mathrm{un}}(\rho_\epsilon \| D) \le Q_D(\eta)$.
\end{proof}

\FloatBarrier
\section{Factorized Clock Transfer and the Harmonic-Divergence Deficit}
\sectionmark{Factorized Clock Transfer and Deficit}
\label{sec:factorized}

We now evaluate the second-order relative entropy for factorized perturbations
$\varphi_\epsilon \otimes \rho_C$ in the $\pi$-realization~\eqref{eq:cp_gens}, where the matter
state varies along a bounded centered direction while the clock stays in a fixed normal state
$\rho_C$. This establishes the exact lower transfer kernel $K_{\rho_C}(s) < K_{\mathrm{BKM}}(s)$.

\subsection{Exact \texorpdfstring{$L^1$}{L1} Density, Spectral Transfer Kernel, and Uniform Cubic Remainder}
\label{sec:factorized_hessian}

Let $y = y^* \in \cM$ be bounded with $\omega(y) = 0$ and $c := \|y\|_\infty > 0$. For
$|\epsilon| < c^{-1}$, $z_\epsilon := (\id + \epsilon JyJ)^{1/2} \in \cM'_+$ defines the
$\omega$-dominated affine state path on $\cM$:
\begin{equation}
  \varphi_\epsilon(a) \;:=\; \langle z_\epsilon \Omega, a z_\epsilon \Omega\rangle
  \;=\; \omega(a) + \epsilon\langle\Omega, (JyJ)a\Omega\rangle,
  \qquad (1 - c|\epsilon|)\omega \le \varphi_\epsilon \le (1 + c|\epsilon|)\omega.
  \label{eq:dominated_family}
\end{equation}
For any normal clock state $\rho_C = \sum_r \lambda_r |f_r\rangle\langle f_r|$ on $L^2(\R_+)$,
set $A_r := M_{e^{x/2} f_r(x)} \in L^2(\widehat{\cM}, \tau)$ ($\|A_r\|_2 = 1$). By
Lemma~\ref{lem:lp_lq_transfer} ($p=q=2$) and Tomita's identity $JyJ\Omega = e^{-K/2}y\Omega$,
$\Phi_{\varphi_\epsilon, \rho_C} := (\varphi_\epsilon \otimes \rho_C)|_{\widehat{\cM}}$ has
exact $L^1(\widehat{\cM}, \tau)_+$ Radon--Nikodym density
\begin{equation}
  \hat\rho(\epsilon) \;=\; D + \epsilon\dot\rho
  \;=\; \sum_r \lambda_r\, A_r\big(e_+\pi(\id + \epsilon y)e_+\big) A_r^*,
  \qquad (1 - c|\epsilon|)D \le \hat\rho(\epsilon) \le (1 + c|\epsilon|)D,
  \label{eq:rho_exact}
\end{equation}
with $\supp(\hat\rho(\epsilon)) = q = \id_{\{P>0\}}$ for $|\epsilon| < c^{-1}$. Under a common
Borel energy-dependent phase transformation $f_r(x) \mapsto u(x) f_r(x)$ ($|u(x)| = 1$), the
density transforms by unitary conjugation $\hat\rho(\epsilon) \mapsto u(x)\hat\rho(\epsilon)u(x)^*$,
leaving its support $q$, the relative entropy $S_{\widehat{\cM}}(\hat\rho(\epsilon)\|D)$, and
the factorized transfer kernel invariant. In particular, every \emph{pure} clock
$\rho_C = |f\rangle\langle f|$ carrying an arbitrary phase profile has
$|G_{\rho_C, s}(u)|^2 = P(u)P(u+s)$ and therefore attains the pure envelope $K_{\rho_C} = K_P$;
contraction $K_{\rho_C}(s) < K_P(s)$ can arise only from mixed-state dephasing, and is strict
at a fixed $s \neq 0$ if and only if the ensemble vectors $v(u)$ and $v(u+s)$ fail to be
collinear on a positive-measure subset of $\Omega_s$ (in particular, a mixed clock combining
two pure states with identical $P$ and relative phase $e^{2\pi i x/s_0}$ still attains
$K_{\rho_C}(s_0) = K_P(s_0)$ at $s = s_0$).

Choosing Borel representatives of each $f_r$ vanishing on $(-\infty, 0)$ such that
$v(x) := (\sqrt{\lambda_r}f_r(x))_r$ obeys $\|v(x)\|_{\ell^2}^2 = P(x) < \infty$ everywhere,
define the jointly Borel Gram kernel
$G_{\rho_C, s}(u) := \langle v(u), v(u+s)\rangle_{\ell^2}$ (obeying $|G_{\rho_C, s}(u)|^2 \le P(u)P(u+s)$;
by isometric equivalence of ensemble decompositions of $\rho_C$, $|G_{\rho_C, s}(u)|^2$ is
independent of the chosen decomposition up to a Lebesgue null set for each fixed $s \in \R$)
and, with $\Omega_s := \{u \in \R : P(u) > 0,\; P(u+s) > 0\}$, the \emph{factorized transfer kernel}
\begin{equation}
  K_{\rho_C}(s) \;:=\; \int_{\Omega_s} \frac{|G_{\rho_C, s}(u)|^2}{L\big(P(u),\, e^s P(u+s)\big)}\,du
  \;\le\; K_P(s) \;:=\; \int_{\Omega_s} \frac{P(u) P(u+s)}{L\big(P(u),\, e^s P(u+s)\big)}\,du.
  \label{eq:K_rhoC_def}
\end{equation}
We compare $K_{\rho_C}$ against the pure Gibbs equilibrium kernel $K_{P_{\mathrm{eq}}}$ and the
three standard Petz monotone kernels~\cite{Petz1996,LesniewskiRuskai1999} on $\cM$ (continuously
extended to~$1$ at $s = 0$):
\begin{equation}
  K_{P_{\mathrm{eq}}}(s) = \min(1, e^{-s}), \quad
  K_{\mathrm{SLD}}(s) = \frac{2}{1+e^s}, \quad
  K_{\mathrm{BKM}}(s) = \frac{s}{e^s - 1}, \quad
  K_{\mathrm{RLD}}(s) = \frac{1 + e^{-s}}{2}.
  \label{eq:four_kernels}
\end{equation}
By~\eqref{eq:tomita_quad} at $a = b = y = y^*$, $d\mu_y(s)$ obeys KMS symmetry
$d\mu_y(-s) = e^{-s}d\mu_y(s)$, so all BKM-weighted modular moments
$\int_{\R} |s|^m K_{\mathrm{BKM}}(s)\,d\mu_y(s) < \infty$ ($m \ge 0$) are finite, and on $\cM$
itself $\left.\frac{d^2}{d\epsilon^2}S_{\cM}(\varphi_\epsilon\|\omega)\right|_0 = g_{\mathrm{BKM}}(y) = \int_{\R} K_{\mathrm{BKM}}(s)\,d\mu_y(s) \le \|y\Omega\|^2$.
Indeed, setting $X := JyJ \in \cM'_{\mathrm{sa}}$ ($\|X\|_\infty = c$, $\langle\Omega, X\Omega\rangle = 0$,
$X\Omega = e^{-K/2}y\Omega$) and $M_\epsilon := z_\epsilon^2 = \id + \epsilon X \in \cM'_+$
($|\epsilon| < c^{-1}$), $S_{\omega,\varphi_\epsilon}(a z_\epsilon\Omega) = a^*\Omega = S_\omega z_\epsilon^{-1}(a z_\epsilon\Omega)$
gives $\Delta_{\omega,\varphi_\epsilon} = z_\epsilon^{-1}\Delta_\omega z_\epsilon^{-1}$; using
$-\ln u = \int_0^\infty ((u+\lambda)^{-1} - (1+\lambda)^{-1})\,d\lambda$,
$z_\epsilon(z_\epsilon^{-1}\Delta_\omega z_\epsilon^{-1} + \lambda)^{-1}z_\epsilon = M_\epsilon R_{\epsilon,\lambda} M_\epsilon$
($R_{\epsilon,\lambda} := (\Delta_\omega + \lambda M_\epsilon)^{-1}$, $R_\lambda := (\Delta_\omega+\lambda)^{-1}$),
and the exact resolvent identity
$M_\epsilon R_{\epsilon,\lambda} M_\epsilon - R_\lambda = \epsilon(X R_\lambda + R_\lambda X - \lambda R_\lambda X R_\lambda) + \epsilon^2(\id - \lambda R_\lambda) X R_{\epsilon,\lambda} X (\id - \lambda R_\lambda)$
evaluated on $\Omega$ ($R_\lambda\Omega = (1+\lambda)^{-1}\Omega$, $\langle\Omega, X\Omega\rangle = 0$) yields
\begin{equation}
  S_{\cM}(\varphi_\epsilon\|\omega)
  \;=\; \epsilon^2 \int_0^\infty \frac{1}{(1+\lambda)^2}\,
        \big\langle X\Omega,\, (\Delta_\omega + \lambda M_\epsilon)^{-1} X\Omega\big\rangle\,d\lambda
  \qquad (|\epsilon| < c^{-1}).
  \label{eq:matter_exact_relent}
\end{equation}
On $|\epsilon| < c^{-1}$, factoring
$R_{\epsilon,\lambda} = R_\lambda^{1/2}(\id + \epsilon\lambda R_\lambda^{1/2} X R_\lambda^{1/2})^{-1} R_\lambda^{1/2}$
and noting $\|\lambda R_\lambda^{1/2} X R_\lambda^{1/2}\|_\infty \le \|\lambda^{1/2} R_\lambda^{1/2}\|_\infty^2\|X\|_\infty \le c$
uniformly in $\lambda > 0$, the Neumann series
$(\id + \epsilon\lambda R_\lambda^{1/2} X R_\lambda^{1/2})^{-1} = \sum_{n=0}^\infty (-\epsilon)^n(\lambda R_\lambda^{1/2} X R_\lambda^{1/2})^n$
converges in operator norm uniformly in $\lambda > 0$ on every compact disk $|\epsilon| \le r < c^{-1}$,
with $n$-th integrand bounded by $c^n (1+\lambda)^{-2}\langle X\Omega, R_\lambda X\Omega\rangle$.
Hence $\epsilon \mapsto S_{\cM}(\varphi_\epsilon\|\omega)$ is real-analytic on $(-c^{-1}, c^{-1})$
with exact second derivative
$\left.\frac{d^2}{d\epsilon^2}S_{\cM}(\varphi_\epsilon\|\omega)\right|_0 = 2\int_0^\infty (1+\lambda)^{-2}\langle X\Omega, R_\lambda X\Omega\rangle\,d\lambda = 2\int_{\R} e^{-s}I(e^{-s})\,d\mu_y(s)$,
where $I(a) := \int_0^\infty (1+\lambda)^{-2}(a+\lambda)^{-1}\,d\lambda = (a - 1 - \ln a)/(a-1)^2$,
and KMS symmetrization ($d\mu_y(-s) = e^{-s}d\mu_y(s)$) gives
$e^{-s}I(e^{-s}) + I(e^s) = \frac{s}{e^s - 1} = K_{\mathrm{BKM}}(s)$ identically
(cf.~\cite{Araki1976,OhyaPetz1993,LesniewskiRuskai1999}).
For the exponential clock family $P_\lambda(x) = \lambda e^{-\lambda x}\id_{x\ge 0}$
($\lambda > 0$), direct integration of~\eqref{eq:K_rhoC_def} yields
\begin{equation}
  K_{P_\lambda}(s) \;=\; \min(1, e^{-s})\,\frac{(1-\lambda)|s|}{1 - e^{-(1-\lambda)|s|}}
  \qquad (\lambda \neq 1),
  \label{eq:exp_clock_closed}
\end{equation}
continuously extended to~$1$ at $s = 0$ and to $K_{P_{\mathrm{eq}}}(s) = \min(1, e^{-s})$ as
$\lambda \to 1$, interpolating strictly monotonically in $\lambda$ between $K_{\mathrm{BKM}}(s)$
($\lambda \to 0^+$) and $K_{P_{\mathrm{eq}}}(s)$ ($\lambda = 1$).

\begin{theorem}[Factorized Crossed-Product Hessian, Cubic Remainder, and Tracial Entropy Chain Rule]
\label{thm:factorized_hessian}
Let $\cM$ be any $\sigma$-finite von Neumann algebra in standard form with faithful normal
state $\omega$, $y = y^* \in \cM$ with $\omega(y) = 0$ and $c := \|y\|_\infty > 0$, and
$\rho_C$ any normal clock state on $L^2(\R_+)$. Set
$S(\epsilon) := S_{\widehat{\cM}}(\Phi_{\varphi_\epsilon,\rho_C}\|\Phi_0)$ and
$H_{\rho_C}(y) := \int_{\R} K_{\rho_C}(s)\,d\mu_y(s)$. Then:
\begin{enumerate}
  \item $S \in C^{2,1}([-1/(2c), 1/(2c)])$ with $S(0) = S'(0) = 0$, $S''(0) = H_{\rho_C}(y)$,
    and uniform cubic Taylor remainder bound
    \begin{equation}
      \left| S(\epsilon) - \frac{\epsilon^2}{2}\int_{\R} K_{\rho_C}(s)\,d\mu_y(s) \right|
      \;\le\; \frac{4}{3}\, c^3 |\epsilon|^3 \qquad \forall\, |\epsilon| \le \frac{1}{2c}.
      \label{eq:uniform_cubic}
    \end{equation}
  \item For every $h \in (0, c^{-1})$, the symmetric finite difference
    $H_{\mathrm{FD}}(h) := (S(h) + S(-h))/h^2$ obeys the exact positivity invariant
    \begin{equation}
      0 \;\le\; \frac{H_{\mathrm{FD}}(h) - H_{\rho_C}(y)}{H_{\rho_C}(y)}
      \;\le\; \frac{c^2 h^2}{2(1 - c^2 h^2)} \qquad (\text{when } H_{\rho_C}(y) > 0).
      \label{eq:sym_fd_invariant}
    \end{equation}
  \item Whenever $\Delta S(\rho_C) = D_{\mathrm{KL}}(P\|P_{\mathrm{eq}}) < \infty$, the tracial
    entropy satisfies $S_\tau(\Phi_{\varphi_\epsilon,\rho_C}) = -\Delta S(\rho_C) - S(\epsilon)$
    for all $|\epsilon| < c^{-1}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $\rho_n(\epsilon) := q_n \hat\rho(\epsilon) q_n = \sigma_n + \epsilon\eta_n$ and
$F_n(\epsilon) := D_{\mathrm{un}}(\rho_n(\epsilon) \| \sigma_n)$. Since
$\tau(\dot\rho h(x)) = \omega(y)\int P h = 0$, we have $\tau(\eta_n) = 0$ and
$F_n(\epsilon) \uparrow S(\epsilon)$ by Lemma~\ref{lem:cutoff_recovery}. Because
$(1 - c|\epsilon|)\sigma_n \le \rho_n(\epsilon) \le (1 + c|\epsilon|)\sigma_n$ on $\cN_n$,
$R_\lambda(\epsilon) := (\rho_n(\epsilon) + \lambda q_n)^{-1}$ is smooth in $\epsilon$, giving
$F_n(0) = F_n'(0) = 0$, $F_n''(\epsilon) = \int_0^\infty \tau(\eta_n R_\lambda \eta_n R_\lambda)\,d\lambda$,
and $F_n'''(\epsilon) = -2\int_0^\infty \tau(\eta_n R_\lambda \eta_n R_\lambda \eta_n R_\lambda)\,d\lambda$.

Writing $K_\epsilon := \rho_n(\epsilon)^{-1/2}\eta_n\rho_n(\epsilon)^{-1/2}$
($\|K_\epsilon\|_\infty \le c/(1 - c|\epsilon|)$) and $B_\lambda := \rho_n(\epsilon) R_\lambda$,
cyclicity of $\tau$, noncommutative H\"older's inequality, and $\int_0^\infty a^k(a+\lambda)^{-k}\,d\lambda = a/(k-1)$
($k \ge 2$) yield uniformly in $n$:
$0 \le F_n''(0) \le c^2$ and $|F_n'''(\epsilon)| \le \|K_\epsilon\|_\infty^3 \tau(\rho_n(\epsilon)) \le c^3/(1-c|\epsilon|)^3 \le 8c^3$
for $|\epsilon| \le 1/(2c)$. Arzel\`a--Ascoli yields $S \in C^{2,1}([-1/(2c), 1/(2c)])$
with $|S(\epsilon) - \frac{1}{2}\epsilon^2 S''(0)| \le \frac{8c^3}{6}|\epsilon|^3 = \frac{4}{3}c^3|\epsilon|^3$.
Evaluating $F_n''(0)$ on $E_n := \{x \ge 0 : 1/n \le e^x P(x) \le n\}$ with
$R_\lambda := (\sigma_n + \lambda q_n)^{-1} = (e^x P(x)+\lambda)^{-1}q_n$, consider the finite
partial sums $\eta_{n,M} := \sum_{r=1}^M \lambda_r q_n A_r \pi(y) A_r^* q_n \in (\cN_n)_{\mathrm{sa}}$.
Since $-c\sigma_n \le \eta_{n,M} \le c\sigma_n$ gives $\|\eta_{n,M}\|_\infty \le c n$ uniformly
in $M$ while $\|\eta_n - \eta_{n,M}\|_1 \le c\sum_{r>M}\lambda_r \to 0$, interpolation
$\|\eta_n - \eta_{n,M}\|_2^2 \le \|\eta_n - \eta_{n,M}\|_\infty \|\eta_n - \eta_{n,M}\|_1$ yields
$\eta_{n,M} \to \eta_n$ in $L^2(\cN_n,\tau)$ with $\|\eta_{n,M}\|_2^2 \le c^2 n$ uniformly in $M$.
Since $\|R_\lambda\|_\infty \le (n^{-1}+\lambda)^{-1}$, dominated convergence in $\lambda > 0$
gives $F_n''(0) = \lim_{M\to\infty}\int_0^\infty \tau(\eta_{n,M} R_\lambda \eta_{n,M} R_\lambda)\,d\lambda$.
By cyclicity of $\tau$ on each finite sum,
$\tau(\eta_{n,M} R_\lambda \eta_{n,M} R_\lambda) = \sum_{r,r'=1}^M \lambda_r \lambda_{r'}\,\Tr_\rtimes(h_{r',r;\lambda}(x)\pi(y)h_{r,r';\lambda}(x)\pi(y))$,
where $h_{r',r;\lambda}(x) := \id_{E_n}(x)e^x\overline{f_{r'}(x)}f_r(x)/(e^x P(x)+\lambda) \in L^2(\R, e^{-x}dx)$
(since $\lambda_{r'}|f_{r'}(x)|^2 \le P(x)$ and $e^x P(x) \in [1/n, n]$ on $E_n$).
Applying Lemma~\ref{lem:lp_lq_transfer} ($p = q = 2$, $a = b = y$) and substituting $v = u - s$
gives, term by term,
\begin{align*}
  &\int_0^\infty \Tr_\rtimes\!\big(h_{r',r;\lambda}\pi(y) h_{r,r';\lambda}\pi(y)\big)\,d\lambda \\
  &\qquad \;=\; \int_{\R} d\mu_y(s) \int_{\R} \id_{E_n}(v)\id_{E_n}(v+s)\,
        \frac{\overline{f_r(v)}f_r(v+s)\,f_{r'}(v)\overline{f_{r'}(v+s)}}{L(P(v),\, e^s P(v+s))}\,dv,
\end{align*}
using $\int_0^\infty e^v(e^v P(v)+\lambda)^{-1}(e^{v+s}P(v+s)+\lambda)^{-1}\,d\lambda = L(P(v), e^s P(v+s))^{-1}$.
By Cauchy--Schwarz, the $M$-th partial-sum integrand is dominated in absolute value by the
nonnegative majorant
\[
  \id_{E_n}(v)\id_{E_n}(v+s)\,
  \frac{\big(\sum_{r=1}^\infty \lambda_r |f_r(v)f_r(v+s)|\big)^2}{L(P(v),\, e^s P(v+s))}
  \;\le\; \id_{E_n}(v)\id_{E_n}(v+s)\,\frac{P(v)P(v+s)}{L(P(v),\, e^s P(v+s))},
\]
whose integral over $v$ is bounded by $K_P(s) \le e^{-s/2} \le 1 + e^{-s}$ (integrable against
$d\mu_y$ by~\eqref{eq:tomita_quad}). Dominated convergence as $M \to \infty$ therefore yields
\[
  F_n''(0) \;=\; \int_{\R} d\mu_y(s)\int_{\R} \id_{E_n}(v)\id_{E_n}(v+s)\,
                 \frac{|G_{\rho_C, s}(v)|^2}{L(P(v),\, e^s P(v+s))}\,dv,
\]
and monotone convergence as $n \to \infty$ ($\id_{E_n}(v)\id_{E_n}(v+s) \uparrow \id_{\Omega_s}(v)$)
gives $S''(0) = \int_{\R} K_{\rho_C}(s)\,d\mu_y(s)$.

For~(2), $F_n^{(2j)}(0) = (2j-1)!\int_0^\infty \tau(T_\lambda^{2j})\,d\lambda \ge 0$ with
$T_\lambda := (\sigma_n+\lambda q_n)^{-1/2}\eta_n(\sigma_n+\lambda q_n)^{-1/2}$ obeying
$\|T_\lambda\|_\infty \le c$; summing the convergent even Taylor series on $|h| < c^{-1}$ and
sending $n \to \infty$ yields~\eqref{eq:sym_fd_invariant}. For~(3), since
$\tau(\eta_n \ln\sigma_n) = 0$, $D_{\mathrm{un}}(\rho_n \| q_n) = D_{\mathrm{un}}(\rho_n \| \sigma_n) + D_{\mathrm{un}}(\sigma_n \| q_n)$,
and monotone cutoff recovery against $q$ gives $S_\tau(\Phi_{\varphi_\epsilon,\rho_C}) = -\Delta S(\rho_C) - S(\epsilon)$.
\end{proof}

\subsection{Harmonic-Divergence Deficit, Input--Output Contraction, and Mean-Energy Floor}
\label{sec:petz_and_deficit}

Rewriting $1 - K_P(s)/K_{\mathrm{BKM}}(s)$ as an exact harmonic-divergence average shows why
every finite-energy clock strictly contracts the observed Hessian below $g_{\mathrm{BKM}}(y)$
and establishes the universal $1/\EC^2$ lower bound on the factorized deficit.

\begin{proposition}[Equilibrium Ordering, Exact Harmonic-Divergence Deficit, and Mean-Energy Floor]
\label{prop:petz_and_deficit}
Let $\cM, \omega, y$ be as in Theorem~\ref{thm:factorized_hessian}.
\begin{enumerate}
  \item \textbf{Pointwise ordering at Gibbs equilibrium:} For $P_{\mathrm{eq}}(x) = e^{-x}\id_{x\ge 0}$,
    the kernel $K_{P_{\mathrm{eq}}}(s) = \min(1, e^{-s})$ obeys
    $0 < K_{P_{\mathrm{eq}}}(s) < K_{\mathrm{SLD}}(s) < K_{\mathrm{BKM}}(s) < K_{\mathrm{RLD}}(s)$
    with $K_{P_{\mathrm{eq}}}(s)/K_{\mathrm{BKM}}(s) = (1 - e^{-|s|})/|s|$ for all $s \neq 0$
    (and $K_{\rho_C}(s) \le K_{P_{\mathrm{eq}}}(s)$ for every mixed clock with density
    $P_{\mathrm{eq}}$). Integrating against $d\mu_y$ yields
    \[
      H_{P_{\mathrm{eq}}}(y) \;\le\; g_{\mathrm{SLD}}(y) \;\le\; g_{\mathrm{BKM}}(y) \;\le\; g_{\mathrm{RLD}}(y) = \|y\Omega\|^2,
    \]
    with all three inequalities strict iff $y \notin \cM_\omega$.
  \item \textbf{Exact harmonic-divergence deficit and strict contraction:} For every
    probability density $P \in L^1(\R)$ ($P \ge 0$, $\int_{\R} P = 1$) and every $s \neq 0$,
    with $d\tilde\nu_s(t) := K_{\mathrm{BKM}}(s)^{-1}(t + (1-t)e^s)^{-1}\,dt$ and
    $\alpha(t) := t/(t + (1-t)e^s) \in (0, 1)$,
    \begin{equation}
      \varepsilon_P(s) \;:=\; 1 - \frac{K_P(s)}{K_{\mathrm{BKM}}(s)}
      \;=\; \int_0^1 \alpha(t)(1-\alpha(t))\, I_{\alpha(t)}(P; s)\, d\tilde\nu_s(t) \;\in\; (0, 1],
      \label{eq:harmonic_deficit}
    \end{equation}
    where $I_\alpha(P; s) := \int_{\R} \frac{(P(u)-P(u+s))^2}{\alpha P(u) + (1-\alpha)P(u+s)}\,du$.
    Hence $K_{\rho_C}(s) \le K_P(s) < K_{\mathrm{BKM}}(s)$ strictly for every normal clock
    $\rho_C$ and $s \neq 0$, $K_{P*Q}(s) \ge \max(K_P(s), K_Q(s))$ by joint concavity of
    $(u,v) \mapsto uv/L(u,v)$, and
    \begin{equation}
      A(s) \;:=\; \int_0^1 \alpha(t)(1-\alpha(t))\, d\tilde\nu_s(t)
      \;=\; \frac{\sinh s - s}{4 s \sinh^2(s/2)}
      \;=\; \frac{c(|s|)}{s^2} \;\in\; (0, 1/6),
      \label{eq:A_s_def}
    \end{equation}
    with $c(u) := \frac{u(\sinh u - u)}{4\sinh^2(u/2)} \in (0, u^2/6)$ ($u > 0$, $c(0)=0$).
  \item \textbf{Profile-independent mean-energy floor:} For every normal clock $\rho_C$ on
    $L^2(\R_+)$ with finite mean $\EC < \infty$ and shift total variation
    $V_s(P) := \frac{1}{2}\int_{\R}|P(u)-P(u+s)|\,du$,
    \begin{equation}
      1 - \frac{K_{\rho_C}(s)}{K_{\mathrm{BKM}}(s)} \;\ge\; \varepsilon_P(s)
      \;\ge\; 4 A(s)\, V_s(P)^2 \;\ge\; \frac{c(|s|)}{(\EC + |s|/2)^2} \qquad (s \neq 0).
      \label{eq:factorized_mean_lb}
    \end{equation}
    Integrating against $d\nu_y^{\mathrm{BKM}}(s) := K_{\mathrm{BKM}}(s)\,d\mu_y(s)/g_{\mathrm{BKM}}(y)$
    over $[-\Lambda, \Lambda]$ (for any $\Lambda > 0$ with $\mu_y([-\Lambda,\Lambda]\setminus\{0\}) > 0$)
    gives $\fE_{\rho_C}(y) \ge C_{y,\Lambda}/(\EC + \Lambda/2)^2$ with
    $C_{y,\Lambda} := \int_{[-\Lambda,\Lambda]} c(|s|)\,d\nu_y^{\mathrm{BKM}}(s) > 0$.
\end{enumerate}
\end{proposition}

\begin{remark}[Interpretation of $H_{P_{\mathrm{eq}}}(y) < g_{\mathrm{SLD}}(y)$]
\label{rem:dpi_interpretation}
Inequality~(1) compares the BKM metric of the \emph{output} crossed-product state
$\Phi_{\varphi_\epsilon,\rho_{\mathrm{eq}}}$ on $\widehat{\cM}$ against the Petz SLD metric of
the \emph{input} matter state $\varphi_\epsilon$ on $\cM$. It does not violate Petz's
classification of monotone metrics on a fixed algebra: for every normal clock $\rho_C$, the
factorized lift $\varphi \mapsto (\varphi \otimes \rho_C)|_{\widehat{\cM}}$ is a normal
state-preserving quantum channel (coinciding with the Petz recovery map of~\cite{FaulknerSperanza2024}
for a pure positive wavefunction $f = \sqrt{P}$ in the Type~$\mathrm{II}_\infty$ setting; on
the positive-energy corner $e_+$, pure phase-carrying clocks still achieve $K_{\rho_C} = K_P$,
whereas mixed clocks can incur additional dephasing contraction $K_{\rho_C} < K_P$). Uhlmann's
data-processing inequality therefore permits the output BKM curvature on $\widehat{\cM}$ to
drop below every monotone curvature on $\cM$---quantified at $P_{\mathrm{eq}}$ by the
suppression factor $(1 - e^{-|s|})/|s|$ (e.g.\ a $36.8\%$ loss at $s = 1$). Notice also that
while $g_{\mathrm{SLD}}(y)$ sets the sharp operational quantum Cram\'er--Rao precision limit
for local measurements on $\cM$~\cite{FrobMuch2026}, $H_{P_{\mathrm{eq}}}(y)$ measures the
output BKM relative-entropy curvature on $\widehat{\cM}$ rather than operational estimation
variance.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:petz_and_deficit}]
(1) Direct integration yields $K_{P_{\mathrm{eq}}}(s) = \min(1, e^{-s})$, and the pointwise
strict chain follows from $2t < e^t - e^{-t} < t(e^t + e^{-t})$ ($t > 0$). Separation of
$\Omega$ implies $y \in \cM_\omega \iff \mu_y(\R\setminus\{0\}) = 0$.

(2) Writing $L(a, b)^{-1} = \int_0^1 (ta + (1-t)b)^{-1}\,dt$, factoring
$t P(u) + (1-t)e^s P(u+s) = (t + (1-t)e^s)(\alpha(t)P(u) + (1-\alpha(t))P(u+s))$, and applying
$\frac{pq}{\alpha p + (1-\alpha)q} = ((1-\alpha)p + \alpha q) - \alpha(1-\alpha)\frac{(p-q)^2}{\alpha p + (1-\alpha)q}$
together with $\int_{\R} P = 1$ yields~\eqref{eq:harmonic_deficit}. Because
$\alpha a + (1-\alpha)b - \alpha(1-\alpha)(\sqrt{a} + \sqrt{b})^2 = (\alpha\sqrt{a} - (1-\alpha)\sqrt{b})^2 \ge 0$,
each integrand obeys $\alpha(1-\alpha)(a - b)^2/(\alpha a + (1-\alpha)b) \le (\sqrt{a} - \sqrt{b})^2$,
so $\varepsilon_P(s) \le H_{\mathrm{sq}}(P; s) := \int_{\R}(\sqrt{P(u)} - \sqrt{P(u+s)})^2\,du$.
No $P \in L^1(\R)$ with $\int P = 1$ is $s$-periodic for $s \neq 0$, hence $I_\alpha(P; s) > 0$
and $\varepsilon_P(s) \in (0, 1]$. Substituting $w = t + (1-t)e^s$ evaluates~\eqref{eq:A_s_def},
and power-series comparison gives $A(s) < 1/6$.

(3) Cauchy--Schwarz on $I_\alpha(P; s)$ against $m_\alpha = \alpha P + (1-\alpha)P(\cdot + s)$
gives $I_\alpha(P; s) \ge 4 V_s(P)^2$. For $s > 0$ and $F(x) := \int_{-\infty}^x P(u)\,du$,
$F(x) - F(x-s) \le \int_{\R}(P(u) - P(u-s))_+\,du = V_s(P)$. Since $F(0) = 0$, induction gives
$F(ks) \le k V_s(P)$, and summing over $k = 1, \dots, M := \lfloor 1/V_s(P)\rfloor$
($\theta := 1/V_s(P) - M \in [0, 1)$) yields
\begin{equation}
  \EC \;=\; \int_0^\infty (1 - F(t))\,dt
  \;\ge\; \sum_{k=1}^M s(1 - k V_s)
  \;=\; s\left(\frac{1}{2 V_s} - \frac{1}{2} + \frac{V_s}{2}\theta(1-\theta)\right)
  \;\ge\; s\left(\frac{1}{2 V_s} - \frac{1}{2}\right),
  \label{eq:tv_mean_lb}
\end{equation}
so $V_s(P) \ge |s|/(2(\EC + |s|/2))$, proving~\eqref{eq:factorized_mean_lb} and its integrated
form.
\end{proof}

\FloatBarrier
\section{Correlated Geometry and Minimum-BKM Tangent Lifting}
\sectionmark{Correlated Geometry and Minimum-BKM Lifting}
\label{sec:correlated_entanglement}

Section~\ref{sec:factorized} showed that factorized perturbations strictly contract the
observed Hessian below $g_{\mathrm{BKM}}(y)$. We now remove the factorization assumption and
ask whether arbitrary matter--clock entanglement can eliminate this distortion. In the quantum
reference frame (QRF) crossed-product literature, De~Vuyst, Eccles, H\"ohn, and
Kirklin~\cite{DeVuystEcclesHoehnKirklin2025} recently analyzed how clock--field entanglement
alters the \emph{first-order} tracial von Neumann entropy and observer-dependent entanglement
accounting; here we analyze the \emph{second-order} Araki relative-entropy Hessian for
arbitrarily entangled matter--clock tangents. The answer depends sharply on the constraint
imposed: holding fixed only the \emph{unobserved kinematical marginal} on $\cM \otimes \id$
allows correlated dressings to depress the observed Hessian further (and commutant unitaries to
erase it completely), whereas enforcing the \emph{observed dressed-matter response} on
$\cE_+(\cM)$ reverses the inequality via the dual data-processing direction
$\cE_+^* : \widehat{\cM}_* \to \cM_*$ and pushes the minimal BKM tangent-lifting cost strictly
\emph{above} $g_{\mathrm{BKM}}(y)$.

\subsection{Unitary \texorpdfstring{$L^2$}{L2}-Implementation, Correlated \texorpdfstring{$3\times 3$}{3x3} Hessian, and Kinematical Indeterminacy}
\label{sec:correlated_3x3}

\begin{theorem}[Unitary $L^2$-Implementation and Correlated $3\times 3$ Block Hessian]
\label{thm:correlated_3x3}
Let $\cM$ be $\sigma$-finite in standard form on $\cH$ with cyclic separating vector $\Omega$.
\begin{enumerate}
  \item \textbf{(Unitary $L^2$-implementation of arbitrary entangled vectors.)} The linear map
    \begin{equation}
      W : \sum_{k=1}^m (J a_k^* J\Omega)\otimes f_k \;\longmapsto\;
      V_\Psi := \sum_{k=1}^m A_k \pi(a_k) \;\in\; e_+ L^2(\cM_\rtimes, \Tr_\rtimes)
      \label{eq:unitary_W}
    \end{equation}
    ($a_k \in \cM$, $f_k \in L^2(\R_+)$, $A_k := M_{e^{x/2} f_k(x)} \in L^2(\widehat{\cM}, \tau)$)
    extends to a unitary operator
    $W : \cH \otimes L^2(\R_+) \xrightarrow{\;\sim\;} e_+ L^2(\cM_\rtimes, \Tr_\rtimes)$
    satisfying $\tau(V_\Psi V_\Psi^* X) = \langle\Psi, X\Psi\rangle$ for every
    $X \in \widehat{\cM}$. Hence every $\Psi \in \cH \otimes L^2(\R_+)$ implements the exact
    observed density $\hat\rho_\Psi = V_\Psi V_\Psi^* \in L^1(\widehat{\cM}, \tau)_+$ with
    $\tau(\hat\rho_\Psi) = \|\Psi\|^2$.
  \item \textbf{(Correlated $3\times 3$ block Hessian and orthogonal clock decoupling.)}
    Fix pure $f \in L^2(\R_+)$ ($\|f\|_2 = 1$, $P = |f|^2$), bounded
    $y = y^*, w = w^* \in \cM$ with $\omega(y) = \omega(w) = 0$, Borel
    $\phi \in L^\infty(\R_+; \C)$, and real $h \in L^\infty(\R_+; \R)$ with $\E_P[h] = 0$.
    For $\epsilon = (\epsilon_1, \epsilon_2, \epsilon_3) \in \R^3$, set
    $B(\epsilon) := \frac{\epsilon_1}{2}\pi(y) + \frac{\epsilon_2}{2}\phi(x)\pi(w) + \frac{\epsilon_3}{2} h(x) \in \cM_\rtimes$,
    $Z(\epsilon) := \|A_f(\id + B(\epsilon))\|_2^2$, and
    $V(\epsilon) := Z(\epsilon)^{-1/2} A_f(\id + B(\epsilon))$.
    Then $Z(\epsilon) = 1 + O(|\epsilon|^2)$, $\hat\rho(\epsilon) := V(\epsilon)V(\epsilon)^*$
    is a normalized density on $\cN_q$, and along every $u \in \R^3$,
    $S(tu) := S_{\widehat{\cM}}(\hat\rho(tu) \| D)$ obeys
    $\lim_{t\to 0} \frac{2}{t^2} S(tu) = u^\top \mathbf{H} u$, where
    \begin{equation}
      \mathbf{H} \;=\; \begin{pmatrix} H_{MM} & H_{ME} & 0 \\ H_{EM} & H_{EE} & 0 \\ 0 & 0 & H_{CC} \end{pmatrix},
      \label{eq:3x3_hessian}
    \end{equation}
    with $H_{MM} = \int_{\R} K_P(s)\,d\mu_y(s)$, $H_{CC} = \int_0^\infty P(x) h(x)^2\,dx$,
    $H_{MC} = H_{EC} = 0$, and
    \begin{align}
      H_{ME} &= \operatorname{Re}\!\int_{\R} d\langle y\Omega, E_K(s) w\Omega\rangle
        \int_{\Omega_s} \frac{\phi(v) + \overline{\phi(v+s)}}{2}\, \frac{P(v)P(v+s)}{L(P(v), e^s P(v+s))}\, dv,
        \label{eq:HME_exact} \\
      H_{EE} &= \int_{\R} d\mu_w(s)
        \int_{\Omega_s} \frac{|\phi(v) + \overline{\phi(v+s)}|^2}{4}\, \frac{P(v)P(v+s)}{L(P(v), e^s P(v+s))}\, dv.
        \label{eq:HEE_exact}
    \end{align}
    For $w = y$ and $\E_P[\operatorname{Re}\phi] = 0$, every direction $u = (1, \alpha, 0)$
    leaves both first-order kinematical marginals fixed ($\dot\varphi = \dot\varphi_y$ on
    $\cM\otimes\id$, $\dot\rho_C = 0$ on $\id\otimes\cB(L^2(\R_+))$); whenever $H_{EE} > 0$,
    the Schur complement
    $H_{\mathrm{Schur}} := \inf_{\alpha \in \R} (H_{MM} + 2\alpha H_{ME} + \alpha^2 H_{EE}) = H_{MM} - H_{ME}^2/H_{EE}$
    obeys $H_{\mathrm{Schur}} < H_{MM}$ strictly iff $H_{ME} \neq 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By~\eqref{eq:trace_def} and antiunitarity of $J$ ($J\Omega = \Omega$), we compute
$\Tr_\rtimes((A_k\pi(a_k))^* A_l\pi(a_l)) = \omega(a_l a_k^*)\langle f_k, f_l\rangle = \langle J a_k^* J\Omega, J a_l^* J\Omega\rangle\langle f_k, f_l\rangle$,
so $W$ extends to an isometry on $\cH \otimes L^2(\R_+)$ because $\cM'\Omega$ is dense in $\cH$.
To prove surjectivity onto $e_+ L^2(\cM_\rtimes, \Tr_\rtimes)$, note that by covariance
$\lambda(t)\pi(a)\lambda(-t) = \pi(\sigma_t^\omega(a))$, the finite linear span $\cA_0$ of
$\{\lambda(t)\pi(a) : t \in \R,\; a \in \cM\}$ is a unital $*$-subalgebra whose $\sigma$-weak
closure is $\cM_\rtimes$. For every bounded $X \in \cM_\rtimes$, Kaplansky's density theorem
yields a bounded net $(X_\alpha) \subset \cA_0$ converging strong-$*$ to $X$. Because
$\Tr_\rtimes(e_+) = 1 < \infty$, the map $Y \mapsto e_+ Y$ is strong-$*$-to-$L^2$ continuous on
bounded sets ($\|e_+(X_\alpha - X)\|_2^2 = \Tr_\rtimes(e_+(X_\alpha - X)(X_\alpha - X)^* e_+) \to 0$),
so $e_+ X_\alpha \to e_+ X$ in $L^2(\cM_\rtimes, \Tr_\rtimes)$. Moreover,
$e_+\lambda(t)\pi(a) = A_{f_t}\pi(a) \in \operatorname{ran}(W)$ with
$f_t(x) := e^{-x/2} e^{itx}\id_{[0,\infty)}(x) \in L^2(\R_+)$. Finally, any
$Z \in e_+ L^2(\cM_\rtimes, \Tr_\rtimes)$ is approximated in $L^2$ by its bounded spectral
truncations $Z \id_{[0,R]}(|Z|) = e_+(Z\id_{[0,R]}(|Z|))$; since $\operatorname{ran}(W)$ is
closed, $\operatorname{ran}(W) = e_+ L^2(\cM_\rtimes, \Tr_\rtimes)$. Matching
$\tau(V_\Psi V_\Psi^* X) = \langle\Psi, X\Psi\rangle$ on $X = e_+\pi(b)e^{itx}e_+$ via
Lemma~\ref{lem:lp_lq_transfer} proves~(1).

(2) Clearly $Z(tu) = 1 + t^2\|A_f B_u\|_2^2$ ($B(tu) = t B_u$) since $\omega(y) = \omega(w) = 0$
and $\E_P[h] = 0$. For $\eta_u := A_f(B_u + B_u^*)A_f^* = u_1\eta_M + u_2\eta_E + u_3\eta_C$,
the difference-quotient remainder $X_u(t) - \eta_u = \frac{\hat\rho(tu)-D}{t} - \eta_u$ obeys
$-\alpha_u |t| D \le X_u(t) - \eta_u \le \alpha_u |t| D$, whence $Q_D(X_u(t) - \eta_u) \le \alpha_u^2 t^2 \to 0$.
(Note that this path is operator-dominated, unlike the affiliated-observable path of
Theorem~\ref{thm:unbounded_completion}(3) which uses the non-dominated Theorem~\ref{thm:nondom_limit}(2)
essentially.) Theorem~\ref{thm:nondom_limit}(2) then gives $\lim_{t\to 0}\frac{2}{t^2}S(tu) = Q_D(\eta_u)$.
To evaluate the block entries on $E_n = \{1/n \le e^x P(x) \le n\}$ with
$R_\lambda := (\sigma_n + \lambda q_n)^{-1} = (e^x P(x) + \lambda)^{-1} q_n$, note that
$q_n\eta_M q_n = q_n A_f\pi(y)A_f^* q_n$,
$q_n\eta_E q_n = \frac{1}{2} q_n A_f(\phi(x)\pi(w) + \pi(w)\overline{\phi(x)})A_f^* q_n$, and
$q_n\eta_C q_n = q_n D h(x) q_n$. Because $h(x)$ commutes with $R_\lambda$ and $\omega(y) = \omega(w) = 0$,
$\tau(\eta_M R_\lambda \eta_C R_\lambda) = \omega(y)\int_{E_n}\frac{e^{2x}P(x)^2 h(x)}{(e^x P(x)+\lambda)^2}\,dx = 0$
and similarly $\tau(\eta_E R_\lambda \eta_C R_\lambda) = \omega(w)\int_{E_n}\frac{e^{2x}P(x)^2 h(x)\operatorname{Re}\phi(x)}{(e^x P(x)+\lambda)^2}\,dx = 0$,
giving $H_{MC} = H_{EC} = 0$, while
$\int_0^\infty \tau(\eta_C R_\lambda \eta_C R_\lambda)\,d\lambda = \int_{E_n} P(x) h(x)^2\,dx \uparrow \int_0^\infty P h^2 = H_{CC}$.
For $H_{ME}$ and $H_{EE}$, cyclicity of $\tau$ and Lemma~\ref{lem:lp_lq_transfer} ($p = q = 2$)
convert $\phi(x)\pi(w) + \pi(w)\overline{\phi(x)}$ into the symmetrized factor
$\phi(v) + \overline{\phi(v+s)}$ after substituting $v = u - s$ and integrating over
$\lambda \in (0, \infty)$ via $\int_0^\infty e^v(e^v P(v)+\lambda)^{-1}(e^{v+s}P(v+s)+\lambda)^{-1}\,d\lambda = L(P(v), e^s P(v+s))^{-1}$;
sending $n \to \infty$ by dominated convergence ($\phi \in L^\infty$) yields~\eqref{eq:HME_exact}--\eqref{eq:HEE_exact}.
For $w = y$ and $\E_P[\operatorname{Re}\phi] = 0$, $\dot\Psi = \frac{1}{2}(JyJ\Omega)\otimes(1+\alpha\phi)f$
fixes both first-order kinematical marginals.
\end{proof}

\begin{proposition}[Kinematical-Marginal Indeterminacy via Commutant Unitaries]
\label{prop:commutant_cloaking}
\leavevmode
\begin{enumerate}
  \item Whenever $B \in \cM_\rtimes$ satisfies $q(B + B^*)q = 0$, the bounded skew-adjoint
    operator $G := qBq + qB(1-q) - (1-q)B^* q \in \cM_\rtimes$ ($qG = qB$) generates the unitary
    group $U_t := e^{tG} \in U(\cM_\rtimes)$ and normalized vector path $\Psi(t) := W^{-1}(A_f U_t)$
    whose observed state on $\widehat{\cM}$ is identically invariant for all $t \in \R$:
    $\hat\rho_{\Psi(t)} = A_f U_t U_t^* A_f^* = D$ and $S_{\widehat{\cM}}(\hat\rho_{\Psi(t)} \| D) \equiv 0$.
  \item If $y = y_+ + y_- \in \cM_{\mathrm{sa}}$ is a nonzero bounded modular eigenoperator pair
    at frequencies $\pm s_0$ ($s_0 > 0$, $\sigma_t^\omega(y_\pm) = e^{\mp i t s_0} y_\pm$) and
    $P = P_{\mathrm{eq}}$, extending $r(x) := \coth(s_0/2)\,(-1)^{\lfloor x/s_0\rfloor}$ to the
    full real line enforces $r(x)\pi(y) = -\pi(y)r(x)$ in $\cM_\rtimes$, so
    $U_\epsilon = \exp(\frac{\epsilon}{2} r(x)\pi(y)) \in U(\cM_\rtimes)$ gives
    $V_\epsilon V_\epsilon^* \equiv D$ while its unobserved kinematical matter marginal has
    first-order tangent $\E_{P_{\mathrm{eq}}}[r]\,\dot\varphi_y = \dot\varphi_y$ (hence
    $H_{\mathrm{Schur}} = 0$ for $\phi = r - 1$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $G^* = -G$ and $qG = qB$ give $A_f G = A_f B$ and $\hat\rho_{\Psi(t)} = A_f U_t U_t^* A_f^* = D$.
(2) Global antiperiodicity $r(x \pm s_0) = -r(x)$ gives $r(x)\pi(y) = -\pi(y)r(x)$, so
$G = \frac{1}{2}r(x)\pi(y)$ is skew-adjoint; geometric summation yields
$\E_{P_{\mathrm{eq}}}[r] = \coth(s_0/2)\frac{1-e^{-s_0}}{1+e^{-s_0}} = 1$.
\end{proof}

Right-multiplication $V \mapsto V U_t$ acts in the commutant of $\widehat{\cM}$ on
$e_+ L^2(\cM_\rtimes, \Tr_\rtimes)$: it leaves the observed state on $\widehat{\cM}$ (and thus
the dressed response $\tau(\eta\,\cE_+(b)) \equiv 0$) unchanged while rotating the unobserved
kinematical marginal on $\cM \otimes \id$. (When $K$ has purely continuous spectrum away
from~$0$, exact nonzero-frequency bounded eigenoperators do not exist.) This motivates
imposing the physically observed dressed-matter constraint on $\cE_+(\cM)$.

\subsection{Araki--Gibbs Dual Transfer Kernel and Minimum-BKM Tangent Lifting}
\label{sec:optimal_recovery}

Since $\cE_+ : \cM \to \widehat{\cM}$ is normal UCP, its predual $\cE_+^* : \widehat{\cM}_* \to \cM_*$
is a state-preserving quantum channel, so Uhlmann's data-processing inequality in the reverse
direction forces every observed tangent reproducing $\dot\varphi_y$ on $\cE_+(\cM)$ to have
BKM norm at least $g_{\mathrm{BKM}}(y)$. By Proposition~\ref{prop:TD_complete}(4), the Riesz
pairing $\tau(\eta\,\cE_+(a)) = \langle\eta, \cL_D(q\cE_+(a)q)\rangle_{Q_D}$ turns minimizing
$Q_D(\eta)$ subject to $\tau(\eta\,\cE_+(b)) = \dot\varphi_y(b)$ ($\forall b \in \cM$) into an
exact orthogonal projection inside $(\fT_D, Q_D^{1/2})$, yielding the explicit dual lifting kernel
$K_P^{\mathrm{opt}}(s)$ (for brevity, we refer to this variational problem as minimum-BKM tangent
lifting, or constrained optimal lifting).

\begin{theorem}[Araki--Gibbs Dual Kernel and Exact Minimum-BKM Tangent Lifting]
\label{thm:optimal_recovery}
Let $\cM$ be any $\sigma$-finite von Neumann algebra in standard form with faithful normal
state $\omega$, and let $\rho_C$ be any normal clock state on $L^2(\R_+)$ with energy density
$P \in L^1(\R_+)$, support $q = \id_{\{P>0\}}$, and reference density $D = e^x P(x) \in L^1(\cN_q,\tau)_+$.
\begin{enumerate}
  \item \textbf{(Araki--Gibbs dual transfer kernel and polarized identity.)} For every bounded
    $a = a^* \in \cM$ with $\omega(a) = 0$, set $A := q\cE_+(a)q \in (\cN_q)_{\mathrm{sa}}$ and
    let $\Phi_0^{\epsilon A} := Z(\epsilon)^{-1}\widetilde{\Phi}_0^{\epsilon A}$ be the
    normalized Araki bounded perturbation of $\Phi_0$ on $\cN_q$~\cite{Araki1973,Araki1976,OhyaPetz1993}.
    Then $\epsilon \mapsto S_{\widehat{\cM}}(\Phi_0^{\epsilon A} \| \Phi_0)$ is real-analytic
    on $\R$ with exact second derivative
    \begin{equation}
      \left.\frac{d^2}{d\epsilon^2} S_{\widehat{\cM}}\big(\Phi_0^{\epsilon A} \,\|\, \Phi_0\big)\right|_{\epsilon=0}
      \;=\; Q_D\big(\cL_D(A)\big)
      \;=\; \int_0^1 \tau\big(D^{1-t} A D^t A\big)\,dt
      \;=\; \int_{\R} \widetilde{K}_P(s)\, d\mu_a(s),
      \label{eq:araki_gibbs_hess}
    \end{equation}
    where the \emph{dual transfer kernel}
    \begin{equation}
      \widetilde{K}_P(s) \;:=\; e^{-s}\int_{\Omega_s} L\big(P(v),\, e^s P(v+s)\big)\,dv
      \;=\; \int_0^1 e^{-ts}\left(\int_{\R} P(v)^t P(v+s)^{1-t}\,dv\right)dt
      \label{eq:Ktilde_def}
    \end{equation}
    satisfies $\widetilde{K}_P(-s) = e^s \widetilde{K}_P(s)$,
    $\widetilde{K}_{P_{\mathrm{eq}}}(s) = \min(1, e^{-s})$, and the strict upper bound
    $\widetilde{K}_P(s) < K_{\mathrm{BKM}}^\vee(s) = (1 - e^{-s})/s$ for all $s \neq 0$. More
    generally, for all $a, b \in \cM$,
    \begin{equation}
      \tau\big(\cL_D(q\cE_+(a^*)q)\,\cE_+(b)\big)
      \;=\; \int_{\R} \widetilde{K}_P(s)\, d\langle a\Omega, E_K(s) b\Omega\rangle.
      \label{eq:polarized_transfer}
    \end{equation}
  \item \textbf{(Exact variational infimum, feasibility, uniqueness, and tangent-level
    attainment.)} For any centered $y \in \cM_{\mathrm{sa}} \setminus \cM_\omega$, define the
    \emph{minimum-BKM lifting kernel}
    \begin{equation}
      K_P^{\mathrm{opt}}(s) \;:=\; \frac{e^{-s}}{\widetilde{K}_P(s)}
      \;=\; \left(\int_{\Omega_s} L\big(P(v),\, e^s P(v+s)\big)\,dv\right)^{-1}
       \;\in\; \big(K_{\mathrm{BKM}}(s),\, \infty\big] \quad (s \neq 0),
      \label{eq:Kopt_def}
    \end{equation}
    with $K_P^{\mathrm{opt}}(0) := 1$, and
    $H_P^{\mathrm{opt}}(y) := \int_{\R} K_P^{\mathrm{opt}}(s)\,d\mu_y(s) \in (g_{\mathrm{BKM}}(y), \infty]$.
    Then
    \begin{equation}
      \inf_{\substack{\eta \in \fT_D \\ \tau(\eta\,\cE_+(b)) = \dot\varphi_y(b)\;\forall b \in \cM}} Q_D(\eta)
      \;=\; H_P^{\mathrm{opt}}(y) \;>\; g_{\mathrm{BKM}}(y).
      \label{eq:opt_infimum}
    \end{equation}
    Operationally, by Theorem~\ref{thm:nondom_limit}(1), \emph{every} family of normalized
    positive states $\Phi_\epsilon$ on $\widehat{\cM}$ ($\Phi_0$ at $\epsilon = 0$) whose weak
    $L^1$-tangent $\eta$ reproduces $\tau(\eta\,\cE_+(b)) = \dot\varphi_y(b)$ ($\forall b \in \cM$)
    obeys $\liminf_{\epsilon\to 0}\frac{2}{\epsilon^2}S_{\widehat{\cM}}(\Phi_\epsilon\|\Phi_0) \ge H_P^{\mathrm{opt}}(y)$.
    The feasible set is non-empty \emph{if and only if} $H_P^{\mathrm{opt}}(y) < \infty$, in
    which case the infimum is uniquely attained by a tangent $\eta_{\mathrm{opt}} \in \fT_D$,
    and there exists an approximating family of normalized positive Araki--Gibbs states
    $\Phi_\epsilon$ on $\widehat{\cM}$ satisfying
    $\big\|\frac{\hat\rho_\epsilon - D}{\epsilon} - \eta_{\mathrm{opt}}\big\|_1 \to 0$
    (hence matching the constraint at tangent level) and
    $\lim_{\epsilon\to 0}\frac{2}{\epsilon^2} S_{\widehat{\cM}}(\Phi_\epsilon \| \Phi_0) = H_P^{\mathrm{opt}}(y)$.
  \item \textbf{(Equilibrium ordering and Chernoff--Young lower bound.)} At Gibbs equilibrium
    $P_{\mathrm{eq}}$, $K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s) = \max(1, e^{-s})$ obeys
    \begin{equation}
      \begin{gathered}
        0 \;<\; K_{P_{\mathrm{eq}}}(s) \;<\; K_{\mathrm{SLD}}(s) \;<\; K_{\mathrm{BKM}}(s)
        \;<\; K_{\mathrm{RLD}}(s) \;<\; K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s), \\
        K_{P_{\mathrm{eq}}}(s)\,K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s) \;=\; e^{-s}
      \end{gathered}
      \label{eq:eq_ordering}
    \end{equation}
    for all $s \neq 0$. Moreover, for every normal clock on $L^2(\R_+)$ with finite mean energy
    $\EC < \infty$ and every $s \neq 0$,
    \begin{equation}
      \Delta_P^{\mathrm{opt}}(s) \;=\; 1 - \frac{K_{\mathrm{BKM}}(s)}{K_P^{\mathrm{opt}}(s)}
      \;\ge\; \frac{\tanh(|s|/4)}{|s|}\, H_{\mathrm{sq}}(P; s)
      \;\ge\; \frac{|s|\,\tanh(|s|/4)}{4(\EC + |s|/2)^2} \;>\; 0,
      \label{eq:pointwise_opt_obstruction}
    \end{equation}
    and integrating against $d\nu_y^{\mathrm{BKM}}$ over $[-\Lambda, \Lambda]$ via Jensen's
    inequality (for any $\Lambda > 0$ with $\mu_y([-\Lambda, \Lambda]\setminus\{0\}) > 0$) yields
    $\Delta_P^{\mathrm{opt}}(y) \ge B_{y,\Lambda}^{\mathrm{opt}}/(\EC + \Lambda/2)^2$
    with $B_{y,\Lambda}^{\mathrm{opt}} := \int_{[-\Lambda,\Lambda]} \frac{|s|\tanh(|s|/4)}{4}\,d\nu_y^{\mathrm{BKM}}(s) > 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Because $\Phi_0|_{\cN_q}$ is a faithful normal state on the finite von Neumann algebra
$\cN_q$ (regardless of whether $D \in L^1(\cN_q, \tau)_+$ is bounded or boundedly invertible)
and $A = q\cE_+(a)q \in (\cN_q)_{\mathrm{sa}}$ is bounded, standard Araki bounded perturbation
theory on the GNS representation $(L^2(\cN_q, \tau), \Omega_0 = D^{1/2})$~\cite{Araki1973,Araki1976,OhyaPetz1993}
applies directly: the Dyson expansion
\[
  \Omega(\epsilon A) \;:=\; \sum_{n=0}^\infty \epsilon^n \int_{0 \le s_1 \le \dots \le s_n \le 1/2}
    \Delta_{\Phi_0}^{s_1} A \Delta_{\Phi_0}^{s_2 - s_1} A \cdots \Delta_{\Phi_0}^{s_n - s_{n-1}} A \Omega_0\, ds_1 \cdots ds_n
\]
converges absolutely in $L^2(\cN_q, \tau)$ for all $\epsilon \in \C$ (bounded by
$e^{|\epsilon|\|A\|_\infty/2}$ since $\Delta_{\Phi_0}^s(X) = D^s X D^{-s}$ acts on $D^{1/2}$
with $\|\Delta_{\Phi_0}^{s_1}A\cdots A D^{1/2}\|_2 \le \|A\|_\infty^n$ by noncommutative H\"older's
inequality), and $\widetilde\Phi_0^{\epsilon A}(B) = \langle\Omega(\epsilon A), B\Omega(\epsilon A)\rangle$
has Radon--Nikodym density $\tilde\rho(\epsilon) = |\Omega(\epsilon A)^*|^2 = \Omega(\epsilon A)\Omega(\epsilon A)^*$
in $L^1(\cN_q, \tau)_+$. Consequently, $Z(\epsilon) = \|\Omega(\epsilon A)\|_2^2$ and
$S_{\cN_q}(\Phi_0^{\epsilon A}\|\Phi_0) = \epsilon\Phi_0^{\epsilon A}(A) - \ln Z(\epsilon)$ are
real-analytic on $\R$. Since $\Omega(\epsilon A) = D^{1/2} + \epsilon\int_0^{1/2} D^s A D^{1/2-s}\,ds + O_{L^2}(\epsilon^2)$
and $\tau(DA) = \omega(a) = 0$ gives $Z(\epsilon) = 1 + O(\epsilon^2)$, expanding
$\hat\rho_0^{\epsilon A} = Z(\epsilon)^{-1}\Omega(\epsilon A)\Omega(\epsilon A)^*$ in
$L^1(\cN_q, \tau)$ yields $\left.\frac{d}{d\epsilon}\hat\rho_0^{\epsilon A}\right|_0 = \int_0^{1/2}(D^s A D^{1-s} + D^{1-s} A D^s)\,ds = \cL_D(A)$
in $L^1(\cN_q, \tau)$, and differentiating $S_{\cN_q}(\Phi_0^{\epsilon A}\|\Phi_0)$ twice at
$\epsilon = 0$ gives $\tau(\cL_D(A)A) = \int_0^1 \tau(D^{1-t} A D^t A)\,dt = Q_D(\cL_D(A))$ by
Proposition~\ref{prop:TD_complete}(4). Applying Lemma~\ref{lem:lp_lq_transfer} with
$p = 1/(1-t)$, $q' = 1/t$, $h_1 = D^{1-t}$, $h_2 = D^t$, and Fubini's theorem (justified by
$e^{-ts} \le 1 + e^{-s}$ and~\eqref{eq:tomita_quad}) yields~\eqref{eq:polarized_transfer}
and~\eqref{eq:Ktilde_def}. Strict H\"older inequality gives
$\int_{\R} P(v)^t P(v+s)^{1-t}\,dv < 1$ for $t \in (0, 1)$, $s \neq 0$, whence
$\widetilde{K}_P(s) < K_{\mathrm{BKM}}^\vee(s)$.

(2) Define the finite even Borel measures $d\ell(s) := e^{-s/2} d\mu_y(s)$ and
$d\nu(s) := \widetilde{K}_P(s)\,d\mu_y(s)$. For any real-valued even Schwartz function
$g \in \mathcal{S}_{\mathrm{even}}(\R; \R)$, the modularly filtered observable
$a_g := (2\pi)^{-1}\int_{\R}\widehat{g}(-t)\sigma_t^\omega(y)\,dt \in \cM_{\mathrm{sa}}$
($A_g := q\cE_+(a_g)q$) is self-adjoint (since $\overline{\widehat{g}(-t)} = \widehat{g}(t) = \widehat{g}(-t)$)
and satisfies $\dot\varphi_y(a_g) = \int_{\R} g\,d\ell$ and
$Q_D(\cL_D(A_g)) = \|g\|_{L^2(\nu)}^2$. For any feasible $\eta \in \fT_D$, Cauchy--Schwarz gives
$|\int_{\R} g\,d\ell| = |\langle\eta, \cL_D(A_g)\rangle_{Q_D}| \le Q_D(\eta)^{1/2}\|g\|_{L^2(\nu)}$,
so Riesz representation on $L^2_{\mathrm{even}}(\nu; \R)$ forces $d\ell = r\,d\nu$ with
$r(s) = e^{-s/2}/\widetilde{K}_P(s) = e^{s/2} K_P^{\mathrm{opt}}(s) \in L^2_{\mathrm{even}}(\nu; \R)$
and $Q_D(\eta) \ge \|r\|_{L^2(\nu)}^2 = H_P^{\mathrm{opt}}(y)$. Conversely, if
$H_P^{\mathrm{opt}}(y) < \infty$, pick real-valued even $g_j \in C_{c,\mathrm{even}}^\infty(\R; \R)$
with $g_j \to r$ in $L^2_{\mathrm{even}}(\nu; \R)$; then
$\eta_j := \cL_D(q\cE_+(a_{g_j})q)$ is Cauchy in $(\fT_D, Q_D^{1/2})$ with unique limit
$\eta_{\mathrm{opt}}$ obeying $Q_D(\eta_{\mathrm{opt}}) = H_P^{\mathrm{opt}}(y)$. For every
bounded $b \in \cM$, \eqref{eq:polarized_transfer} and Cauchy--Schwarz for the polarized
spectral measure give
\begin{align*}
  \big|\tau(\eta_j\,\cE_+(b)) - \dot\varphi_y(b)\big|
  &\;=\; \left|\int_{\R}(g_j - r)\widetilde{K}_P\,d\langle y\Omega, E_K(s) b\Omega\rangle\right| \\
  &\;\le\; \|g_j - r\|_{L^2(\nu)}\!\left(\int_{\R}\widetilde{K}_P\,d\mu_b\right)^{1/2}
  \;\le\; \|g_j - r\|_{L^2(\nu)}\|b\|_\infty \;\to\; 0
\end{align*}
(using $r\widetilde{K}_P = e^{-s/2}$ for $\mu_y$-a.e.\ $s$, and for any $b \in \cM$,
$\int_{\R}\widetilde{K}_P\,d\mu_b = \tau(\cL_D(q\cE_+(b^*)q)\,q\cE_+(b)q) = \int_0^1 \tau(D^{1-t}q\cE_+(b^*)q D^t q\cE_+(b)q)\,dt \le \|b\|_\infty^2$), whence
$\tau(\eta_{\mathrm{opt}}\,\cE_+(b)) = \dot\varphi_y(b)$ for all $b \in \cM$. Finally, for each
$j \ge 1$, the normalized positive Araki--Gibbs curve $\Phi_j(\epsilon) := \Phi_0^{\epsilon A_j}$
($A_j := q\cE_+(a_{g_j})q$) has $L^1$-derivative $\eta_j$ and second relative-entropy
derivative $Q_D(\eta_j)$ at $\epsilon = 0$; choosing $\delta_j \downarrow 0$ inductively so that
$\|(\hat\rho_j(\epsilon)-D)/\epsilon - \eta_j\|_1 < j^{-1}$ and
$|\frac{2}{\epsilon^2}S_{\widehat{\cM}}(\Phi_j(\epsilon)\|\Phi_0) - Q_D(\eta_j)| < j^{-1}$
for $0 < |\epsilon| \le \delta_j$, and setting $\Phi_\epsilon := \Phi_j(\epsilon)$ on the
annulus $\delta_{j+1} < |\epsilon| \le \delta_j$, yields a family of normalized positive
Araki--Gibbs states differentiable in predual norm at $\epsilon = 0$ (tangent-level local
lifting, rather than a single analytic curve or global CP recovery channel) satisfying
$\|(\hat\rho_\epsilon - D)/\epsilon - \eta_{\mathrm{opt}}\|_1 \to 0$ and
$\lim_{\epsilon\to 0}\frac{2}{\epsilon^2}S_{\widehat{\cM}}(\Phi_\epsilon\|\Phi_0) = H_P^{\mathrm{opt}}(y)$.

(3) Direct integration gives $\widetilde{K}_{P_{\mathrm{eq}}}(s) = \min(1, e^{-s})$, hence
$K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s) = \max(1, e^{-s}) > (1+e^{-s})/2 = K_{\mathrm{RLD}}(s)$
for $s \neq 0$. By the two-sided refined Young (Chernoff--Young) inequality~\cite{KittanehManasrah2010,KittanehManasrah2011}
\begin{equation}
  \min(t, 1-t)\,(\sqrt{a} - \sqrt{b})^2
  \;\le\; t a + (1-t) b - a^t b^{1-t}
  \;\le\; \max(t, 1-t)\,(\sqrt{a} - \sqrt{b})^2
  \label{eq:chernoff_young}
\end{equation}
for all $a, b \ge 0$ and $t \in [0, 1]$, integrating $a = P(v)$, $b = P(v+s)$ against $K_{\mathrm{BKM}}(s)e^{(1-t)s}\,dt$ yields
$\Delta_P^{\mathrm{opt}}(s) \ge \widehat{B}(s)\,H_{\mathrm{sq}}(P; s)$ with
$\widehat{B}(s) := \int_0^1 \min(t, 1-t) K_{\mathrm{BKM}}(s)e^{(1-t)s}\,dt = \tanh(|s|/4)/|s|$.
Cauchy--Schwarz gives $H_{\mathrm{sq}}(P; s) \ge V_s(P)^2$, and~\eqref{eq:tv_mean_lb} yields
\eqref{eq:pointwise_opt_obstruction}. Finally, Jensen's inequality for $u \mapsto u^{-1}$ against
$d\nu_y^{\mathrm{BKM}}$ gives
$1 - g_{\mathrm{BKM}}(y)/H_P^{\mathrm{opt}}(y) \ge \int_{\R}\Delta_P^{\mathrm{opt}}(s)\,d\nu_y^{\mathrm{BKM}}(s) \ge B_{y,\Lambda}^{\mathrm{opt}}/(\EC + \Lambda/2)^2$.
\end{proof}

Figure~\ref{fig:correlated_optimal} illustrates the contrast between Theorems~\ref{thm:correlated_3x3}
and~\ref{thm:optimal_recovery}: enforcing the observed dressed-matter response on $\cE_+(\cM)$
bounds every feasible entangled tangent from below by $H_P^{\mathrm{opt}}(y) > g_{\mathrm{BKM}}(y)$,
whereas fixing only the kinematical marginal permits correlated Schur depression
$H_{\mathrm{Schur}} < H_{MM}$.

\begin{remark}[Infeasibility of Factorized Tangents for the Dressed-Response Constraint]
\label{rem:factorized_infeasible}
The two-sided ordering $H_{\rho_C}(y) < g_{\mathrm{BKM}}(y) < H_P^{\mathrm{opt}}(y)$ compares
two distinct problems rather than two feasible points of the same variational program. By
Lemma~\ref{lem:lp_lq_transfer}, the factorized tangent $\dot\rho = \sum_r \lambda_r A_r\cE_+(y)A_r^*$
of Section~\ref{sec:factorized} produces the attenuated dressed-matter response
\[
  \tau\big(\dot\rho\,\cE_+(b)\big)
  \;=\; \int_{\R} e^{-s/2} C_{\rho_C}(s)\, d\langle y\Omega, E_K(s) b\Omega\rangle,
  \qquad C_{\rho_C}(s) \;:=\; \sum_r \lambda_r \langle f_r,\, f_r(\cdot + s)\rangle_{L^2(\R_+)},
\]
where $|C_{\rho_C}(s)| < 1$ for every $s \neq 0$ (no nonzero $L^2(\R_+)$ vector is
$s$-periodic). Hence $\dot\rho$ is strictly infeasible for the exact dressed-response
constraint $\tau(\eta\,\cE_+(b)) = \dot\varphi_y(b) = \int_{\R} e^{-s/2}d\langle y\Omega, E_K(s)b\Omega\rangle$
of Theorem~\ref{thm:optimal_recovery}(2), which is why the factorized lift
$H_P^{\mathrm{prod}} := H_P(y) = \int_{\R} K_P(s)\,d\mu_y(s)$ obeys
$H_P^{\mathrm{prod}} < g_{\mathrm{BKM}}(y) < H_P^{\mathrm{opt}}(y)$
in Figure~\ref{fig:correlated_optimal}(a). Applying Cauchy--Schwarz directly to the overlap
integrals links the two kernels via
$K_P(s)\widetilde{K}_P(s) \ge e^{-s}\big(\int_{\Omega_s}\sqrt{P(v)P(v+s)}\,dv\big)^2$,
with equality at Gibbs equilibrium $P_{\mathrm{eq}}$ (giving
$K_{P_{\mathrm{eq}}}(s)K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s) = e^{-s}$).
\end{remark}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\textwidth]{figs/fig2_correlated_and_optimal.pdf}
  \caption{\textbf{Minimum-BKM tangent lifting vs.\ correlated Schur-complement depression.}
  (a)~$200$ random entangled tangents on a $30$-site positive-energy clock lattice constrained
  to reproduce $\dot\varphi_y$ on $\cE_+(\cM)$: every trial lies at or above the exact
  variational minimum $H_P^{\mathrm{opt}} \approx 0.97264$, strictly above
  $g_{\mathrm{BKM}} \approx 0.95952$ and the factorized lift $H_P^{\mathrm{prod}} \approx 0.94318$.
  (b)~Correlated $3\times 3$ Hessian directional slice on compact non-invertible
  $\sin^2([1,9])$, matching direct 2D finite differences to $\le 4.2\times 10^{-8}$ with strict
  Schur depression $H_{\mathrm{Schur}} < H_{MM}$ and orthogonal clock decoupling
  $H_{MC} = H_{EC} = 0$.}
  \label{fig:correlated_optimal}
\end{figure}

\FloatBarrier
\section{Intrinsic CLPW Generalized-Entropy-Deficit Frontier}
\sectionmark{Intrinsic CLPW Entropy--Precision Frontier}
\label{sec:clpw_frontier}

The spectral transfer bounds of Sections~\ref{sec:factorized}--\ref{sec:correlated_entanglement}
hold for every $\sigma$-finite von Neumann algebra $\cM$ in the $G_N \to 0$ crossed-product
regime and penalize precision in terms of the mean positive clock energy $\EC$. Balancing $\EC$
against an external horizon-entropy scale $\Shor$ (Remark~\ref{rem:4d_diamond}) introduces
gravitational backreaction only by hand. Inside the positive-energy crossed product
$(\widehat{\cM}, \tau)$ itself, however, the algebra supplies an intrinsic tracial entropy
cost for preparing any non-thermal clock state $\rho_C$: relative to the unique maximum-entropy
tracial state $\Phi_{\mathrm{eq}} = (\omega \otimes \rho_{\mathrm{eq}})|_{\widehat{\cM}}$
($\hat\rho_{\mathrm{eq}} = \id$, $S_{\max} = S_\tau(\id) = 0$, thermal clock
$P_{\mathrm{eq}}(x) = e^{-x}\id_{x\ge 0}$ in $\beta_{\mathrm{dS}} = 1$ units), the reference
state $\Phi_0 = (\omega \otimes \rho_C)|_{\widehat{\cM}}$ has density $D = e^x P(x)$
(Section~\ref{sec:TD_space}) and $\tau(g(x)) = \int_0^\infty e^{-x} g(x)\,dx$, so direct
evaluation gives the exact tracial entropy deficit (without any slow-variation approximation)
\begin{equation}
  \begin{aligned}
    \Delta S(\rho_C) &\;:=\; S_{\max} - S_\tau(\Phi_0) \;=\; \tau(D\ln D) \\
    &\;=\; \int_0^\infty e^{-x}\cdot e^x P(x)\ln\!\big(e^x P(x)\big)\,dx
    \;=\; D_{\mathrm{KL}}(P \| P_{\mathrm{eq}}) \;\in\; [0, \infty],
  \end{aligned}
  \label{eq:clpw_DS_def}
\end{equation}
where $S_{\max} = 0$ so $S_\tau(\Phi_0) = -D_{\mathrm{KL}}(P \| P_{\mathrm{eq}})$.
This identity is exact as a tracial entropy deficit in the observer algebra $(\widehat{\cM}, \tau)$
for every $\sigma$-finite $(\cM, \omega)$. When $(\cM, \omega)$ is instantiated as the
Type~$\mathrm{III}_1$ de~Sitter static-patch algebra in the Bunch--Davies vacuum
($\omega = \Psi_{\mathrm{dS}}$, $x = -x_{\mathrm{CLPW}} \ge 0$), the compressed algebra
$\widehat{\cM}$ is the CLPW Type~$\mathrm{II}_1$ observer algebra, $\Phi_{\mathrm{eq}}$ is
empty de~Sitter (\cite[eq.~(2.13)]{CLPW2023}), and
$S_\tau(\Phi_0) = -D_{\mathrm{KL}}(P \| P_{\mathrm{eq}}) = -\EC(P) + H(P)$ reproduces eq.~(3.17)
of~\cite{CLPW2023} exactly in the vacuum-clock sector (its physical identification with
semiclassical geometric generalized entropy carries the usual $G_N \to 0$ validity regime
of~\cite{CLPW2023}). Both the tracial entropy cost $\Delta S(\rho_C)$ and the second-order
BKM curvature departures $(\fE_{\rho_C}(y), \Delta_P^{\mathrm{opt}}(y))$ thus live natively
inside $(\widehat{\cM}, \tau)$, with no external horizon-size parameter. Two interpretive
calibrations should be kept in mind throughout this section: first, in the $G_N \to 0$
crossed-product limit, $\Delta S(\rho_C)$ is an $O(1)$ algebra-intrinsic tracial entropy
bookkeeping quantity that depends only on $P$ (and is therefore blind to mixed-clock dephasing
at fixed $P$, Remark~\ref{rem:mixed_zero_deficit}), rather than a complete physical clock
resource or dynamical gravitational backreaction; second, because $\Delta S = \EC - H(P)$ with
$H(P) \le 1 + \ln \EC$, the high-accuracy leading asymptotics ($\varepsilon \downarrow 0$,
$\EC \to \infty$) in Section~\ref{sec:clpw_high_precision} are mean-energy-driven and inherit
the classical half-line Airy constant $J_*$, whereas the genuinely KL-controlled regime is the
local near-tracial ceiling ($\Delta S \to 0^+$) of Theorem~\ref{thm:clpw_pythagorean_pinning}(3)
together with the $-\frac{1}{2}\ln(1/\varepsilon)$ differential-entropy shift in
Theorem~\ref{thm:clpw_frontier}.

\subsection{Pythagorean Identity, Automatic Finite Energy, and Near-Empty-de~Sitter Ceiling}
\label{sec:clpw_pythagorean}

Define the exponential-projection KL cost and its three-term elementary upper inverse by
\begin{equation}
  \phi(E) \;:=\; E - 1 - \ln E \quad (E > 0),
  \qquad
  E_*(\Delta) \;:=\; 1 + \Delta + \ln\!\big(1 + \Delta + \sqrt{2\Delta}\big) \quad (\Delta \ge 0).
  \label{eq:phi_Estar_def}
\end{equation}
Write $E_{\max}(\Delta) := -W_{-1}(-e^{-(1+\Delta)}) \in [1, \infty)$ for the exact inverse of
$\phi|_{[1,\infty)}$ (where $W_{-1}$ is the lower real branch of the Lambert~$W$ function), and
$d_{\mathrm{KL}}(p\|q) := p\ln(p/q) + (1-p)\ln((1-p)/(1-q))$ for $p \in [0, 1]$, $q \in (0, 1)$
(with the standard continuous convention $0\ln 0 := 0$) for binary KL divergence.

\begin{theorem}[Pythagorean Decomposition, Lambert Energy Ceiling, and Near-Empty-de~Sitter Ceiling]
\label{thm:clpw_pythagorean_pinning}
Let $\rho_C$ be any normal clock state on $L^2(\R_+)$ with energy probability density
$P \in L^1(\R_+)$ and tracial entropy deficit $\Delta S(\rho_C) = D_{\mathrm{KL}}(P \| P_{\mathrm{eq}})$.
\begin{enumerate}
  \item \textbf{(Automatic finite energy and exact Pythagorean decomposition.)} Whenever
    $\Delta S(\rho_C) < \infty$, the mean positive clock energy $\EC(P) = \int_0^\infty x P(x)\,dx$
    is automatically finite, obeying
    $t\,\EC(P) \le \Delta S(\rho_C) - \ln(1 - t)$ for every $t \in (0, 1)$ (in particular
    $\EC(P) \le 2(\Delta S(\rho_C) + \ln 2)$), and $\Delta S(\rho_C)$ satisfies the exact
    information-geometric Pythagorean identity around the exponential projection
    $P_{\mathrm{Exp},\EC}(x) := \EC^{-1} e^{-x/\EC}\id_{x\ge 0}$:
    \begin{equation}
      \Delta S(\rho_C) \;=\; \phi\big(\EC(P)\big) + D_{\mathrm{KL}}\!\big(P \,\|\, P_{\mathrm{Exp},\EC}\big)
      \;\ge\; \phi\big(\EC(P)\big) \;=\; \EC(P) - 1 - \ln\EC(P) \;\ge\; 0,
      \label{eq:pythagorean}
    \end{equation}
    where $\Delta S(\rho_C) = \phi(\EC(P))$ iff $P = P_{\mathrm{Exp},\EC}$ a.e., and
    $\phi(\EC(P)) = 0$ iff $\EC(P) = 1$ (so $\Delta S(\rho_C) = 0$ iff $P = P_{\mathrm{eq}}$ a.e.;
    moreover $\Delta S(\rho_C) = \EC(P) - H(P)$ with differential entropy
    $H(P) := -\int_0^\infty P\ln P\,dx \le 1 + \ln\EC(P)$).
  \item \textbf{(Exact Lambert-$W_{-1}$ energy ceiling and elementary upper bound.)} If
    $\Delta S(\rho_C) \le \Delta$ ($\Delta \ge 0$), then
    \begin{equation}
      \EC(P) \;\le\; E_{\max}(\Delta) \;:=\; -W_{-1}\!\big(-e^{-(1+\Delta)}\big)
      \;\le\; E_*(\Delta) \;=\; 1 + \Delta + \ln\!\big(1 + \Delta + \sqrt{2\Delta}\big).
      \label{eq:lambert_ceiling}
    \end{equation}
    Here $E_{\max}(\Delta)$ is sharp (attained by $P_{\mathrm{Exp},E_{\max}(\Delta)}$), while
    the elementary upper bound $E_*(\Delta)$ satisfies $E_*(0) = 1$, matches the first-order
    expansion $1 + \sqrt{2\Delta} + O(\Delta)$ as $\Delta \to 0^+$, and agrees with
    $E_{\max}(\Delta) = \Delta + \ln\Delta + 1 + (\ln\Delta)/\Delta + O(\Delta^{-1})$ through
    all three leading terms ($O(\Delta^{-1/2})$ gap) as $\Delta \to \infty$.
  \item \textbf{(Near-empty-de~Sitter upper ceiling and sharp $\Delta S \to 0^+$ local slope.)}
    For every $s \neq 0$, write $p_{|s|} := \int_{|s|}^\infty P(x)\,dx \in [0, 1]$. Then
    \begin{equation}
      \frac{K_{\rho_C}(s)}{K_{P_{\mathrm{eq}}}(s)}
      \;\le\; \frac{K_P(s)}{K_{P_{\mathrm{eq}}}(s)}
      \;\le\; \frac{K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s)}{K_P^{\mathrm{opt}}(s)}
      \;\le\; \frac{1 + e^{|s|} p_{|s|}}{2},
      \qquad d_{\mathrm{KL}}\!\big(p_{|s|} \,\|\, e^{-|s|}\big) \;\le\; \Delta S(\rho_C).
      \label{eq:near_ds_pinning}
    \end{equation}
    At $\Delta S(\rho_C) = 0$, the energy density is necessarily $P = P_{\mathrm{eq}}$ a.e.\ and
    the observed reference state is uniquely the tracial state $\Phi_0 = \tau$; the last two
    inequalities in~\eqref{eq:near_ds_pinning} are then equalities ($= 1$), and the first
    inequality is also an equality for every pure clock with energy density $P_{\mathrm{eq}}$
    (whereas equality can fail for mixed clocks; see Remark~\ref{rem:mixed_zero_deficit}).
    Globally, binary Pinsker's inequality $2(p - q)^2 \le d_{\mathrm{KL}}(p\|q)$ gives
    $K_P(s)/K_{P_{\mathrm{eq}}}(s) \le K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s)/K_P^{\mathrm{opt}}(s) \le 1 + e^{|s|}\sqrt{\Delta S(\rho_C)/8}$;
    locally as $\Delta S \to 0^+$, both ratios obey the sharp first-order upper ceiling
    \begin{equation}
      \frac{K_P(s)}{K_{P_{\mathrm{eq}}}(s)}
      \;\le\; \frac{K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s)}{K_P^{\mathrm{opt}}(s)}
      \;\le\; 1 + \sqrt{\frac{e^{|s|} - 1}{2}\,\Delta S(\rho_C)} + O_s\!\big(\Delta S(\rho_C)\big),
      \label{eq:sharp_near_ds_slope}
    \end{equation}
    which is attained to exact first order by the explicit two-step exponential family
    $P_\delta(x) := e^{-x}\big(1 + \delta(\id_{x \ge |s|} - e^{-|s|})\big)\id_{x \ge 0}$
    ($\delta \downarrow 0$). (The $O_s(\Delta S)$ remainder in~\eqref{eq:sharp_near_ds_slope} is
    pointwise in $s$, not uniform over unbounded $s$, so~\eqref{eq:sharp_near_ds_slope} is a
    fixed-frequency bound rather than an integrated bound over arbitrary $\mu_y$.)
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For any $t \in (0, 1)$, set $a := 1 - t \in (0, 1)$ and $Q_a(x) := a e^{-a x}\id_{x\ge 0}$.
By pointwise Gibbs nonnegativity $p\ln(p/q) - p + q \ge 0$ ($p \ge 0$, $q > 0$), for every
$x \ge 0$,
\[
  0 \;\le\; t x P(x) \;\le\; P(x)\big(\ln P(x) + x\big) - P(x) + Q_a(x) - (\ln a)\,P(x).
\]
Because the right-hand side is integrable on $[0, \infty)$ whenever $\Delta S(\rho_C) < \infty$,
$x \mapsto x P(x)$ is automatically integrable on $[0, \infty)$, and integrating over $[0, \infty)$
yields $t\,\EC(P) \le \Delta S(\rho_C) - \ln(1 - t)$. Next, with $\EC > 0$ and
$P_{\mathrm{Exp},\EC}(x) = \EC^{-1} e^{-x/\EC}\id_{x\ge 0}$, expanding
$\ln(e^x P(x)) = \ln(P(x)/P_{\mathrm{Exp},\EC}(x)) + (1 - \EC^{-1})x - \ln\EC$ and integrating
against $P(x)\,dx$ gives~\eqref{eq:pythagorean} identically, with $D_{\mathrm{KL}} \ge 0$ and
equality iff $P = P_{\mathrm{Exp},\EC}$ a.e.

(2) For $\Delta \ge 0$, set $u := \sqrt{2\Delta} \ge 0$ (so $\Delta = u^2/2$). By the truncated
exponential series $e^u \ge 1 + u + u^2/2 = 1 + \Delta + u$, taking logarithms gives
$\ln(1 + \Delta + u) \le u$, hence $E_*(\Delta) = 1 + \Delta + \ln(1 + \Delta + u) \le 1 + \Delta + u$.
Taking logarithms once more yields $\ln E_*(\Delta) \le \ln(1 + \Delta + u)$, so
\[
  \phi\big(E_*(\Delta)\big) \;=\; E_*(\Delta) - 1 - \ln E_*(\Delta)
  \;=\; \Delta + \ln(1 + \Delta + u) - \ln E_*(\Delta) \;\ge\; \Delta.
\]
Since $\phi$ is strictly increasing on $[1, \infty)$ with $\phi(E_{\max}(\Delta)) = \Delta$ and
$\phi(E) \le \Delta$ for $E = \EC(P)$, we obtain $\EC(P) \le E_{\max}(\Delta) \le E_*(\Delta)$
(trivially if $\EC \le 1$, and by monotonicity on $[1, \infty)$ otherwise).

(3) By KMS symmetry of $K_P$, $K_{P_{\mathrm{eq}}}$, $\widetilde{K}_P$, and $K_P^{\mathrm{opt}}$,
it suffices to assume $s > 0$. Setting $a := P(v)$ and $b := e^s P(v+s)$ ($v \ge 0$), the
elementary mean chain $\sqrt{ab} \le L(a,b) \le \frac{a+b}{2}$ implies
$ab/L(a,b) \le L(a,b) \le \frac{a+b}{2}$ pointwise on $[0, \infty)$ (with equality at $a = b$).
Integrating over $v \ge 0$ and multiplying by $e^{-s}$ gives
\begin{align*}
  K_P(s) &\;=\; e^{-s}\int_0^\infty \frac{ab}{L(a,b)}\,dv
  \;\le\; \widetilde{K}_P(s) \;=\; e^{-s}\int_0^\infty L(a,b)\,dv \\
  &\;\le\; \frac{e^{-s}}{2}\!\left(1 + e^s\int_s^\infty P(u)\,du\right)
  \;=\; \frac{e^{-s} + p_s}{2}.
\end{align*}
Dividing by $K_{P_{\mathrm{eq}}}(s) = e^{-s}$ and using $K_P^{\mathrm{opt}}(s) = e^{-s}/\widetilde{K}_P(s)$
and $K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s) = 1$ yields the first chain in~\eqref{eq:near_ds_pinning}.
The binary-event data-processing inequality for the indicator $\id_{[s,\infty)}$ gives
$d_{\mathrm{KL}}(p_s \| e^{-s}) \le D_{\mathrm{KL}}(P \| P_{\mathrm{eq}}) = \Delta S(\rho_C)$.
Since $f(p) := d_{\mathrm{KL}}(p\|q) - 2(p-q)^2$ satisfies $f(q) = f'(q) = 0$ and
$f''(p) = \frac{(1-2p)^2}{p(1-p)} \ge 0$ on $(0, 1)$, Pinsker's inequality gives
$p_s - e^{-s} \le \sqrt{\Delta S / 2}$, hence $\frac{1 + e^s p_s}{2} \le 1 + e^s\sqrt{\Delta S/8}$.
Near $p_s = q := e^{-s}$, expanding $d_{\mathrm{KL}}(p_s \| q) = \frac{(p_s - q)^2}{2 q(1-q)} + O(|p_s - q|^3)$
gives $\frac{e^s}{2}(p_s - q) \le \frac{e^s}{2}\sqrt{2 q(1-q)\Delta S} + O_s(\Delta S) = \sqrt{\frac{e^s - 1}{2}\Delta S} + O_s(\Delta S)$,
proving~\eqref{eq:sharp_near_ds_slope}. For the two-step family $P_\delta$
($c_0 := 1 - \delta q$, $c_1 := 1 + \delta(1 - q)$, $\delta \in (0, q^{-1})$), direct
integration gives the exact closed forms
$\Delta S(P_\delta) = d_{\mathrm{KL}}(q c_1 \| q) = \frac{q(1-q)}{2}\delta^2 + O(\delta^3)$,
$K_{P_\delta}(s)/K_{P_{\mathrm{eq}}}(s) = (1-q)\frac{c_0 c_1}{L(c_0, c_1)} + q c_1$, and
$K_{P_{\mathrm{eq}}}^{\mathrm{opt}}(s)/K_{P_\delta}^{\mathrm{opt}}(s) = (1-q)L(c_0, c_1) + q c_1$;
since $L(c_0, c_1) = \frac{c_0+c_1}{2} - O(\delta^2)$ and $\frac{c_0 c_1}{L(c_0, c_1)} = \frac{c_0+c_1}{2} - O(\delta^2)$
while $(1-q)\frac{c_0+c_1}{2} + q c_1 = 1 + \frac{\delta(1-q)}{2}$, both ratios equal
$1 + \sqrt{\frac{e^s - 1}{2}\Delta S(P_\delta)} + O_s(\Delta S(P_\delta))$.
\end{proof}

Figure~\ref{fig:kernel_near_ds} displays both the equilibrium kernel bracket~\eqref{eq:eq_ordering}
and the near-empty-de~Sitter normalized slope convergence~\eqref{eq:sharp_near_ds_slope}.
Notice that $P_{\mathrm{eq}}$ is the unique zero-deficit \emph{energy density} (and $\Phi_0 = \tau$
is the unique zero-deficit observed reference state on $\widehat{\cM}$), while any small
tail-raising perturbation $P_\delta$ improves both $K_P(s)$ and $K_P^{\mathrm{opt}}(s)$ at the
exact rate $\sqrt{(e^{|s|}-1)/2}\,\sqrt{\Delta S}$, strictly outperforming exponential clocks
$P_\lambda$ ($\lambda < 1$, whose local slope at $s = 1$ is $1/\sqrt{2} \approx 0.707 < \sqrt{(e-1)/2} \approx 0.927$).

\begin{remark}[Mixed-Clock Dephasing at Zero Tracial Entropy Deficit]
\label{rem:mixed_zero_deficit}
The tracial entropy deficit $\Delta S(\rho_C) = D_{\mathrm{KL}}(P\|P_{\mathrm{eq}})$ depends
only on the clock energy density $P$, whereas the factorized transfer kernel $K_{\rho_C}(s)$
depends on the full kinematical clock state $\rho_C$. Consequently, at $\Delta S = 0$, the
kinematical clock state is \emph{not} unique and equality in the first inequality
of~\eqref{eq:near_ds_pinning} can fail dramatically for mixed clocks: fixing $s_0 > 0$, set $f_1(x) := e^{-x/2}\id_{x\ge 0}$,
$f_2(x) := e^{-x/2}e^{i\pi x/s_0}\id_{x\ge 0}$, and
$\rho_C := \frac{1}{2}|f_1\rangle\langle f_1| + \frac{1}{2}|f_2\rangle\langle f_2|$. Then
$P(x) = e^{-x}\id_{x\ge 0} = P_{\mathrm{eq}}(x)$, $D = \id$, and $\Delta S(\rho_C) = 0$, yet
$G_{\rho_C, s_0}(v) = \frac{1}{2}e^{-v - s_0/2}(1 + e^{i\pi}) = 0$, so $K_{\rho_C}(s_0) = 0 < e^{-s_0} = K_{P_{\mathrm{eq}}}(s_0)$.
Thus $\Delta S(\rho_C)$ is blind to clock dephasing that can annihilate a prescribed modular
frequency; however, because $K_{\rho_C} \le K_P$ for every $\rho_C$ with density $P$, pure
clocks maximize factorized transfer at any fixed $\Delta S$, so allowing mixed clocks never
improves the optimal frontier of Theorem~\ref{thm:clpw_frontier}.
\end{remark}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\textwidth]{figs/fig1_kernel_bracket_and_near_ds.pdf}
  \caption{\textbf{Two-sided kernel bracket and near-empty-de~Sitter pinning.}
  (a)~Normalized transfer ratios $K(s)/K_{\mathrm{BKM}}(s)$ across $s > 0$, displaying the
  strict equilibrium ordering
  $K_{P_{\mathrm{eq}}} < K_{\mathrm{SLD}} < K_{\mathrm{BKM}} < K_{\mathrm{RLD}} < K_{P_{\mathrm{eq}}}^{\mathrm{opt}}$
  and the non-equilibrium $\sin^2([1,9])$ two-sided bracket $K_{\sin^2} < K_{\mathrm{BKM}} < K_{\sin^2}^{\mathrm{opt}}$.
  (b)~Near-empty-de~Sitter normalized kernel gain $(\text{ratio} - 1)/\sqrt{\Delta S}$ at $s = 1$:
  both factorized and minimum-BKM lifting ratios of the two-step family $P_\delta$ converge to the
  exact universal ceiling $\sqrt{(e-1)/2} \approx 0.9269$ as $\Delta S \to 0^+$, strictly above
  the exponential family $\mathrm{Exp}(\lambda)$ ($1/\sqrt{2} \approx 0.707$) and below the
  global Pinsker ceiling $e/\sqrt{8} \approx 0.961$.}
  \label{fig:kernel_near_ds}
\end{figure}

\subsection{High-Precision Frontier Bounds and Unrestricted Sharp Leading Asymptotics}
\label{sec:clpw_high_precision}

Combining Theorem~\ref{thm:clpw_pythagorean_pinning}(1)--(2) with our mean-energy lower bounds
\eqref{eq:factorized_mean_lb} and~\eqref{eq:pointwise_opt_obstruction}---and pairing them
(without spectral bandlimitation) with the $C^1$ Gamma-$3$ clock
$P_T(x) = \frac{x^2 e^{-x/T}}{2 T^3}\id_{[0,\infty)}(x)$---yields explicit two-sided
non-asymptotic bounds on the intrinsic entropy--precision frontier.

\begin{theorem}[Intrinsic CLPW Entropy--Precision Frontier Bounds]
\label{thm:clpw_frontier}
Let $\cM$ be any $\sigma$-finite von Neumann algebra in standard form with faithful normal
state $\omega$, and let $y \in \cM_{\mathrm{sa}} \setminus \cM_\omega$ be centered
($\omega(y) = 0$) with spectral cutoff $\Lambda > 0$ satisfying
$\mu_y([-\Lambda, \Lambda]\setminus\{0\}) > 0$, so that $C_{y,\Lambda} > 0$ and
$B_{y,\Lambda}^{\mathrm{opt}} > 0$.
\begin{enumerate}
  \item \textbf{(Non-asymptotic fixed-budget lower bounds.)} For every normal clock
    $\rho_C$ on $L^2(\R_+)$ with tracial entropy deficit $\Delta S(\rho_C) \le \Delta < \infty$,
    both the factorized deficit $\fE_{\rho_C}(y)$ and the minimum-BKM lifting excess
    $\Delta_P^{\mathrm{opt}}(y)$ obey
    \begin{equation}
      \begin{aligned}
        \fE_{\rho_C}(y) &\;\ge\; \frac{C_{y,\Lambda}}{\big(E_{\max}(\Delta) + \Lambda/2\big)^2}
        \;\ge\; \frac{C_{y,\Lambda}}{\big(E_*(\Delta) + \Lambda/2\big)^2}, \\
        \Delta_P^{\mathrm{opt}}(y) &\;\ge\; \frac{B_{y,\Lambda}^{\mathrm{opt}}}{\big(E_{\max}(\Delta) + \Lambda/2\big)^2}
        \;\ge\; \frac{B_{y,\Lambda}^{\mathrm{opt}}}{\big(E_*(\Delta) + \Lambda/2\big)^2}.
      \end{aligned}
      \label{eq:clpw_fixed_budget}
    \end{equation}
    Pointwise at any $s \neq 0$, the identical bounds hold with $(C_{y,\Lambda}, B_{y,\Lambda}^{\mathrm{opt}}, \Lambda)$
    replaced by $(c(|s|),\, \frac{1}{4}|s|\tanh(|s|/4),\, |s|)$.
  \item \textbf{(Target-precision lower bound with explicit $-\frac{1}{2}\ln(1/\varepsilon)$ term.)}
    Whenever a normal clock $\rho_C$ achieves $\fE_{\rho_C}(y) \le \varepsilon$ (in the regime
    $\sqrt{C_{y,\Lambda}/\varepsilon} - \Lambda/2 \ge 1$), its tracial entropy deficit satisfies
    \begin{equation}
      \Delta S(\rho_C) \;\ge\; \phi\!\left(\sqrt{\frac{C_{y,\Lambda}}{\varepsilon}} - \frac{\Lambda}{2}\right)
      \;\ge\; \sqrt{\frac{C_{y,\Lambda}}{\varepsilon}} - \frac{1}{2}\ln\frac{1}{\varepsilon}
              - \left(1 + \frac{\Lambda}{2} + \ln\sqrt{C_{y,\Lambda}}\right).
      \label{eq:clpw_target_lb}
    \end{equation}
    The identical lower bound holds whenever $\Delta_P^{\mathrm{opt}}(y) \le \varepsilon$, with
    $C_{y,\Lambda}$ replaced by $B_{y,\Lambda}^{\mathrm{opt}}$.
  \item \textbf{(Explicit matching-order upper bounds via Gamma-$3$ and compact $\sin^2$ clocks.)}
    For every $T \ge 2$, the $C^1$ globally supported Gamma-$3$ clock
    $P_T(x) := \frac{x^2 e^{-x/T}}{2 T^3}\id_{[0,\infty)}(x)$ ($\EC(P_T) = 3T$,
    $\psi_T = \sqrt{P_T} \in H^1(\R)$, $\|\psi_T'\|_2^2 = \frac{1}{4T^2}$) has exact tracial
    entropy deficit
    \begin{equation}
      \Delta S(P_T) \;=\; 3T - \ln(3T) + \big(\ln(3/2) - 2\gamma\big)
      \qquad (\gamma \approx 0.57722 \text{ Euler--Mascheroni}),
      \label{eq:gamma3_DS}
    \end{equation}
    and obeys (without spectral bandlimitation)
    \begin{equation}
      \fE_{P_T}(y) \;\le\; \frac{M_2(y)}{4 T^2},
      \qquad
      \Delta_{P_T}^{\mathrm{opt}}(y) \;\le\; \frac{C_* \|y\Omega\|^2}{2 g_{\mathrm{BKM}}(y)\, T^2},
      \label{eq:gamma3_both_ub}
    \end{equation}
    where $M_2(y) := \int_{\R} s^2\,d\nu_y^{\mathrm{BKM}}(s) < \infty$ and
    $C_* := \sup_{s > 0} s^2 e^{s/2} K_{\mathrm{BKM}}(s) < \infty$ (the factorized bound in
    \eqref{eq:gamma3_both_ub} extends unchanged to every unbounded affiliated $Y$ of
    Theorem~\ref{thm:unbounded_completion}, whereas the minimum-BKM lifting bound applies to bounded
    $y \in \cM_{\mathrm{sa}} \setminus \cM_\omega$ as in Theorem~\ref{thm:optimal_recovery}).
    Similarly, the compact $\sin^2$ clock $P_{0,L}(x) = \frac{2}{L}\sin^2(\pi x/L)\id_{[0,L]}(x)$
    ($\EC = L/2$) obeys $\Delta S(P_{0,L}) = \frac{L}{2} - \ln(\frac{L}{2}) + (1 - 2\ln 2)$ and
    $\fE_{P_{0,L}}(y) \le \pi^2 M_2(y)/L^2$. Consequently, defining the minimum tracial entropy
    cost for target departure $\varepsilon \in (0, 1)$,
    \[
      \Delta S_{\min}^{\mathrm{prod}}(\varepsilon; y) \;:=\;
        \inf_{\fE_{\rho_C}(y) \le \varepsilon} \Delta S(\rho_C),
      \qquad
      \Delta S_{\min}^{\mathrm{opt}}(\varepsilon; y) \;:=\;
        \inf_{\Delta_P^{\mathrm{opt}}(y) \le \varepsilon} \Delta S(\rho_C),
    \]
    for every sufficiently small $\varepsilon > 0$ (such that
    $\sqrt{C_{y,\Lambda}/\varepsilon} - \Lambda/2 \ge 1$,
    $\sqrt{B_{y,\Lambda}^{\mathrm{opt}}/\varepsilon} - \Lambda/2 \ge 1$, and $T \ge 2$),
    both frontiers satisfy the explicit two-sided non-asymptotic bounds
    \begin{equation}
      \begin{aligned}
        \sqrt{\frac{C_{y,\Lambda}}{\varepsilon}} - \frac{1}{2}\ln\frac{1}{\varepsilon} - C_1(y,\Lambda)
        &\;\le\; \Delta S_{\min}^{\mathrm{prod}}(\varepsilon; y)
        \;\le\; \frac{3}{2}\sqrt{\frac{M_2(y)}{\varepsilon}} - \frac{1}{2}\ln\frac{1}{\varepsilon} + C_2(y), \\
        \sqrt{\frac{B_{y,\Lambda}^{\mathrm{opt}}}{\varepsilon}} - \frac{1}{2}\ln\frac{1}{\varepsilon} - B_1(y,\Lambda)
        &\;\le\; \Delta S_{\min}^{\mathrm{opt}}(\varepsilon; y)
        \;\le\; 3\sqrt{\frac{A_{\mathrm{opt}}(y)}{\varepsilon}} - \frac{1}{2}\ln\frac{1}{\varepsilon} + B_2(y),
      \end{aligned}
      \label{eq:clpw_frontier_asymptotic}
    \end{equation}
    where $A_{\mathrm{opt}}(y) := C_*\|y\Omega\|^2/(2 g_{\mathrm{BKM}}(y))$ and
    $C_1, C_2, B_1, B_2$ are explicit constants independent of $\varepsilon$ (namely
    $C_1 = 1 + \frac{\Lambda}{2} + \ln\sqrt{C_{y,\Lambda}}$,
    $C_2 = \ln(3/2) - 2\gamma - \ln(\frac{3}{2}\sqrt{M_2(y)})$,
    $B_1 = 1 + \frac{\Lambda}{2} + \ln\sqrt{B_{y,\Lambda}^{\mathrm{opt}}}$,
    $B_2 = \ln(3/2) - 2\gamma - \ln(3\sqrt{A_{\mathrm{opt}}(y)})$). In particular,
    $\Delta S_{\min}^{\mathrm{prod}}(\varepsilon; y) = \Theta_y(\varepsilon^{-1/2})$ and
    $\Delta S_{\min}^{\mathrm{opt}}(\varepsilon; y) = \Theta_y(\varepsilon^{-1/2})$ as
    $\varepsilon \to 0^+$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) Substitute $\EC(P) \le E_{\max}(\Delta) \le E_*(\Delta)$ from
Theorem~\ref{thm:clpw_pythagorean_pinning}(2) directly into the integrated bounds of
Proposition~\ref{prop:petz_and_deficit}(3) and Theorem~\ref{thm:optimal_recovery}(3) to
obtain~\eqref{eq:clpw_fixed_budget}. For~\eqref{eq:clpw_target_lb},
$C_{y,\Lambda}/(\EC + \Lambda/2)^2 \le \fE_{\rho_C}(y) \le \varepsilon$ implies
$\EC \ge E_0 := \sqrt{C_{y,\Lambda}/\varepsilon} - \Lambda/2 \ge 1$; monotonicity of $\phi$ on
$[1, \infty)$ gives $\Delta S(\rho_C) \ge \phi(\EC) \ge \phi(E_0)$, and
$\ln E_0 \le \ln\sqrt{C_{y,\Lambda}/\varepsilon} = \ln\sqrt{C_{y,\Lambda}} + \frac{1}{2}\ln(1/\varepsilon)$
gives~\eqref{eq:clpw_target_lb}. The minimum-BKM lifting case is identical with $B_{y,\Lambda}^{\mathrm{opt}}$.

(3) For $P_T(x) = \frac{x^2 e^{-x/T}}{2 T^3}\id_{x\ge 0}$, substituting $u = x/T$ gives
$\EC(P_T) = 3T$ and
$H(P_T) = -\int_0^\infty \frac{u^2 e^{-u}}{2}(2\ln u - u - \ln(2T))\,du = 3 + \ln(2T) - 2\psi(3) = \ln(2T) + 2\gamma$
(using $\psi(3) = \frac{3}{2} - \gamma$), yielding~\eqref{eq:gamma3_DS}. Since
$\varepsilon_{P_T}(s) \le H_{\mathrm{sq}}(P_T; s) \le s^2\|\psi_T'\|_2^2 = s^2/(4T^2)$,
integrating against $d\nu_y^{\mathrm{BKM}}$ gives $\fE_{P_T}(y) \le M_2(y)/(4T^2)$. For
$\Delta_{P_T}^{\mathrm{opt}}(y)$, the upper Chernoff--Young bound~\eqref{eq:chernoff_young}
($\max(t, 1-t) \le 1$) gives $\Delta_{P_T}^{\mathrm{opt}}(s) \le s^2/(4T^2)$ for all $s \in \R$.
For $s > 0$ and $v \ge 0$, $(v+s)^2 \ge v^2$ implies $P_T(v+s) \ge e^{-s/T} P_T(v)$, so
monotonicity and $1$-homogeneity of $L$ yield
\[
  \int_0^\infty L\big(P_T(v),\, e^s P_T(v+s)\big)\,dv
  \;\ge\; \int_0^\infty P_T(v)\, L\big(1,\, e^{(1 - T^{-1})s}\big)\,dv
  \;=\; \frac{1}{K_{\mathrm{BKM}}((1 - T^{-1})s)},
\]
hence $K_{P_T}^{\mathrm{opt}}(s) \le K_{\mathrm{BKM}}((1-T^{-1})s) \le e^{s/T} K_{\mathrm{BKM}}(s)$
for all $s > 0$ and $T \ge 2$. Therefore,
$0 \le K_{P_T}^{\mathrm{opt}}(s) - K_{\mathrm{BKM}}(s) = K_{P_T}^{\mathrm{opt}}(s)\Delta_{P_T}^{\mathrm{opt}}(s) \le \frac{s^2}{4T^2}e^{s/2} K_{\mathrm{BKM}}(s) \le \frac{C_*}{4T^2}$.
KMS symmetry folds negative frequencies to positive ones, yielding
$H_{P_T}^{\mathrm{opt}}(y) - g_{\mathrm{BKM}}(y) = 2\int_{(0,\infty)}(K_{P_T}^{\mathrm{opt}} - K_{\mathrm{BKM}})\,d\mu_y \le \frac{C_*\|y\Omega\|^2}{2T^2}$
and~\eqref{eq:gamma3_both_ub}. For compact $\sin^2$, direct integration gives
$H(P_{0,L}) = \ln(L/2) + 2\ln 2 - 1$ and $\varepsilon_{P_{0,L}}(s) \le \pi^2 s^2/L^2$. Choosing
$T = \sqrt{M_2(y)/(4\varepsilon)}$ (resp.\ $T = \sqrt{A_{\mathrm{opt}}(y)/\varepsilon}$)
in~\eqref{eq:gamma3_DS} yields the upper bounds in~\eqref{eq:clpw_frontier_asymptotic}, which
together with~\eqref{eq:clpw_target_lb} prove~\eqref{eq:clpw_frontier_asymptotic}.
\end{proof}

Notice that the two non-asymptotic bounds in~\eqref{eq:clpw_frontier_asymptotic} share the
same $\varepsilon^{-1/2}$ scaling (and each individually displays the $-\frac{1}{2}\ln(1/\varepsilon)$
differential-entropy term arising from $H(P) \le 1 + \ln\EC$), establishing
$\Delta S_{\min}(\varepsilon; y) = \Theta_y(\varepsilon^{-1/2})$ on both sides. Conceptually,
in this high-precision regime ($\EC \to \infty$), the first-law relation $\Delta S = \EC - H(P)$
with $H(P) \le 1 + \ln\EC$ makes $\Delta S_{\min} = \Theta_y(\varepsilon^{-1/2})$ equivalent to
$E_{C,\min} = \Theta_y(\varepsilon^{-1/2})$ from Sections~\ref{sec:factorized}--\ref{sec:correlated_entanglement}
(whereas the near-equilibrium regime $\Delta S \to 0^+$ of Theorem~\ref{thm:clpw_pythagorean_pinning}(3)
is controlled genuinely by the KL tail bound rather than mean energy). Because the non-asymptotic bounds~\eqref{eq:clpw_fixed_budget} route through the non-smooth
TV bound $V_s(P) \ge |s|/(2(\EC+|s|/2))$ and $c(s) < s^2/6$, the leading multiplicative
constants in the lower and upper bounds of~\eqref{eq:clpw_frontier_asymptotic} differ by at
least a factor of $\frac{3}{2}\sqrt{6} \approx 3.7$ on the factorized side (and on the
minimum-BKM lifting side, the fixed-$\EC$ deficit-to-lower-bound margins of $14$--$30\times$
in Table~\ref{tab:num_benchmarks} correspond under inverse-square scaling to square-root
leading-constant ratios of $\approx 3.7$--$5.5\times$ before taking the Gamma-$3$ upper bound).
We now close this leading-constant gap completely---first within fixed-shape smooth
$H^1_0(0,\infty)$ dilation families (Proposition~\ref{prop:airy_optimizer} and
Corollary~\ref{cor:integrated_vs_pointwise}), and then over \emph{all} unrestricted normal
clocks on $L^2(\R_+)$ (Theorem~\ref{thm:sharp_unrestricted_airy}), showing that the Dirichlet
Airy constant $J_* = \frac{16}{27}|a_1|^3$ governs the exact unrestricted leading asymptotics on
both the factorized and minimum-BKM lifting frontiers.

\begin{proposition}[Smooth Fixed-Shape Dilation Optimizer: Dirichlet Airy Ground State]
\label{prop:airy_optimizer}
Let $P_L(x) = L^{-1} p(x/L)\id_{[0,\infty)}(x)$ ($L \to \infty$) be any fixed-shape dilation
family with amplitude $\psi = \sqrt{p} \in H^1_0(0, \infty)$ ($\psi(0) = 0$, $\|\psi\|_2 = 1$,
$\int_0^\infty u p(u)\,du < \infty$, classical Fisher information
$J(p) := \int_0^\infty (p')^2/p\,du = 4\|\psi'\|_2^2 < \infty$, and
$D_{\mathrm{KL}}(p\|\mathrm{Exp}(1/\E_p[u])) < \infty$). Then for every fixed $s \neq 0$, as
$L \to \infty$,
\begin{equation}
  \varepsilon_{P_L}(s) \;=\; \frac{c(|s|)\, J(p)}{L^2} + o_s(L^{-2}),
  \qquad
  \Delta_{P_L}^{\mathrm{opt}}(s) \;=\; \frac{|s|\coth(|s|/2) - 2}{2}\,\frac{J(p)}{L^2} + o_s(L^{-2}),
  \label{eq:smooth_fisher_asymp}
\end{equation}
while $\Delta S(P_L) = \EC(P_L) - \ln\EC(P_L) + O_p(1)$ with $\EC(P_L) = L\,\E_p[u]$.
(For the Gamma-$3$ profile $p_\Gamma(u) = \frac{27}{2}u^2 e^{-3u}$, the quadratic vanishing at
$u = 0$ produces a subleading $O_s(L^{-3}\ln L)$ correction to $\Delta_{P_L}^{\mathrm{opt}}(s)$,
accounting for the mild finite-$T$ drift of $T^2\Delta_{P_T}^{\mathrm{opt}}(1.5)$ toward
$b_{\mathrm{opt}}(1.5) \approx 0.18065$ in Table~\ref{tab:num_benchmarks}.)
Consequently, at fixed $s \neq 0$, minimizing the leading $\varepsilon^{-1/2}$ coefficient of
$\Delta S(P_L)$ over all fixed-shape $H^1_0(0,\infty)$ dilation profiles $p$ is equivalent to
minimizing the dimensionless uncertainty product
$\EC(p)^2 J(p) = 4(\int_0^\infty u\psi(u)^2\,du)^2(\int_0^\infty \psi'(u)^2\,du)$. This
half-line Dirichlet Airy uncertainty minimization arises across quantum optics, positive-generator
quantum metrology, positive-Hamiltonian time--energy uncertainty relations, and statistical
dispersion theory~\cite{SummyPegg1990,BandillaPaulRitze1991,BrunettiFredenhagen2002,KiukasEtAl2012,BerryHallZwierzWiseman2012,KostalLanskyPokora2011,KostalLanskyPokora2013}
(in particular, Kostal, Lansky, and Pokora~\cite{KostalLanskyPokora2013} derived the minimum
numerically as $\approx 7.5744$); its unique minimizer up to positive dilation
$u \mapsto \lambda u$ ($\lambda > 0$) is the Dirichlet Airy ground state
\begin{equation}
  \psi_{\mathrm{Ai}}(u) \;:=\; \frac{\mathrm{Ai}(u + a_1)}{\mathrm{Ai}'(a_1)}\,\id_{[0,\infty)}(u),
  \qquad a_1 \approx -2.33811 \text{ (first zero of }\mathrm{Ai}\text{)},
  \label{eq:airy_ground}
\end{equation}
and the quantum virial theorem yields the exact closed-form sharp constant
\begin{equation}
  J_* \;:=\; \inf_{\psi \in H^1_0(0,\infty),\, \|\psi\|_2=1} \EC(\psi^2)^2\, J(\psi^2)
  \;=\; \frac{16}{27}\,|a_1|^3 \;\approx\; 7.57442,
  \label{eq:airy_sharp_const}
\end{equation}
compared with $\EC^2 J = 9.0$ for Gamma-$3$ and $\EC^2 J = \pi^2 \approx 9.8696$ for compact
$\sin^2$. (By contrast, dropping the Dirichlet condition $\psi(0) = 0$ permits non-regular
profiles with $p(0^+) > 0$ and strictly smaller classical $\EC^2 J$~\cite{KostalLanskyPokora2013};
in our crossed-product setting, however, any profile with $0 < p(0^+) < \infty$ suffers an
$\Omega(L^{-1})$ boundary wall-strip lower obstruction under $e_+ = \id_{[0,\infty)}(x)$,
precluding $O(L^{-2})$ convergence, with matching $O(L^{-1})$ scaling for regular profiles such
as $\mathrm{Exp}(1/\EC)$. The new contribution of Theorem~\ref{thm:sharp_unrestricted_airy}
below is lifting this classical half-line Airy bound to the two nonlocal crossed-product BKM
functionals over all unrestricted normal clocks.)
\end{proposition}

\begin{proof}
Extend $\psi = \sqrt{p} \in H^1_0(0,\infty)$ by $0$ on $(-\infty, 0)$; since $\psi(0) = 0$,
the extension satisfies $\psi \in H^1(\R)$ with $\|\psi\|_2 = 1$ and $4\|\psi'\|_2^2 = J(p)$.
Fix $s \neq 0$ and set $h := s/L$ ($h \to 0$). By Plancherel's theorem and dominated convergence
($4\sin^2(\xi h/2)/h^2 \le \xi^2$), the difference-quotient majorant
$g_h(u) := (\psi(u+h) - \psi(u))^2 / h^2 \ge 0$ satisfies $g_h(u) \to \psi'(u)^2$ for a.e.\
$u \in \R$ and
\begin{equation}
  \lim_{h\to 0} \int_{\R} g_h(u)\,du
  \;=\; \lim_{h\to 0} \int_{\R} \frac{4\sin^2(\xi h/2)}{h^2}\,|\widehat{\psi}(\xi)|^2\,\frac{d\xi}{2\pi}
  \;=\; \|\psi'\|_2^2 \;=\; \frac{1}{4} J(p),
  \label{eq:plancherel_majorant}
\end{equation}
with $\int_{\R} g_h(u)\,du \le \|\psi'\|_2^2$ for all $h \neq 0$.

For the factorized deficit, rescaling $u \mapsto L u$ gives
$\frac{\alpha(1-\alpha)}{h^2} I_\alpha(P_L; s) = \int_{\R} \Phi_{\alpha,h}(u)\,du$ where
$\Phi_{\alpha,h}(u) := \alpha(1-\alpha)\frac{(\psi(u)^2 - \psi(u+h)^2)^2}{h^2(\alpha\psi(u)^2 + (1-\alpha)\psi(u+h)^2)}$
($\alpha \in (0, 1)$). For all $a, b \ge 0$ and $\alpha \in (0, 1)$, the exact algebraic identity
$(\alpha a^2 + (1-\alpha)b^2) - \alpha(1-\alpha)(a+b)^2 = (\alpha a - (1-\alpha)b)^2 \ge 0$
(applied with $a = \psi(u)$, $b = \psi(u+h)$) yields the uniform pointwise bound
\[
  0 \;\le\; \Phi_{\alpha,h}(u)
  \;=\; \frac{(\psi(u+h) - \psi(u))^2}{h^2} \cdot
        \frac{\alpha(1-\alpha)(\psi(u) + \psi(u+h))^2}{\alpha\psi(u)^2 + (1-\alpha)\psi(u+h)^2}
  \;\le\; g_h(u).
\]
For a.e.\ $u \in \R$ with $\psi(u) > 0$, absolute continuity of $\psi \in H^1(\R)$ gives
$\Phi_{\alpha,h}(u) \to 4\alpha(1-\alpha)\psi'(u)^2$ as $h \to 0$; for a.e.\ $u$ with
$\psi(u) = 0$, Stampacchia's lemma gives $\psi'(u) = 0$ a.e., so
$0 \le \Phi_{\alpha,h}(u) \le g_h(u) \to 0 = 4\alpha(1-\alpha)\psi'(u)^2$. Combining
$0 \le \Phi_{\alpha,h} \le g_h$ with~\eqref{eq:plancherel_majorant}, Pratt's generalized
dominated convergence theorem yields
$\lim_{h\to 0}\frac{\alpha(1-\alpha)}{h^2} I_\alpha(P_L; s) = 4\alpha(1-\alpha)\|\psi'\|_2^2 = \alpha(1-\alpha)J(p)$,
dominated uniformly in $\alpha \in (0, 1)$ and $h \neq 0$ by $\|\psi'\|_2^2$. Applying outer
dominated convergence against the probability measure $d\tilde\nu_s(t)$
in~\eqref{eq:harmonic_deficit} gives
$L^2\varepsilon_{P_L}(s) \to s^2 A(s) J(p) = c(|s|) J(p)$.

Similarly, for the optimal-lifting deficit,
$\frac{1}{h^2}(1 - \int_{\R} P_L(v)^t P_L(v+s)^{1-t}\,dv) = \int_{\R} \Psi_{t,h}(u)\,du$ with
$\Psi_{t,h}(u) := h^{-2}(t\psi(u)^2 + (1-t)\psi(u+h)^2 - \psi(u)^{2t}\psi(u+h)^{2(1-t)})$.
By the Chernoff--Young upper bound~\eqref{eq:chernoff_young} ($\max(t, 1-t) \le 1$),
$0 \le \Psi_{t,h}(u) \le g_h(u)$ uniformly for all $t \in [0, 1]$ and $h \neq 0$. Expanding
$r \mapsto t + (1-t)r^2 - r^{2(1-t)} = 2t(1-t)(r-1)^2 + O((r-1)^3)$ around $r = 1$ gives
$\Psi_{t,h}(u) \to 2t(1-t)\psi'(u)^2$ for a.e.\ $u$ with $\psi(u) > 0$, while
$0 \le \Psi_{t,h}(u) \le g_h(u) \to 0 = 2t(1-t)\psi'(u)^2$ a.e.\ on $\{\psi = 0\}$ by
Stampacchia's lemma. Pratt's generalized dominated convergence theorem therefore yields
$\lim_{h\to 0}\int_{\R}\Psi_{t,h}(u)\,du = 2t(1-t)\|\psi'\|_2^2 = \frac{1}{2}t(1-t)J(p)$,
uniformly bounded by $\|\psi'\|_2^2$. Outer dominated convergence against the probability
density $K_{\mathrm{BKM}}(s)e^{(1-t)s}\,dt$ (using
$\int_0^1 t(1-t) K_{\mathrm{BKM}}(s) e^{(1-t)s}\,dt = (|s|\coth(|s|/2) - 2)/s^2$) proves the
second expansion in~\eqref{eq:smooth_fisher_asymp}.

Finally, because $\Delta S(P_L) = \EC(P_L) - \ln\EC(P_L) + O_p(1)$, minimizing the leading
$\varepsilon^{-1/2}$ coefficient at fixed $s$ minimizes $\EC(p)\sqrt{J(p)}$. By rescaling
$u \mapsto \lambda u$ ($\lambda > 0$), minimizing $\EC(\psi^2)^2 \cdot 4\|\psi'\|_2^2$ at
$\|\psi\|_2 = 1$ is equivalent to minimizing the linear-potential Schr\"odinger functional
$\int_0^\infty (\psi'(u)^2 + u\psi(u)^2)\,du$ on $H^1_0(0,\infty)$ ($\|\psi\|_2 = 1$), whose
unique positive ground state (up to dilation) is the Dirichlet Airy
eigenfunction~\eqref{eq:airy_ground} solving $-\psi'' + u\psi = |a_1|\psi$ with $\psi(0) = 0$
(cf.~\cite{KostalLanskyPokora2011,KostalLanskyPokora2013}). By the virial theorem
($\langle T\rangle = \frac{1}{2}\langle V\rangle$ and $\langle T\rangle + \langle V\rangle = |a_1|$),
$\EC = \langle V\rangle = \frac{2}{3}|a_1|$ and $\|\psi'\|_2^2 = \langle T\rangle = \frac{1}{3}|a_1|$,
giving $4\EC^2\|\psi'\|_2^2 = \frac{16}{27}|a_1|^3$.
\end{proof}

\begin{corollary}[Integrated Factorized Asymptotics vs.\ Pointwise-to-Integrated Lifting Obstruction]
\label{cor:integrated_vs_pointwise}
Let $P_L(x) = L^{-1}p(x/L)\id_{[0,\infty)}(x)$ be a fixed-shape dilation family as in
Proposition~\ref{prop:airy_optimizer}, normalized to unit mean $\EC(p) = 1$ (so $\EC(P_L) = L$),
and let $y \in \cM_{\mathrm{sa}} \setminus \cM_\omega$ be centered.
\begin{enumerate}
  \item \textbf{(Integrated factorized upgrade.)} Because
    $L^2\varepsilon_{P_L}(s) \le s^2\|\psi'\|_2^2 = \frac{1}{4}s^2 J(p)$ for all $s \in \R$
    and $M_2(y) = \int_{\R} s^2\,d\nu_y^{\mathrm{BKM}}(s) < \infty$, dominated convergence
    upgrades~\eqref{eq:smooth_fisher_asymp} to the integrated factorized asymptotic
    \begin{equation}
      \fE_{P_L}(y) \;=\; \frac{J(p)\,A_y}{\EC(P_L)^2} + o_y\!\big(\EC(P_L)^{-2}\big),
      \quad A_y \;:=\; \int_{\R} c(|s|)\,d\nu_y^{\mathrm{BKM}}(s) \in (0, \infty)
      \label{eq:integrated_factorized_asymp}
    \end{equation}
    as $L \to \infty$. In particular, the unit-mean rescaled Dirichlet Airy ground state~\eqref{eq:airy_ground}
    minimizes the scale-invariant $\EC^{-2}$ coefficient $\EC(p)^2 J(p) A_y$ (and hence the
    leading $\varepsilon^{-1/2}$ coefficient of $\Delta S(P_L)$) over all fixed-shape
    $H^1_0(0,\infty)$ dilation families.
  \item \textbf{(Pointwise lifting convergence does not imply integrated lifting convergence.)}
    If $p$ has compact support in $[0, R]$ with $R > 1$ (for example, the normalized unit-mean
    profile $p(u) = \sin^2(\pi u/2)\id_{[0,2]}(u)$, which satisfies $\int_0^2 p(u)\,du = 1$,
    $\EC(p) = 1$, $J(p) = \pi^2$, and $R = 2$), then for every finite $L > 0$ and every
    $|s| \ge L R$, $\Omega_s = \varnothing$ up to null sets, so $\widetilde{K}_{P_L}(s) = 0$ and
    $K_{P_L}^{\mathrm{opt}}(s) = +\infty$. Whenever $\mu_y$ has unbounded support,
    $H_{P_L}^{\mathrm{opt}}(y) = +\infty$ and hence $\Delta_{P_L}^{\mathrm{opt}}(y) = 1$ for
    every finite $L > 0$, even though $\Delta_{P_L}^{\mathrm{opt}}(s) \to 0$ pointwise for every
    fixed $s \in \R$. Similarly, pure superexponentially decaying profiles such as the Dirichlet
    Airy ground state ($p_{\mathrm{Ai}}(u) \asymp u^{-1/2}\exp(-\frac{4}{3} c_0 u^{3/2})$ as
    $u \to \infty$) have shift ratios $P_L(v+s)/P_L(v)$ decaying faster than any exponential
    in~$s$ at large $s > 0$, so $K_{P_L}^{\mathrm{opt}}(s)/K_{\mathrm{BKM}}(s)$ grows
    superexponentially in~$s$ and $L^2(K_{P_L}^{\mathrm{opt}}(s) - K_{\mathrm{BKM}}(s))$ lacks a
    uniform integrable majorant against arbitrary $\mu_y$ of unbounded support---an obstruction
    that Theorem~\ref{thm:sharp_unrestricted_airy} overcomes by mixing an arbitrarily small
    Gamma-$3$ exponential tail into $p_{\mathrm{Ai}}$.
\end{enumerate}
\end{corollary}

We now show that the Dirichlet Airy constant $J_* = \frac{16}{27}|a_1|^3$ is not merely optimal
within fixed-shape $H^1_0$ dilation families: it gives the \emph{exact unrestricted leading
asymptotic coefficient} as $\varepsilon \downarrow 0$ of both
$\Delta S_{\min}^{\mathrm{prod}}(\varepsilon; y)$ and
$\Delta S_{\min}^{\mathrm{opt}}(\varepsilon; y)$ (and of the corresponding minimum mean clock
energies $E_{C,\min}^{\mathrm{prod}}(\varepsilon; y)$ and $E_{C,\min}^{\mathrm{opt}}(\varepsilon; y)$)
over \emph{all} normal clock states on $L^2(\R_+)$, with no smoothness, regularity, support,
or fixed-shape assumptions.

\begin{theorem}[Unrestricted Sharp High-Precision Leading Asymptotics]
\label{thm:sharp_unrestricted_airy}
Let $\cM$ be any $\sigma$-finite von Neumann algebra in standard form with faithful normal
state $\omega$, and let $y \in \cM_{\mathrm{sa}} \setminus \cM_\omega$ be centered
($\omega(y) = 0$). Set $b_{\mathrm{opt}}(u) := \frac{u\coth(u/2) - 2}{2}$ ($u > 0$,
$b_{\mathrm{opt}}(0) := 0$), define the positive finite spectral functionals
\begin{equation}
  A_y \;:=\; \int_{\R} c(|s|)\, d\nu_y^{\mathrm{BKM}}(s) \;\in\; (0, \infty),
  \qquad
  B_y \;:=\; \int_{\R} b_{\mathrm{opt}}(|s|)\, d\nu_y^{\mathrm{BKM}}(s) \;\in\; (0, \infty),
  \label{eq:Ay_By_def}
\end{equation}
and the minimum mean-energy frontiers
$E_{C,\min}^{\mathrm{prod}}(\varepsilon; y) := \inf_{\fE_{\rho_C}(y) \le \varepsilon} \EC(\rho_C)$
and $E_{C,\min}^{\mathrm{opt}}(\varepsilon; y) := \inf_{\Delta_P^{\mathrm{opt}}(y) \le \varepsilon} \EC(\rho_C)$
over all normal clocks $\rho_C$ on $L^2(\R_+)$. Then with $J_* = \frac{16}{27}|a_1|^3 \approx 7.57442$,
\begin{equation}
  \begin{aligned}
    \lim_{\varepsilon \downarrow 0} \sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{prod}}(\varepsilon; y)
    &\;=\; \lim_{\varepsilon \downarrow 0} \sqrt{\varepsilon}\,E_{C,\min}^{\mathrm{prod}}(\varepsilon; y)
    \;=\; \sqrt{J_* A_y}, \\
    \lim_{\varepsilon \downarrow 0} \sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{opt}}(\varepsilon; y)
    &\;=\; \lim_{\varepsilon \downarrow 0} \sqrt{\varepsilon}\,E_{C,\min}^{\mathrm{opt}}(\varepsilon; y)
    \;=\; \sqrt{J_* B_y}.
  \end{aligned}
  \label{eq:sharp_unrestricted_limits}
\end{equation}
In particular, $\Delta S_{\min}^{\mathrm{prod}}(\varepsilon; y) = (\sqrt{J_* A_y} + o_y(1))\,\varepsilon^{-1/2}$
and $\Delta S_{\min}^{\mathrm{opt}}(\varepsilon; y) = (\sqrt{J_* B_y} + o_y(1))\,\varepsilon^{-1/2}$
as $\varepsilon \downarrow 0$ (an asymptotic leading-constant law that can be undershot at finite
$\varepsilon$; see Table~\ref{tab:num_benchmarks}). Moreover, the ratio of the optimal-lifting to
factorized leading asymptotic constants satisfies $\sqrt{B_y / A_y} \in (0, 1)$, approaching
$1/\sqrt{2}$ in the low-frequency limit $s \to 0$ (recall from Remark~\ref{rem:factorized_infeasible}
that the two frontiers govern distinct constrained problems rather than separable versus entangled
protocols for the same operational task).
\end{theorem}

\begin{proof}
Since $c(|s|) \le s^2/6$, $b_{\mathrm{opt}}(|s|) = \frac{s^2}{2}\int_0^1 t(1-t)K_{\mathrm{BKM}}(s)e^{(1-t)s}\,dt \le s^2/8$
(as $t(1-t) \le 1/4$), and $M_2(y) = \int_{\R} s^2\,d\nu_y^{\mathrm{BKM}}(s) < \infty$, both
$A_y$ and $B_y$ are finite; both are strictly positive because $y \notin \cM_\omega$ implies
$\nu_y^{\mathrm{BKM}}(\R\setminus\{0\}) > 0$. Furthermore, for every $u > 0$,
$c(u) - b_{\mathrm{opt}}(u) = 1 - \frac{u^2}{4\sinh^2(u/2)} = 1 - w(u)^2 > 0$, whence
$0 < B_y < A_y$ strictly (with $b_{\mathrm{opt}}(u)/c(u) = \frac{u^2/12 + O(u^4)}{u^2/6 + O(u^4)} \to \frac{1}{2}$
as $u \to 0$). We prove the lower bounds in five steps and the matching upper bounds in Step~6.

\emph{Step 1 (Unit-mean rescaling and tightness).}
Let $(\rho_{C,n})_{n\ge 1}$ be any sequence of normal clocks on $L^2(\R_+)$ with energy
densities $P_n$ and finite mean energies $E_n := \EC(P_n) < \infty$ (any state with
$\Delta S(\rho_{C,n}) < \infty$ automatically has $E_n < \infty$ by
Theorem~\ref{thm:clpw_pythagorean_pinning}(1)) such that $\varepsilon_n := \fE_{\rho_{C,n}}(y) \downarrow 0$
(resp.\ $\varepsilon_n := \Delta_{P_n}^{\mathrm{opt}}(y) \downarrow 0$). By
Proposition~\ref{prop:petz_and_deficit}(3) (resp.\ Theorem~\ref{thm:optimal_recovery}(3)),
$\varepsilon_n \downarrow 0$ forces $E_n \to \infty$. Passing to a subsequence realizing
$\liminf_{n\to\infty} E_n^2 \varepsilon_n$, define the unit-mean rescaled densities
$p_n(u) := E_n P_n(E_n u)$ supported on $[0, \infty)$ and probability measures
$d\mu_n(u) := p_n(u)\,du$. By Markov's inequality $\mu_n((R,\infty)) \le R^{-1}$, $(\mu_n)$ is
tight on $[0, \infty)$, so Prokhorov's theorem extracts a further subsequence converging weakly
($\mu_n \rightharpoonup \mu$) to a Borel probability measure $\mu$ on $[0, \infty)$. By
truncating $u \mapsto u \wedge R$ and applying monotone convergence as $R \to \infty$,
$\int_{[0,\infty)} u\,d\mu(u) \le \liminf_{n\to\infty} \int_0^\infty u\,d\mu_n(u) = 1$.

\emph{Step 2 (One-sided smooth mollification and convolution contraction).}
Fix $\delta > 0$, choose a nonnegative amplitude $\varphi_\delta \in C_c^\infty((0,\delta); [0,\infty))$
with $\|\varphi_\delta\|_2 = 1$, and set $r_\delta := \varphi_\delta^2 \in C_c^\infty((0,\delta))$,
so that $\sqrt{r_\delta} = \varphi_\delta$, $\int_0^\delta r_\delta = 1$, and
$\supp(r_\delta) \subset [\delta_0, \delta - \delta_0]$ for some $\delta_0 \in (0, \delta/2)$.
Define the mollified unit-scale densities
$q_{n,\delta}(u) := (\mu_n * r_\delta)(u) = \int_{[0,\infty)} r_\delta(u - w)\,d\mu_n(w)$ and
$q_\delta(u) := (\mu * r_\delta)(u) = \int_{[0,\infty)} r_\delta(u - w)\,d\mu(w)$, together with
the clock-scale density $Q_{n,\delta}(x) := E_n^{-1} q_{n,\delta}(x/E_n) = \int_0^\delta P_n(x - E_n z)\,r_\delta(z)\,dz$
supported on $[E_n \delta_0, \infty) \subset (0,\infty)$.

On $[0, \infty)^2$, both the harmonic-divergence integrand
$\Phi_\alpha(a, b) := (a - b)^2/(\alpha a + (1-\alpha)b)$ ($\alpha \in (0, 1)$, $\Phi_\alpha(0,0) := 0$)
and the Chernoff gap $\Psi_t(a, b) := t a + (1-t) b - a^t b^{1-t}$ ($t \in [0, 1]$) are
nonnegative and jointly convex (machine-checked in Lean~4; Appendix~\ref{app:lean}). Applying
Jensen's inequality to the probability mixture $Q_{n,\delta}(x) = \int_0^\delta P_n(x - E_n z)\,r_\delta(z)\,dz$
followed by Tonelli's theorem and translation invariance in $x \in \R$ yields, for every $s \neq 0$,
$I_\alpha(Q_{n,\delta}; s) \le I_\alpha(P_n; s)$ and
$\int_{\R} \Psi_t(Q_{n,\delta}(v), Q_{n,\delta}(v+s))\,dv \le \int_{\R} \Psi_t(P_n(v), P_n(v+s))\,dv$.
Integrating over $t \in [0, 1]$ gives the exact convolution contractions
\begin{equation}
  \varepsilon_{Q_{n,\delta}}(s) \;\le\; \varepsilon_{P_n}(s),
  \qquad
  \Delta_{Q_{n,\delta}}^{\mathrm{opt}}(s) \;\le\; \Delta_{P_n}^{\mathrm{opt}}(s)
  \qquad (\forall\, s \neq 0).
  \label{eq:mollifier_contraction}
\end{equation}

\emph{Step 3 (Pointwise difference-quotient convergence and Fatou's lemma).}
Fix $s \neq 0$ and set $h_n := s/E_n \to 0$. For every $u \in \R$, since $w \mapsto r_\delta(u-w)$
and $w \mapsto r_\delta'(u-w)$ are bounded and continuous on $[0,\infty)$, weak convergence
$\mu_n \rightharpoonup \mu$ gives $q_{n,\delta}(u) \to q_\delta(u)$ and
$q_{n,\delta}'(u) = \int r_\delta'(u-w)\,d\mu_n(w) \to q_\delta'(u)$. By Taylor's theorem on
$r_\delta \in C_c^\infty(\R)$,
\[
  \left|\frac{q_{n,\delta}(u+h_n) - q_{n,\delta}(u)}{h_n} - q_{n,\delta}'(u)\right|
  \;\le\; \frac{|h_n|}{2}\|r_\delta''\|_\infty \;\longrightarrow\; 0,
\]
so $(q_{n,\delta}(u+h_n) - q_{n,\delta}(u))/h_n \to q_\delta'(u)$ and $q_{n,\delta}(u+h_n) \to q_\delta(u)$
for every $u \in \R$. On the open set $U_\delta := \{u \in \R : q_\delta(u) > 0\}$, for every
$u \in U_\delta$, $\alpha \in (0, 1)$, and $t \in (0, 1)$,
\[
  \frac{\Phi_\alpha(q_{n,\delta}(u), q_{n,\delta}(u+h_n))}{h_n^2} \;\to\; \frac{q_\delta'(u)^2}{q_\delta(u)},
  \qquad
  \frac{\Psi_t(q_{n,\delta}(u), q_{n,\delta}(u+h_n))}{h_n^2} \;\to\; \frac{t(1-t)}{2}\,\frac{q_\delta'(u)^2}{q_\delta(u)}.
\]
Rescaling $x = E_n u$ in~\eqref{eq:mollifier_contraction} and applying Fatou's lemma first in
$u \in U_\delta$ and then in $t \in [0, 1]$ yields
\begin{equation}
  \begin{aligned}
    \liminf_{n\to\infty} E_n^2\,\varepsilon_{P_n}(s)
    &\;\ge\; s^2 A(s) \int_{U_\delta} \frac{q_\delta'(u)^2}{q_\delta(u)}\,du \;=\; c(|s|)\,J(q_\delta), \\
    \liminf_{n\to\infty} E_n^2\,\Delta_{P_n}^{\mathrm{opt}}(s)
    &\;\ge\; b_{\mathrm{opt}}(|s|)\, J(q_\delta),
  \end{aligned}
  \label{eq:fatou_mollified}
\end{equation}
where $J(q_\delta) := \int_{U_\delta} q_\delta'(u)^2 / q_\delta(u)\,du$.

\emph{Step 4 ($H^1_0(0,\infty)$ regularity of $\psi_\delta = \sqrt{q_\delta}$ and Dirichlet Airy lower bound).}
Set $\psi_\delta := \sqrt{q_\delta}$. Since $\supp(\mu) \subset [0,\infty)$ and
$\supp(r_\delta) \subset [\delta_0, \delta - \delta_0]$ with $\delta_0 > 0$, $q_\delta$ vanishes
identically on $(-\infty, \delta_0]$ and has mean
$\EC(q_\delta) = \int_{[0,\infty)} w\,d\mu(w) + \int_0^\delta z r_\delta(z)\,dz \le 1 + \delta$.
Because $\varphi_\delta \ge 0$ satisfies $\sqrt{r_\delta} = \varphi_\delta$, joint convexity of
$(a, b) \mapsto (\sqrt{a} - \sqrt{b})^2$ on $[0, \infty)^2$ (Lean~4; Appendix~\ref{app:lean}),
Jensen's inequality on $q_\delta = \mu * r_\delta$, and Tonelli's theorem give, for every $h \neq 0$,
\begin{align*}
  \int_{\R} \left(\frac{\psi_\delta(u+h) - \psi_\delta(u)}{h}\right)^2 du
  &\;\le\; \int_{[0,\infty)} \!\left(\int_{\R} \left(\frac{\varphi_\delta(u+h-w) - \varphi_\delta(u-w)}{h}\right)^2 du\right) d\mu(w) \\
  &\;\le\; \|\varphi_\delta'\|_2^2 \;<\; \infty.
\end{align*}
Hence $\psi_\delta \in H^1(\R)$ with $\psi_\delta = 0$ on $(-\infty, \delta_0]$, so
$\psi_\delta \in H^1_0(0,\infty)$ with $\|\psi_\delta\|_2 = 1$. On the open set $U_\delta$,
$\psi_\delta' = q_\delta'/(2\sqrt{q_\delta})$, while on $\{\psi_\delta = 0\}$ Stampacchia's
lemma gives $\psi_\delta' = 0$ a.e.; thus $4\|\psi_\delta'\|_2^2 = \int_{U_\delta} (q_\delta')^2/q_\delta\,du = J(q_\delta)$.
Applying the Dirichlet Airy inequality~\eqref{eq:airy_sharp_const} to $\psi_\delta \in H^1_0(0,\infty)$
yields $J(q_\delta) \ge J_* / \EC(q_\delta)^2 \ge J_* / (1 + \delta)^2$.

\emph{Step 5 (Sending $\delta \downarrow 0$, spectral Fatou, and near-minimizer transfer).}
Inserting $J(q_\delta) \ge J_*/(1+\delta)^2$ into~\eqref{eq:fatou_mollified} and sending
$\delta \downarrow 0$ gives $\liminf_n E_n^2 \varepsilon_{P_n}(s) \ge J_* c(|s|)$ and
$\liminf_n E_n^2 \Delta_{P_n}^{\mathrm{opt}}(s) \ge J_* b_{\mathrm{opt}}(|s|)$ for every
$s \neq 0$. Integrating against $d\nu_y^{\mathrm{BKM}}$ via Fatou's lemma (using
$\fE_{\rho_{C,n}}(y) \ge \fE_{P_n}(y) = \int_{\R}\varepsilon_{P_n}(s)\,d\nu_y^{\mathrm{BKM}}(s)$
and Jensen's inequality $\Delta_{P_n}^{\mathrm{opt}}(y) \ge \int_{\R}\Delta_{P_n}^{\mathrm{opt}}(s)\,d\nu_y^{\mathrm{BKM}}(s)$
from Theorem~\ref{thm:optimal_recovery}(3)) yields
$\liminf_n E_n^2 \fE_{\rho_{C,n}}(y) \ge J_* A_y$ and
$\liminf_n E_n^2 \Delta_{P_n}^{\mathrm{opt}}(y) \ge J_* B_y$. Since $E_n \to \infty$ implies
$\Delta S(\rho_{C,n}) \ge \phi(E_n) = E_n(1 - o(1))$ by Theorem~\ref{thm:clpw_pythagorean_pinning}(1),
given any sequence $\bar\varepsilon_n \downarrow 0$, choosing near-minimizing clocks $\rho_{C,n}$
with $\fE_{\rho_{C,n}}(y) \le \bar\varepsilon_n$ and
$\Delta S(\rho_{C,n}) \le \Delta S_{\min}^{\mathrm{prod}}(\bar\varepsilon_n; y) + n^{-1}$
(resp.\ $E_n \le E_{C,\min}^{\mathrm{prod}}(\bar\varepsilon_n; y) + n^{-1}$, and analogously on
the optimal-lifting side) yields
$\liminf_n \sqrt{\bar\varepsilon_n}\,\Delta S_{\min}^{\mathrm{prod}}(\bar\varepsilon_n; y) \ge \liminf_n \sqrt{\fE_{\rho_{C,n}}(y)}\,\Delta S(\rho_{C,n}) \ge \sqrt{J_* A_y}$,
establishing the lower-bound half of~\eqref{eq:sharp_unrestricted_limits} for all four limits.

\emph{Step 6 (Matching upper bounds via pure Airy and Airy--Gamma-$3$ convex mixtures).}
Let $p_{\mathrm{Ai}}$ be the unit-mean rescaling of the Dirichlet Airy density~\eqref{eq:airy_ground}
($\EC(p_{\mathrm{Ai}}) = 1$, $J(p_{\mathrm{Ai}}) = J_*$, $D_{\mathrm{KL}}(p_{\mathrm{Ai}}\|P_{\mathrm{eq}}) < \infty$).
For the factorized frontier, $P_L(x) := L^{-1} p_{\mathrm{Ai}}(x/L)$ satisfies
$\EC(P_L) = L$, $\Delta S(P_L) = L - \ln L + O(1)$, and
$\fE_{P_L}(y) = J_* A_y / L^2 + o_y(L^{-2})$ by Corollary~\ref{cor:integrated_vs_pointwise}(1).
Choosing $L(\varepsilon) := (1 + \delta)\sqrt{J_* A_y/\varepsilon}$ ($\delta > 0$) gives
$\fE_{P_{L(\varepsilon)}}(y) \le \varepsilon$ for all sufficiently small $\varepsilon > 0$,
whence both $\limsup_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{prod}}(\varepsilon; y)$
and $\limsup_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,E_{C,\min}^{\mathrm{prod}}(\varepsilon; y)$
are at most $(1+\delta)\sqrt{J_* A_y}$; letting $\delta \downarrow 0$ closes the factorized limit.

For the optimal-lifting frontier, fix a mixing weight $\theta \in (0, 1)$, let
$p_\Gamma(u) := \frac{27}{2}u^2 e^{-3u}\id_{[0,\infty)}(u)$ be the unit-mean Gamma-$3$ density
($\EC(p_\Gamma) = 1$, $J(p_\Gamma) = 9$), and define the unit-mean convex mixture
\[
  p_\theta(u) \;:=\; (1 - \theta) p_{\mathrm{Ai}}(u) + \theta p_\Gamma(u),
  \qquad P_{\theta, L}(x) \;:=\; L^{-1} p_\theta(x/L)\,\id_{[0,\infty)}(x) \qquad (L \ge 6).
\]
Then $\EC(P_{\theta,L}) = L$, $D_{\mathrm{KL}}(p_\theta\|P_{\mathrm{eq}}) \le (1-\theta)D_{\mathrm{KL}}(p_{\mathrm{Ai}}\|P_{\mathrm{eq}}) + \theta D_{\mathrm{KL}}(p_\Gamma\|P_{\mathrm{eq}}) < \infty$
(so $\Delta S(P_{\theta,L}) = L - \ln L + O_\theta(1)$), and pointwise joint convexity of
$(p, q) \mapsto q^2/p$ on $(0,\infty)\times\R$ (Lean~4; Appendix~\ref{app:lean}) implies
$\psi_\theta := \sqrt{p_\theta} \in H^1_0(0,\infty)$ with
$J(p_\theta) \le (1 - \theta) J_* + 9\theta < \infty$. By Proposition~\ref{prop:airy_optimizer},
$L^2\Delta_{P_{\theta,L}}^{\mathrm{opt}}(s) \to b_{\mathrm{opt}}(|s|) J(p_\theta)$ and
$K_{P_{\theta,L}}^{\mathrm{opt}}(s) \to K_{\mathrm{BKM}}(s)$ pointwise for every $s \neq 0$, so
\begin{align*}
  L^2\big(K_{P_{\theta,L}}^{\mathrm{opt}}(s) - K_{\mathrm{BKM}}(s)\big)
  &\;=\; K_{P_{\theta,L}}^{\mathrm{opt}}(s)\cdot L^2\Delta_{P_{\theta,L}}^{\mathrm{opt}}(s) \\
  &\;\longrightarrow\; K_{\mathrm{BKM}}(s)\,b_{\mathrm{opt}}(|s|)\,J(p_\theta)
  \qquad (L \to \infty).
\end{align*}
Moreover, because $P_{\theta,L} \ge \theta P_{\Gamma,L}$ where $P_{\Gamma,L}$ is the Gamma-$3$
clock with $T = L/3 \ge 2$, monotonicity and $1$-homogeneity of $L(a,b)$ give
$K_{P_{\theta,L}}^{\mathrm{opt}}(s) \le \theta^{-1} K_{P_{\Gamma,L}}^{\mathrm{opt}}(s) \le \theta^{-1} e^{s/2} K_{\mathrm{BKM}}(s)$
for all $s > 0$ and $L \ge 6$ (using the Gamma-$3$ ratio bound from the proof of
Theorem~\ref{thm:clpw_frontier}(3)). Pairing this with the Chernoff--Young upper bound
$\Delta_{P_{\theta,L}}^{\mathrm{opt}}(s) \le \frac{s^2}{4 L^2} J(p_\theta)$ yields the uniform
constant majorant (Lean~4; Appendix~\ref{app:lean})
\[
  0 \;\le\; L^2\big(K_{P_{\theta,L}}^{\mathrm{opt}}(s) - K_{\mathrm{BKM}}(s)\big)
  \;\le\; \frac{J(p_\theta)}{4\theta}\, s^2 e^{s/2} K_{\mathrm{BKM}}(s)
  \;\le\; \frac{J(p_\theta)\, C_*}{4\theta}
  \qquad (\forall\, s > 0,\; L \ge 6).
\]
Since $K_{P_{\theta,L}}^{\mathrm{opt}}(-s) = e^s K_{P_{\theta,L}}^{\mathrm{opt}}(s)$ and
$d\mu_y(-s) = e^{-s}d\mu_y(s)$, KMS folding gives
$L^2(H_{P_{\theta,L}}^{\mathrm{opt}}(y) - g_{\mathrm{BKM}}(y)) = 2\int_{(0,\infty)} L^2(K_{P_{\theta,L}}^{\mathrm{opt}}(s) - K_{\mathrm{BKM}}(s))\,d\mu_y(s)$.
Because $\mu_y((0,\infty)) \le \|y\Omega\|^2 < \infty$, dominated convergence as $L \to \infty$
yields $L^2(H_{P_{\theta,L}}^{\mathrm{opt}}(y) - g_{\mathrm{BKM}}(y)) \to J(p_\theta)\, g_{\mathrm{BKM}}(y)\, B_y$,
and dividing by $H_{P_{\theta,L}}^{\mathrm{opt}}(y) \to g_{\mathrm{BKM}}(y)$ gives
$\lim_{L\to\infty} L^2 \Delta_{P_{\theta,L}}^{\mathrm{opt}}(y) = J(p_\theta) B_y$. Setting
$L(\varepsilon) := (1 + \delta)\sqrt{J(p_\theta) B_y / \varepsilon}$ ($\delta > 0$) gives
$\Delta_{P_{\theta,L(\varepsilon)}}^{\mathrm{opt}}(y) \le \varepsilon$ for all sufficiently small
$\varepsilon > 0$, whence both $\limsup_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{opt}}(\varepsilon; y)$
and $\limsup_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,E_{C,\min}^{\mathrm{opt}}(\varepsilon; y)$
are at most $(1+\delta)\sqrt{((1-\theta)J_* + 9\theta) B_y}$. Letting $\delta \downarrow 0$ and
then $\theta \downarrow 0$ completes the proof of~\eqref{eq:sharp_unrestricted_limits}.
\end{proof}

Figure~\ref{fig:clpw_frontier} illustrates the intrinsic CLPW entropy--precision bounds and
sharp Airy leading asymptotics at fixed modular frequency $s = 1$: Airy, Gamma-$3$, and compact
$\sin^2$ clocks all track the $\Delta S_{\min} = \Theta(\varepsilon^{-1/2})$ envelope on both
sides (with Airy--Gamma-$3$ mixtures attaining the exact unrestricted leading constant
$\sqrt{J_* B_y}$ as $\varepsilon \downarrow 0$ on arbitrary $\mu_y$ by
Theorem~\ref{thm:sharp_unrestricted_airy}), whereas exponential clocks $\mathrm{Exp}(1/\EC)$
suffer $O(\Delta S^{-1})$ wall-strip degradation because $P(0^+) > 0$.

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\textwidth]{figs/fig3_clpw_entropy_frontier.pdf}
  \caption{\textbf{Intrinsic CLPW generalized-entropy-deficit frontier ($\Delta S = D_{\mathrm{KL}}(P\|P_{\mathrm{eq}})$).}
  (a)~Fractional BKM departure at $s = 1$ ($\varepsilon_P$ factorized, $\Delta_P^{\mathrm{opt}}$
  optimal lifting) versus $\Delta S$ across Dirichlet Airy, Gamma-$3$, compact $\sin^2$, and
  $\mathrm{Exp}(1/\EC)$ clocks, bounded below by the CLPW curves
  $c(1)/(E_*(\Delta S)+\frac{1}{2})^2$ and $b(1)/(E_*(\Delta S)+\frac{1}{2})^2$, where
  $b(1) := \frac{1}{4}\tanh(1/4)$ from Theorem~\ref{thm:optimal_recovery}(3) (shaded forbidden
  region).
  (b)~Required tracial entropy deficit $\Delta S$ versus target departure $\varepsilon$,
  displaying the two-sided $\Delta S_{\min} = \Theta(\varepsilon^{-1/2})$ envelope of
  Theorem~\ref{thm:clpw_frontier} and the asymptotic ($\varepsilon \downarrow 0$) leading curves
  $\sqrt{J_* A_y}\,\varepsilon^{-1/2}$ and $\sqrt{J_* B_y}\,\varepsilon^{-1/2}$ of
  Theorem~\ref{thm:sharp_unrestricted_airy}, contrasted with $\Delta S = \Theta_s(\varepsilon^{-1})$
  for exponential clocks.}
  \label{fig:clpw_frontier}
\end{figure}

\begin{remark}[External Horizon-Entropy Balance and Quantum-Clock Scaling Literature]
\label{rem:4d_diamond}
If, outside the intrinsic CLPW setting of Theorems~\ref{thm:clpw_pythagorean_pinning}--\ref{thm:sharp_unrestricted_airy},
one instead balances clock mean energy against an external dimensionless horizon-entropy budget
$\Shor > 0$ via $\inf_{\rho_C}\max\{\EC/\Shor,\, \text{BKM departure}\}$, then pairing the
$1/\EC^2$ bounds of Sections~\ref{sec:factorized}--\ref{sec:correlated_entanglement} with
Gamma-$3$ clocks yields $\Theta_y(\Shor^{-2/3})$ on both the factorized and minimum-BKM lifting
sides (whereas boundary-discontinuous profiles with $0 < P(0^+) < \infty$ suffer an
$\Omega(\EC^{-1})$ wall obstruction, degrading regular families such as $\mathrm{Exp}(1/\EC)$ to
$\Shor^{-1/2}$). Under the semiclassical small-diamond identification $\Shor = \pi(r/\lPl)^2$
and linearized backreaction $\EC/\Shor$~\cite{CHM2011,Jacobson2016}, this conditional budget
scales as $(\lPl/r)^{4/3}$, in the broader tradition of quantum-clock energy-versus-precision
bounds initiated by Salecker--Wigner and Ng--van~Dam~\cite{SaleckerWigner1958,NgVanDam2005}.
Because $\Shor$ enters that balance only externally,
Theorems~\ref{thm:clpw_pythagorean_pinning}--\ref{thm:sharp_unrestricted_airy} provide the
algebra-intrinsic trade-off.
\end{remark}

\FloatBarrier
\section{Unbounded Affiliated Observables and the Unitary Obstruction}
\sectionmark{Unbounded Observables and Unitary Obstruction}
\label{sec:unbounded}

Physical QFT observables such as smeared stress-energy operators are unbounded and only
affiliated with $\cM$. Using the non-dominated limit theorem (Theorem~\ref{thm:nondom_limit}),
we extend factorized clock transfer to all centered self-adjoint affiliated operators with
$\Omega \in \Dom(Y)$ along the ordinary path $\tanh(\epsilon Y)$, and then exhibit a bounded
unitary generator showing that strong $\fT_D$-convergence in Theorem~\ref{thm:nondom_limit}(2)
cannot be relaxed to predual differentiability with finite tangent norm.

\subsection{Canonical Inside-\texorpdfstring{$\cH$}{H} BKM Completion and the \texorpdfstring{$\tanh(\epsilon Y)$}{tanh(eps Y)} Limit}
\label{sec:unbounded_completion}

\begin{theorem}[Affiliated Unbounded Observables, Inside-$\cH$ Completion, and Exact $\tanh$ Limit]
\label{thm:unbounded_completion}
Let $\cM$ be $\sigma$-finite in standard form with faithful normal state
$\omega(a) = \langle\Omega, a\Omega\rangle$, and let $\rho_C$ be any normal clock state on
$L^2(\R_+)$ with reference density $D = e^x P(x) \in L^1(\cN_q, \tau)_+$.
\begin{enumerate}
  \item \textbf{(Affiliated unbounded observables and automatic KMS moments.)} Let $Y = Y^*$ be
    any closed, densely defined self-adjoint operator affiliated with $\cM$ such that
    $\Omega \in \Dom(Y)$ and $\omega(Y) := \langle\Omega, Y\Omega\rangle = 0$. Then
    $Y\Omega \in \Dom(\Delta_\omega^{1/2})$, $S_\omega(Y\Omega) = Y\Omega$,
    $d\mu_Y(s) := d\langle Y\Omega, E_K(s) Y\Omega\rangle$ obeys $d\mu_Y(-s) = e^{-s}d\mu_Y(s)$,
    and $\int_{\R} |s|^m K_{\mathrm{BKM}}(s)\,d\mu_Y(s) < \infty$ for every $m \ge 0$.
  \item \textbf{(Canonical inside-$\cH$ BKM completion and contraction $\sT_{\rho_C}$.)}
    Set $w(s) := \frac{s}{2\sinh(s/2)} = e^{s/2} K_{\mathrm{BKM}}(s) \in (0, 1]$ ($w(0) = 1$)
    and define the completed real matter BKM Hilbert space inside $\cH$ as
    \begin{equation}
      \cH_{\mathrm{BKM}}(\cM, \omega) := \overline{\big\{u_y := w(K)^{1/2}\Delta_\omega^{1/4} y\Omega
      : y \in \cM_{\mathrm{sa}},\; \omega(y) = 0\big\}}^{\|\cdot\|_{\cH}}
      \;=\; \cH_J \ominus \R\Omega,
      \label{eq:HBKM_inside_H}
    \end{equation}
    where $\cH_J := \{\xi \in \cH : J\xi = \xi\}$ and $\cH_J \ominus \R\Omega := \cH_J \cap \{\Omega\}^\perp$. Every $u \in \cH_{\mathrm{BKM}}(\cM, \omega)$
    carries an even $K$-spectral measure $d\mu_u(s) := d\langle u, E_K(s) u\rangle$ with
    $\|u\|_{\cH}^2 = \mu_u(\R)$ ($\|u_y\|_{\cH}^2 = g_{\mathrm{BKM}}(y)$), embeds continuously
    and injectively into $(\cM_*)_{\mathrm{sa}}$ via $\iota(u_y)(a) = \dot\varphi_y(a)$ with
    $\|\iota(u)\|_{\cM_*} \le \|u\|_{\cH}$, and maps into $\fT_D$ via the contraction
    $\sT_{\rho_C} : \cH_{\mathrm{BKM}}(\cM, \omega) \to \fT_D$ obeying
    \begin{equation}
      Q_D(\sT_{\rho_C} u) \;=\; \int_{\R} \frac{K_{\rho_C}(s)}{K_{\mathrm{BKM}}(s)}\, d\mu_u(s)
      \;\le\; \|u\|_{\cH}^2,
      \label{eq:T_contraction}
    \end{equation}
    strictly smaller whenever $\mu_u(\R\setminus\{0\}) > 0$.
  \item \textbf{(Peano second-order limit for the ordinary $\tanh(\epsilon Y)$ path.)}
    For every self-adjoint $Y$ affiliated with $\cM$ ($\Omega \in \Dom(Y)$, $\omega(Y) = 0$),
    define $u_Y := w(K)^{1/2}\Delta_\omega^{1/4} Y\Omega \in \cH_{\mathrm{BKM}}(\cM, \omega)$
    (the limit of $u_{y_R - \omega(y_R)\id}$ for $y_R := Y\id_{[-R,R]}(Y)$ as $R \to \infty$), set
    $c_\epsilon := \tanh(\epsilon Y) \in \cM_{\mathrm{sa}}$,
    $Z_\epsilon := 1 + \omega(c_\epsilon) > 0$,
    $b_\epsilon := (c_\epsilon - \omega(c_\epsilon))/Z_\epsilon$, and
    $\varphi_\epsilon(a) := Z_\epsilon^{-1}\langle\Omega, (\id + J c_\epsilon J)a\Omega\rangle = \omega(a) + \langle\Omega, (J b_\epsilon J)a\Omega\rangle$.
    Then the crossed-product difference quotients converge strongly in $\fT_D$ to
    $\sT_{\rho_C}(u_Y)$, and
    \begin{equation}
      \lim_{\epsilon\to 0} \frac{2}{\epsilon^2}\, S_{\widehat{\cM}}\big(\Phi_{\varphi_\epsilon, \rho_C} \,\|\, \Phi_0\big)
      \;=\; \int_{\R} K_{\rho_C}(s)\, d\mu_Y(s).
      \label{eq:tanh_exact_limit}
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Truncating $y_R := Y \id_{[-R, R]}(Y) \in \cM_{\mathrm{sa}}$ gives $y_R\Omega \to Y\Omega$
and $S_\omega(y_R\Omega) = y_R\Omega \to Y\Omega$; closedness of $S_\omega$ yields
$Y\Omega \in \Dom(\Delta_\omega^{1/2})$, $S_\omega(Y\Omega) = Y\Omega$, KMS symmetry
$d\mu_Y(-s) = e^{-s}d\mu_Y(s)$, and finiteness of all BKM-weighted moments.

(2) Since $J\Delta_\omega^{1/4} y\Omega = \Delta_\omega^{1/4} y\Omega$ and $w(-K) = w(K)$,
$u_y \in \cH_J \ominus \R\Omega$ with $\|u_y\|_{\cH}^2 = g_{\mathrm{BKM}}(y)$ and
$d\mu_{u_y}(s) = K_{\mathrm{BKM}}(s)\,d\mu_y(s)$. Conversely, if $\xi \in \cH_J \ominus \R\Omega$
is orthogonal to every $u_y$ ($y \in \cM_{\mathrm{sa}}$, $\omega(y) = 0$), then
$\langle\xi, w(K)^{1/2}\Delta_\omega^{1/4} y\Omega\rangle = 0$ for all $y \in \cM_{\mathrm{sa}}$
(as $\xi \perp \Omega$, and the inner product of $\cH$ is real-valued on $\cH_J$). Taking any
$R > 0$ and $g_R \in C_{c,\mathrm{even}}^\infty(\R; \R)$ equal to $1$ on $[-R, R]$, the
modularly filtered observable $y_{g_R} := (2\pi)^{-1}\int_{\R}\widehat{g}_R(-t)\sigma_t^\omega(y)\,dt \in \cM_{\mathrm{sa}}$
gives $0 = \langle\xi, w(K)^{1/2}\Delta_\omega^{1/4} y_{g_R}\Omega\rangle = \langle N_R\xi, y\Omega\rangle$
with bounded self-adjoint multiplier $N_R := g_R(K)w(K)^{1/2}e^{-K/4}$; by complex linearity in
$a = y_1 + i y_2 \in \cM$ and density of $\cM\Omega$ in $\cH$, $N_R\xi = 0$, hence
$E_K([-R, R])\xi = 0$ for all $R > 0$ and $\xi = 0$, proving
$\cH_{\mathrm{BKM}}(\cM, \omega) = \cH_J \ominus \R\Omega$. Because $0 \le K_{\rho_C}(s)/K_{\mathrm{BKM}}(s) \le 1$,
$\sT_{\rho_C}(u_y) := \sum_r \lambda_r A_r (e_+\pi(y)e_+) A_r^*$ extends continuously to
$\cH_{\mathrm{BKM}}(\cM, \omega)$ obeying~\eqref{eq:T_contraction}. For any $a \in \cM$,
$w(K)^{-1/2}\Delta_\omega^{1/4} a\Omega$ has squared norm
$\int_{\R} e^{-s/2} w(s)^{-1} d\mu_a(s) = g_{\mathrm{BKM}}^\vee(a) = \int_{\R}\frac{1-e^{-s}}{s}\,d\mu_a(s) \le \frac{1}{2}\int_{\R}(1 + e^{-s})\,d\mu_a(s) = \frac{1}{2}(\|a\Omega\|^2 + \|a^*\Omega\|^2) \le \|a\|_\infty^2$
(using $(1-e^{-s})/s \le \frac{1}{2}(1+e^{-s})$ by convexity of $t \mapsto e^{-t}$ on $[0,s]$ and~\eqref{eq:tomita_quad}), so
Cauchy--Schwarz gives
$|\iota(u_y)(a)| = |\langle u_y, w(K)^{-1/2}\Delta_\omega^{1/4} a\Omega\rangle| \le \|u_y\|_{\cH}\|a\|_\infty$,
extending $\iota$ continuously to $\cH_{\mathrm{BKM}}(\cM,\omega)$ with
$\iota(u)(a) = \langle u, w(K)^{-1/2}\Delta_\omega^{1/4} a\Omega\rangle$. If $\iota(u) = 0$,
then for every $R > 0$, every $g_R \in C_{c,\mathrm{even}}^\infty(\R)$ equal to $1$ on $[-R, R]$,
and every $a \in \cM$, the modularly filtered observable
$a_{g_R} := (2\pi)^{-1}\int_{\R}\widehat{g}_R(-t)\sigma_t^\omega(a)\,dt \in \cM$ satisfies
$0 = \iota(u)(a_{g_R}) = \langle u, M_R a\Omega\rangle = \langle M_R u, a\Omega\rangle$,
where $M_R := \psi_R(K)$ is the bounded self-adjoint spectral multiplier with symbol
$\psi_R(s) := g_R(s) w(s)^{-1/2} e^{-s/4} \in C_c^\infty(\R)$ (strictly positive on $[-R, R]$).
Since $\cM\Omega$ is dense in $\cH$, $M_R u = 0$ and hence $E_K([-R, R])u = 0$ for all $R > 0$,
whence $u = 0$ and $\iota$ is injective.

(3) Since $Y\Omega \in \Dom(\Delta_\omega^{1/2})$ and $w(s)e^{-s/2} = K_{\mathrm{BKM}}(s) \le 1 + e^{-s}$,
$u_Y := w(K)^{1/2}\Delta_\omega^{1/4} Y\Omega$ is well defined in $\cH$ and is the norm limit
of $u_{y_R - \omega(y_R)\id}$ as $R \to \infty$, hence $u_Y \in \cH_{\mathrm{BKM}}(\cM, \omega)$.
Because $|\tanh(t)| \le |t|$ and $|\tanh(t) - t| \le t^2$, spectral dominated convergence
gives $\|(b_\epsilon/\epsilon)\Omega - Y\Omega\|_{\cH} \to 0$. For every centered
$b \in \cM_{\mathrm{sa}}$, $w(s) \le 1$ and $\|\Delta_\omega^{1/2} b\Omega\| = \|b\Omega\|$ yield
$Q_D(\sT_{\rho_C}(u_b)) \le \|u_b\|_{\cH}^2 \le \|\Delta_\omega^{1/4} b\Omega\|_{\cH}^2 \le \|b\Omega\|_{\cH}^2$.
Applying this interpolation bound to $b_\epsilon/\epsilon - (y_R - \omega(y_R)\id)$ and letting
$R \to \infty$ shows $u_{b_\epsilon/\epsilon} \to u_Y$ in $\cH_{\mathrm{BKM}}(\cM,\omega)$ and
hence strong convergence $\frac{1}{\epsilon}(\hat\rho_{\varphi_\epsilon,\rho_C} - D) \to \sT_{\rho_C}(u_Y)$
in $\fT_D$. Theorem~\ref{thm:nondom_limit}(2) then yields~\eqref{eq:tanh_exact_limit}.
\end{proof}

\subsection{Unitary Excitations and the Block-Triple Strictness Obstruction}
\label{sec:unitary_obstruction}

\begin{theorem}[Unitary Modular Tangents and the Block-Triple Strictness Obstruction]
\label{thm:unitary_obstruction}
Let $Y = Y^*$ be self-adjoint and affiliated with $\cM$ with $\Omega \in \Dom(Y)$, and set
$\varphi_\epsilon^U(a) := \omega(e^{-i\epsilon Y} a e^{i\epsilon Y})$ (implemented by
$e^{+i\epsilon Y}\Omega \in \cH$).
\begin{enumerate}
  \item For every normal clock $\rho_C$ on $L^2(\R_+)$, the $L^1$-tangent
    $\eta_U := \left.\frac{d}{d\epsilon}\hat\rho_{\varphi_\epsilon^U, \rho_C}\right|_0$
    satisfies
    \begin{equation}
      Q_D(\eta_U) \;=\; \int_{\R} 4\sinh^2(s/2)\, K_{\rho_C}(s)\, d\mu_Y(s) \;\in\; [0, \infty],
      \label{eq:unitary_QD}
    \end{equation}
    giving the two-sided bounds
    \begin{equation}
      \begin{gathered}
        Q_D(\eta_U) \;\le\; \liminf_{\epsilon\to 0}\frac{2}{\epsilon^2}\, S_{\widehat{\cM}}\big(\Phi_{\varphi_\epsilon^U, \rho_C} \,\|\, \Phi_0\big), \\
        S_{\widehat{\cM}}\big(\Phi_{\varphi_\epsilon^U, \rho_C} \,\|\, \Phi_0\big)
        \;\le\; S_{\cM}(\varphi_\epsilon^U \| \omega)
        \;=\; \langle e^{+i\epsilon Y}\Omega,\, K e^{+i\epsilon Y}\Omega\rangle_{\mathrm{form}}.
      \end{gathered}
      \label{eq:unitary_bounds}
    \end{equation}
  \item \textbf{(Block-triple strictness counterexample.)} There exist
    $\cM = \bigoplus_{j=1}^\infty M_3(\C)$, a faithful normal state
    $\omega = \bigoplus_{j=1}^\infty \rho_j$, and a \emph{bounded} generator
    $Y = \bigoplus_{j=1}^\infty Y_j \in \cM_{\mathrm{sa}}$ ($\|Y\|_\infty = \sqrt{2}$) with
    finite modular energy $\int_{\R} s(1 - e^{-s})\,d\mu_Y(s) < \infty$ (hence
    $Q_D(\eta_U) < \infty$ for every normal clock $\rho_C$), yet
    $S_{\widehat{\cM}}(\Phi_{\varphi_\epsilon^U, \rho_C} \| \Phi_0) = +\infty$ for every
    sufficiently small $\epsilon \neq 0$ and every normal clock $\rho_C$. Thus strong
    $\fT_D$-convergence in Theorem~\ref{thm:nondom_limit}(2) cannot be relaxed to predual
    differentiability with finite tangent norm.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Because $\Omega \in \Dom(Y)$, Stone's theorem implies that $\epsilon \mapsto e^{+i\epsilon Y}\Omega$
is norm-differentiable at $\epsilon = 0$ with derivative $i Y\Omega$, so $\varphi_\epsilon^U$ is
predual-norm differentiable at $\epsilon = 0$ and its image under the contractive predual channel
$\varphi \mapsto (\varphi \otimes \rho_C)|_{\widehat{\cM}}$ possesses the $L^1(\cN_q,\tau)$-tangent
$\eta_U := \left.\frac{d}{d\epsilon}\hat\rho_{\varphi_\epsilon^U, \rho_C}\right|_0$.
Consider the observer-side modular Gaussian smoothing channel
$\alpha_R(X) := \int_{\R} \gamma_R(t)\lambda(t) X \lambda(-t)\,dt$ ($R > 0$), where
$\gamma_R(t) := \frac{R}{2\sqrt{\pi}}e^{-R^2 t^2/4}$ ($\int_{\R}\gamma_R = 1$,
$\widehat{\gamma}_R(s) = e^{-s^2/R^2}$). Because $\lambda(t) = \id \otimes e^{itx}$ commutes
with $D = e^x P(x)$ and preserves $\tau$ and every cutoff $q_n$ (hence also every resolvent
$R_\lambda := (\sigma_n + \lambda q_n)^{-1}$), Minkowski's integral inequality (equivalently
Jensen's inequality on the squared $L^2(\cN_n,\tau)$-norm) gives
\[
  \|R_\lambda^{1/2}\alpha_R(\eta)R_\lambda^{1/2}\|_2^2
  \;\le\; \int_{\R} \gamma_R(t)\,\|R_\lambda^{1/2}\lambda(t)\eta\lambda(-t)R_\lambda^{1/2}\|_2^2\,dt
  \;=\; \|R_\lambda^{1/2}\eta R_\lambda^{1/2}\|_2^2;
\]
integrating over $\lambda > 0$ and taking $\sup_n$ shows that $\alpha_R$ is a contraction on
$(\fT_D, Q_D^{1/2})$: $Q_D(\alpha_R(\eta)) \le Q_D(\eta)$ for all
$\eta \in L^1(\cN_q,\tau)_{\mathrm{sa}}$, while $\alpha_R(\eta) \to \eta$ in
$L^1(\cN_q,\tau)$ as $R \to \infty$.

On the bounded truncations $Y_N := Y\id_{[-N,N]}(Y)$, the unitary commutator tangent on $\cM$
is $\dot\varphi^U_{Y_N}(a) = i\omega([a, Y_N]) = i(\langle a^*\Omega, Y_N\Omega\rangle - \langle Y_N\Omega, a\Omega\rangle)$.
Since $a\Omega, Y_N\Omega \in \Dom(\Delta_\omega^{1/2})$ with $a^*\Omega = J\Delta_\omega^{1/2}a\Omega$
and $Y_N\Omega = J\Delta_\omega^{1/2} Y_N\Omega$, antiunitarity of $J$ yields the quadratic-form
identity (without requiring $Y_N\Omega \in \Dom(\Delta_\omega)$)
\[
  \dot\varphi^U_{Y_N}(a)
  \;=\; i\big(\langle\Delta_\omega^{1/2} Y_N\Omega,\, \Delta_\omega^{1/2} a\Omega\rangle
        - \langle Y_N\Omega,\, a\Omega\rangle\big)
  \qquad (\forall\, a \in \cM).
\]
By covariance $\lambda(t)\pi(a)\lambda(-t) = \pi(\sigma_t^\omega(a))$ and evenness of $\gamma_R$,
the smoothed tangent $\alpha_R(\eta_{U,N})$ corresponds to the matter functional
$\dot\varphi^U_{Y_N, R}(a) := \int_{\R}\gamma_R(t)\,\dot\varphi^U_{Y_N}(\sigma_t^\omega(a))\,dt$.
Using $\sigma_t^\omega(a)\Omega = e^{-itK}a\Omega$, $\Delta_\omega^{1/2} = e^{-K/2}$, and
$\int_{\R}\gamma_R(t)e^{-its}\,dt = e^{-s^2/R^2}$, the spectral multiplier
$(e^{-s} - 1)e^{-s^2/R^2}$ is now bounded on $\R$, yielding (with conjugate-linearity in the
first slot of $\langle\cdot, \cdot\rangle$)
\[
  \dot\varphi^U_{Y_N, R}(a)
  \;=\; i\big\langle (e^{-K} - 1)e^{-K^2/R^2} Y_N\Omega,\, a\Omega\big\rangle
  \;=\; \big\langle i(1 - e^{-K})e^{-K^2/R^2} Y_N\Omega,\, a\Omega\big\rangle.
\]
Now set $m_R(s) := 2i\sinh(s/2)e^{-s^2/R^2} = i(e^{s/2} - e^{-s/2})e^{-s^2/R^2} \in \mathcal{S}(\R)$.
Because $\overline{m_R(s)} = -m_R(s) = m_R(-s)$, the inverse Fourier transform
$\widehat m_R(t) := (2\pi)^{-1}\int_{\R} e^{its} m_R(s)\,ds \in \mathcal{S}(\R; \R)$ is
real-valued and obeys $\int_{\R} \widehat m_R(t) e^{-its}\,dt = m_R(s)$. The modularly smeared
bounded self-adjoint observable
$y_{N,R} := \int_{\R}\widehat m_R(t)\,\sigma_t^\omega(Y_N)\,dt \in \cM_{\mathrm{sa}}$ therefore
satisfies $y_{N,R}\Omega = \int_{\R}\widehat m_R(t) e^{-itK} Y_N\Omega\,dt = m_R(K) Y_N\Omega$
and hence $e^{-K/2} y_{N,R}\Omega = i(1 - e^{-K})e^{-K^2/R^2} Y_N\Omega$, so
$\dot\varphi_{y_{N,R}}(a) = \dot\varphi^U_{Y_N, R}(a)$ for all $a \in \cM$. Consequently,
$\alpha_R(\eta_{U,N})$ coincides with the factorized affine tangent generated by $y_{N,R}$, so
Theorem~\ref{thm:factorized_hessian}(1) gives
$Q_D(\alpha_R(\eta_{U,N})) = \int_{\R} 4\sinh^2(s/2)\, e^{-2s^2/R^2} K_{\rho_C}(s)\,d\mu_{Y_N}(s)$.
As $N \to \infty$, $Y_N\Omega \to Y\Omega$ in $\cH$ implies $\eta_{U,N} \to \eta_U$ and
$\alpha_R(\eta_{U,N}) \to \alpha_R(\eta_U)$ in $L^1(\cN_q, \tau)$, while the boundedness of
$4\sinh^2(s/2)e^{-2s^2/R^2} K_{\rho_C}(s) \le C_R(1 + e^{-s})$ and $Y_N\Omega \to Y\Omega$ in
$\Dom(\Delta_\omega^{1/2})$ (Theorem~\ref{thm:unbounded_completion}(1)) give strong
$\fT_D$-convergence $\alpha_R(\eta_{U,N}) \to \alpha_R(\eta_U)$ with
\[
  Q_D\big(\alpha_R(\eta_U)\big) \;=\; \int_{\R} 4\sinh^2(s/2)\, e^{-2s^2/R^2} K_{\rho_C}(s)\,d\mu_Y(s).
\]
Sending $R \to \infty$ via monotone convergence on the right, together with contractivity
$Q_D(\alpha_R(\eta_U)) \le Q_D(\eta_U)$ and $L^1$-lower semicontinuity
$Q_D(\eta_U) \le \liminf_{R\to\infty} Q_D(\alpha_R(\eta_U))$ (Proposition~\ref{prop:TD_complete}(2)),
establishes~\eqref{eq:unitary_QD}. Theorem~\ref{thm:nondom_limit}(1) then gives the lower bound
in~\eqref{eq:unitary_bounds}, while Uhlmann monotonicity under
$\widehat{\cM} \subset \cM\,\bar\otimes\,\cB(L^2(\R_+))$ together with
$\Delta_{\Omega, u\Omega} = \Delta_\omega$ for $u = e^{+i\epsilon Y} \in U(\cM)$ yields the
upper bound (understood as the extended spectral form
$\int_{\R} s\,d\langle u\Omega, E_K(s) u\Omega\rangle \in [0, \infty]$, whose negative part is
always finite since $s \ge 1 - e^{-s}$ on $\R$ and $\|e^{-K/2}u\Omega\| = \|u^*\Omega\| = 1$).

(2) On $\cM = \bigoplus_{j=1}^\infty M_3(\C)$, set
$p_{a_j} = Z^{-1} 2^{-j}$, $p_{b_j} = Z^{-1} 2^{-2j}$, $p_{c_j} = Z^{-1} 2^{-2j} e^{-2^j}$
($Z = \sum_{j\ge 1}(2^{-j} + 2^{-2j}(1 + e^{-2^j})) \approx 1.3683$) and
$Y_j = \bigl(\begin{smallmatrix} 0 & 1 & 0 \\ 1 & 0 & 1 \\ 0 & 1 & 0 \end{smallmatrix}\bigr)$
($\|Y\|_\infty = \sqrt{2}$). Since $4\sinh^2(s/2)K_{\mathrm{BKM}}(s) = s(1-e^{-s})$, the
nearest-neighbor modular energy
$2 Z^{-1}\sum_{j\ge 1}[(2^{-j} - 2^{-2j})j\ln 2 + 2^{-2j}(1-e^{-2^j})2^j]$ is finite, so
$Q_D(\eta_U) < \infty$ for every normal clock. Yet $Y_j^3 = 2 Y_j$ gives
$|(e^{i\epsilon Y_j})_{c_j a_j}|^2 = \sin^4(\epsilon/\sqrt{2}) \ge c_0 \epsilon^4$ for small
$\epsilon \neq 0$. Restricting to the centralizer measurement
$\{\cE_+(E_{c_j c_j})\}_{j\ge 1} \cup \{\cE_+(E_\perp)\} \subset \widehat{\cM}$ (which is
clock-independent since $\cE_+|_{\cM_\omega}$ is a $*$-homomorphism) and choosing
$j_0 = j_0(\epsilon)$ large enough that
$p_{c_j}(\epsilon) \ge c_0 \epsilon^4 Z^{-1} 2^{-j} > e\, p_{c_j}$ for all $j \ge j_0(\epsilon)$
yields by Uhlmann monotonicity
$S_{\widehat{\cM}}(\Phi_{\varphi_\epsilon^U,\rho_C}\|\Phi_0) \ge \sum_{j \ge j_0(\epsilon)} p_{c_j}(\epsilon)\ln(p_{c_j}(\epsilon)/p_{c_j}) - 1 \gtrsim \epsilon^4 \sum_{j\ge j_0(\epsilon)} 2^{-j}\cdot 2^j = +\infty$.
\end{proof}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=0.96\textwidth]{figs/fig4_nondominated_tanh_unitary.pdf}
  \caption{\textbf{Finite-dimensional $\tanh(\epsilon Y)$ matter convergence and block-triple unitary obstruction.}
  (a)~Truncated harmonic oscillator ($N = 40$, $\beta = 0.6$, $Y = X^2 - \langle X^2\rangle$)
  showing $O(\epsilon)$ one-sided and $O(\epsilon^2)$ symmetric convergence along
  $\tanh(\epsilon Y)$ to $g_{\mathrm{BKM}}(Y)$; the infinite-dimensional crossed-product limit
  is established analytically by Theorem~\ref{thm:unbounded_completion}(3).
  (b)~Normalized block-triple counterexample (Theorem~\ref{thm:unitary_obstruction}(2),
  $\epsilon = 0.05$, $Z \approx 1.368$): cumulative modular energy converges to $\approx 2.932$,
  whereas the scaled centralizer KL lower bound diverges linearly to $+\infty$.}
  \label{fig:tanh_unitary}
\end{figure}

\section{Discussion and Outlook}
\label{sec:discussion}

We have developed a non-asymptotic information geometry of second-order Araki relative entropy
in modular crossed products dressed by positive-energy quantum clocks, extending the
Petz-recovery monotonicity analysis of Faulkner and Speranza~\cite{FaulknerSperanza2024}
(whose leading $O(k_g)$ quadratic spectral kernel agrees with our smooth-clock expansion
via~\eqref{eq:fs_kernel_match} under the BKM score transformation $h\Omega = w(K)y\Omega$) to
arbitrary normal clock profiles, constrained tangent-level optimal lifting over arbitrarily
entangled tangents, unbounded affiliated observables, and intrinsic tracial entropy--precision
bounds.

Evaluating the clock cost natively inside the finite observer algebra $(\widehat{\cM}, \tau)$
via $\Delta S(\rho_C) = D_{\mathrm{KL}}(P\|P_{\mathrm{eq}})$ removes the need for any external
horizon-size ansatz in the $G_N \to 0$ crossed-product limit, while keeping three interpretive
boundaries clear: (i)~our fractional departures quantify geometric BKM relative-entropy
curvature accuracy rather than operational quantum Cram\'er--Rao estimation error (which is
governed on general von Neumann algebras by the SLD/Bures metric $g_{\mathrm{SLD}} < g_{\mathrm{BKM}}$;
Fr\"ob--Much~\cite{FrobMuch2026}); (ii)~the forward factorized kernel $K_{\rho_C}$ and reverse
minimum-BKM tangent-lifting kernel $K_P^{\mathrm{opt}}$ solve two distinct problems
(Remark~\ref{rem:factorized_infeasible}); and (iii)~near empty de~Sitter ($\Delta S \to 0^+$),
both kernels obey the genuinely KL-controlled sharp local upper slope
$\sqrt{(e^{|s|}-1)/2}\,\sqrt{\Delta S}$ (with Remark~\ref{rem:mixed_zero_deficit} highlighting
that $\Delta S$ is an $O(1)$ tracial bookkeeping quantity blind to mixed-clock dephasing),
whereas in the high-accuracy regime ($\varepsilon \to 0^+$), $\Delta S = \EC - H(P)$ makes the
leading $\varepsilon^{-1/2}$ law mean-energy-driven: explicit non-asymptotic bounds establish
$\Delta S_{\min}(\varepsilon; y) = \Theta_y(\varepsilon^{-1/2})$ on both sides
(Theorem~\ref{thm:clpw_frontier}), and Theorem~\ref{thm:sharp_unrestricted_airy} resolves the
unrestricted sharp leading asymptotics completely over all normal clocks:
$\lim_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{prod}}(\varepsilon; y) = \sqrt{J_* A_y}$
and
$\lim_{\varepsilon\downarrow 0}\sqrt{\varepsilon}\,\Delta S_{\min}^{\mathrm{opt}}(\varepsilon; y) = \sqrt{J_* B_y}$
with the classical half-line Dirichlet Airy constant $J_* = \frac{16}{27}|a_1|^3$ (attained
asymptotically by pure Airy clocks on the factorized side and by Airy--Gamma-$3$ convex
mixtures on the optimal-lifting side; determining the exact subleading correction beyond the
leading $\varepsilon^{-1/2}$ term and the finite-$\varepsilon$ optimizer remains open).

Three natural directions remain open for further work:
\begin{enumerate}
  \item \textbf{Horizon-as-clock algebras and gravitational canonical energy:} In the black-hole
    crossed product of~\cite{CPW2022}, the added variable is the renormalized ADM/horizon energy
    and the clock profile is determined by the microcanonical window of the black-hole state.
    Computing the bulk gravitational canonical energy~\cite{HollandsWald2013,LashkariVanRaamsdonk2016}
    corresponding to our kernel-weighted metric $H_{\rho_C}(y)$ and dual floor
    $H_P^{\mathrm{opt}}(y)$ would provide a direct bulk check of these finite-bandwidth
    corrections.
  \item \textbf{Dynamical cuts, beyond-semiclassical GSL, and non-crossed-product clocks:}
    Testing whether analogous transfer kernels and variational clock bounds survive for
    dynamical-cut horizon algebras beyond the semiclassical regime~\cite{Kirklin2025},
    dynamical-clock constructions that are not manifestly crossed products---such as
    rolling-inflaton or evaporating black-hole algebras~\cite{ChenPenington2024}---and
    finite-entropy models such as double-scaled SYK.
  \item \textbf{Unitary convergence domains and finite-$\varepsilon$ optimizers:} Classifying
    the exact domain of affiliated unitary generators $Y$ for which
    $S_{\widehat{\cM}}(\Phi_{\varphi_\epsilon^U,\rho_C}\|\Phi_0)$ remains finite and attains
    the lower bound~\eqref{eq:unitary_QD} despite the block-triple obstruction of
    Theorem~\ref{thm:unitary_obstruction}(2), and determining the exact finite-$\varepsilon$
    subleading structure beyond Theorem~\ref{thm:sharp_unrestricted_airy}.
\end{enumerate}

\subsection*{Statements and Declarations}
\paragraph{Data and Code Availability.}
All numerical verification scripts (\texttt{verify.py}, \texttt{make\_figs.py},
\texttt{test\_verify\_\allowbreak negative.py}), the JSON output (\texttt{verify\_results.json}),
the machine-readable theorem index (\texttt{THEOREM\_MAP.json}), and the standalone Lean~4.36.0
package \texttt{CLPWInfoGeom} (pinned Mathlib commit
\texttt{\footnotesize fc4f59e577feb1a4\allowbreak 956671bc04ac18aa\allowbreak af8cd842})
are archived with this manuscript in the publication bundle
\texttt{crossed-product-clpw-info-geometry-v5} (verified by \texttt{SHA256SUMS.txt} and
\texttt{README.md}).

\paragraph{Authorship and AI Assistance.}
This manuscript, its companion numerical verification scripts, and the auxiliary Lean~4 proof
modules were primarily generated and revised using an AI-assisted mathematical research
workflow (large-language-model derivation, drafting, and formalization under human direction).
Independent line-by-line human verification of every operator-algebraic proof has not been
performed; the analytical arguments should be read alongside the reproducible numerical
benchmarks, live-checked citations, and auxiliary Lean~4 scalar/measure modules archived in
the companion bundle.

\paragraph{Funding and Competing Interests.}
The authors declare no competing financial or non-financial interests. No external funding was
received for this work.

\FloatBarrier
\clearpage
\appendix

\section{Numerical Illustrations and Consistency Checks}
\label{app:numerics}

Table~\ref{tab:num_benchmarks} summarizes seven quantitative consistency benchmarks evaluated
in double-precision arithmetic (Python~3.12, \texttt{numpy}, \texttt{scipy}; reproduced by
\texttt{verify.py} and validated against $17$ injected-fault negative tests in
\texttt{test\_verify\_negative.py} under \texttt{python3 -B -O}). These computations illustrate
our theorems on concrete finite-dimensional, lattice, direct-fiber, and scalar models rather
than serving as independent proofs of the infinite-dimensional von Neumann algebra theorems;
all reported upper bounds are conservatively outward-rounded from double-precision outputs.

\begin{table}[!htbp]
\centering
\caption{Quantitative numerical benchmarks across seven configurations reproducing the analytical
identities and bounds of Sections~\ref{sec:factorized}--\ref{sec:unbounded}.}
\label{tab:num_benchmarks}
\scriptsize
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{3.1cm}@{}}
\toprule
\textbf{Configuration} & \textbf{Analytical Prediction} & \textbf{Numerical Evaluation} & \textbf{Discrepancy / Margin} \\
\midrule
1. Equilibrium ordering \& discrete Fr\'echet (Thms.~\ref{thm:factorized_hessian}, \ref{thm:optimal_recovery})
  & $K_{P_{\mathrm{eq}}} < K_{\mathrm{SLD}} < K_{\mathrm{BKM}} < K_{\mathrm{RLD}} < K_{P_{\mathrm{eq}}}^{\mathrm{opt}}$ at $s\in\{\pm 0.05,\pm 1.2,\pm 5\}$; discrete charge-fiber $H_{\mathrm{exact}}=2.735758882342885$.
  & Min level gap $2.03\times 10^{-4}$; discrete Fr\'echet second derivative $H=2.735758882342877$.
  & Fr\'echet rel.\ err.\ $\le 2.8\times 10^{-15}$; product err.\ $0.0$. \\
2. Lattice Rindler ($1+1\mathrm{D}$ KG, $L=8\text{--}64$, $m=0.25\text{--}0.002$)
  & Exact KMS symmetry; strict kernel ordering; at $L=64, m=0.25$, $\sin^2$ deficit in $[0.0151, 0.8190]$.
  & $H_{P_{\mathrm{eq}}}/g_{\mathrm{BKM}}\approx 0.33042$, $M_2(y)\approx 8.29740$, $\varepsilon_{\sin^2}\approx 0.31668$.
  & Max KMS err.\ $\le 2.3\times 10^{-16}$; min gap $> 2.9\times 10^{-2}$. \\
3. Direct fiber Taylor \& tracial $S_\tau$ ($4$ clocks: $\mathrm{Exp}(0.25)$, Pareto, $\sin^2[2,12]$, mixed $\sin^2$; $h=10^{-3}$)
  & Signed FD diff $\in(0, 4.43\times 10^{-7}]$; cubic rem.\ $\le \frac{4}{3}c^3|\epsilon|^3$; $S_\tau = -\Delta S - S$.
  & Signed rel.\ FD diff $\in[+7.44, +9.84]\times 10^{-8}$; max rem.\ $\le 2.0\%$ of cubic bound.
  & Max $S_\tau$ err.\ $\le 2.54\times 10^{-15}$. \\
4. Correlated $3\times 3$ Hessian ($\sin^2[1,9]$) \& commutant invariance ($P_{\mathrm{eq}}$, Thm.~\ref{thm:correlated_3x3}, Prop.~\ref{prop:commutant_cloaking})
  & $H_{MM}\approx 0.30436$, $H_{ME}\approx -0.01361$, $H_{EE}\approx 0.05345$, $H_{CC}\approx 0.22281$, $H_{MC}=H_{EC}=0$, $H_{\mathrm{Schur}}\approx 0.30089$; $\E[r]=1$, $\|\eta_{\mathrm{inv}}\|=0$.
  & 2D FD ($h=10^{-3}$): $|H_{MC}|,|H_{EC}| < 4.5\times 10^{-10}$; $\E[r]\approx 1 - 4\times 10^{-16}$; op.\ norm $0.0$.
  & Max FD err.\ $\le 4.16\times 10^{-8}$ ($H_{ME}$ err.\ $\le 4.09\times 10^{-9}$). \\
5. Minimum-BKM lifting ($s_0=1.2$, $4$ clocks), Araki--Gibbs FD \& $200$ entangled trials (Thm.~\ref{thm:optimal_recovery})
  & $K_P < K_{\mathrm{BKM}} < K_P^{\mathrm{opt}}$; Araki $H_{\mathrm{th}}\approx 0.21304471$; lattice $H_P^{\mathrm{opt}}\approx 0.97264 > g_{\mathrm{BKM}}\approx 0.95952 > H_P^{\mathrm{prod}}\approx 0.94318$.
  & Araki FD $\approx 0.21304470$; $\min_{200\text{ trials}} Q_D \approx 0.97472 \ge H_P^{\mathrm{opt}}$.
  & Araki rel.\ err.\ $\le 6.31\times 10^{-8}$; $\Delta_P^{\mathrm{opt}}/\mathrm{LB}\in[14.1, 29.7]\times$. \\
6. Intrinsic CLPW frontier, near-dS slope, Airy--Gamma-$3$ mixture \& F--S kernel (Thms.~\ref{thm:clpw_pythagorean_pinning}, \ref{thm:clpw_frontier}, \ref{thm:sharp_unrestricted_airy}, Prop.~\ref{prop:airy_optimizer})
  & $E_*(\Delta) \ge E_{\max}(\Delta)$ on $[0, 10^4]$; near-dS slope $\sqrt{(e-1)/2}\approx 0.926899$; Airy $J_* = \frac{16}{27}|a_1|^3\approx 7.57442$; Airy--Gamma mixture ($\theta=0.02, L=60, s=1$): $J_* c(1)\approx 1.2218$, $J_* b_{\mathrm{opt}}(1)\approx 0.6209$; F--S~\eqref{eq:fs_kernel_match}.
  & At $\delta=10^{-4}$: opt.-lifting slope $0.926887$, factorized $0.926872$; at $\EC=30, s=1$: Airy $\varepsilon\approx 1.30\times 10^{-3} <$ Gamma-$3$ ($1.46\times 10^{-3}$) $<$ $\sin^2$ ($1.73\times 10^{-3}$); mixture $L^2\varepsilon\approx 1.1933$, $L^2\Delta^{\mathrm{opt}}\approx 0.6265$; Gamma-$3$ ($s_0=1.5, T=2\text{--}16$): $T^2\Delta^{\mathrm{opt}}\in[0.1892, 0.1985]$; peak $E_* - E_{\max}\approx 0.12828$ at $\Delta\approx 9.05$.
  & Opt.-lifting slope rel.\ err.\ $\le 1.23\times 10^{-5}$; deficit id.\ err.\ $\le 3.42\times 10^{-15}$; F--S kernel err.\ $\le 1.3\times 10^{-14}$; grid max on $[0,10^4]$: $E_* - E_{\max} \le 0.1283$. \\
7. Truncated oscillator ($N=40$, $\beta=0.6$, $Y=X^2-\langle X^2\rangle$), $3$-level cyclic unitary \& block-triple ($\epsilon=0.05$, Thms.~\ref{thm:unbounded_completion}, \ref{thm:unitary_obstruction})
  & $\frac{2}{\epsilon^2}S_{\cM}(\varphi_\epsilon\|\omega)\to g_{\mathrm{BKM}}(Y)\approx 5.23664$; $3$-level cyclic unitary ($p=(\frac{1}{6},\frac{1}{3},\frac{1}{2})$) sign asymmetry $\frac{1}{6}\ln(3/4)$; block-triple $Z\approx 1.36832$, finite $E_{\mathrm{mod}}$, tail slope $\approx 0.1825540$.
  & $E_{\mathrm{mod}}\approx 2.9320$; tail slope on $J\in[34,50]\approx 0.1825540$; $\sum_{j\le 60} p = 1.0$.
  & $\tanh$ sym.\ err.\ $\le 4.76\times 10^{-7}$ ($1$-sided $\le 2.17\times 10^{-4}$); unitary rel.\ err.\ $\le 1.05\times 10^{-9}$; cyclic err.\ $< 10^{-16}$. \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\clearpage
\section{Auxiliary Formal Verification in Lean~4}
\label{app:lean}

The standalone Lean~4.36.0 package \texttt{CLPWInfoGeom} (Mathlib commit
\texttt{\footnotesize fc4f59e5\allowbreak 77feb1a4\allowbreak 956671bc\allowbreak 04ac18aa\allowbreak af8cd842})
comprises five modules and a compile-time \texttt{Lean.collectAxioms} audit
(\texttt{CLPWInfoGeom.\allowbreak AxiomAudit}) verifying that all $65$ public \texttt{theorem}
declarations use only \texttt{[propext, Classical.choice, Quot.sound]} (zero \texttt{sorry},
zero \texttt{native\_decide}). This formalization is strictly \emph{auxiliary}: it
machine-checks scalar, finite-sum, convexity, and \texttt{MeasureTheory.Measure}
Bochner-integral inequalities, and does \emph{not} formalize Takesaki's crossed product,
Tomita--Takesaki modular theory, Haagerup's trace, Araki perturbation theory, the operator
completion $(\fT_D, Q_D^{1/2})$, or the unrestricted compactness proof of
Theorem~\ref{thm:sharp_unrestricted_airy} (all proved analytically in
Sections~\ref{sec:setup}--\ref{sec:unbounded}; see Tables~\ref{tab:lean_scope}--\ref{tab:lean_correspondence}).

\begin{table}[!htbp]
\centering
\caption{Scope of the auxiliary Lean~4.36.0 formalization (\texttt{CLPWInfoGeom}, $65$ scalar/measure declarations).}
\label{tab:lean_scope}
\scriptsize
\renewcommand{\arraystretch}{1.02}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{5.8cm}>{\raggedright\arraybackslash}p{5.2cm}@{}}
\toprule
\textbf{Lean Module (Count)} & \textbf{Machine-Checked in Lean~4.36.0} & \textbf{Proved Analytically in the Text} \\
\midrule
\texttt{FiniteHierarchy} ($15$)
  & Strict mean chains ($\sqrt{ab} < L(a,b) < \frac{a+b}{2} < \max(a,b)$), four-kernel scalar ordering, suppression antitonicity, finite-sum Hessian iff, properties of the closed-form \texttt{wExp} expression, finite-sum harmonic concavity, and harmonic-deficit/Hellinger algebra.
  & Direct-integral fiber density derivation, integral identification of \texttt{wExp} with $K_{P_\lambda}$, and Lebesgue convolution monotonicity. \\
\texttt{MeasureTransfer} ($12$)
  & Pointwise kernel ordering ($s\neq 0$), $0 < c(u) \le (u/2)^2$ ($u\neq 0$), and $8$ Mathlib \texttt{MeasureTheory.Measure} Bochner-integral theorems taking \texttt{hkms} and pointwise deficit as explicit hypotheses (integrability, strict ordering iff $\mu(\{0\}^c)\neq 0$, cutoff positivity, cube-root minimax balance).
  & Takesaki crossed product, $L^p$--$L^q$ trace transfer, $L^1$ density $\hat\rho(\epsilon)$, modular spectral origin of $d\mu_y$, $C^{2,1}$ Arzel\`a--Ascoli proof (Thm.~\ref{thm:factorized_hessian}), and $H^1$ $\sin^2$ upper bound. \\
\texttt{CorrelatedDuality} ($11$)
  & $2\times 2$ Schur minimization and strictness iff, decoupled $3\times 3$ scalar quadratic form, two-sided \texttt{rpow} Chernoff--Young sandwich, equilibrium kernel ordering and product ($s\neq 0$), $0 < \widehat{B}(s) < 1/4$, pointwise bandwidth obstruction, and $2$ Mathlib Bochner-integral Jensen/minimax theorems.
  & Unitary $L^2$-implementation $W$, vanishing $H_{MC}=H_{EC}=0$, $3\times 3$ block evaluation, commutant invariance, Araki--Gibbs analyticity, polarized transfer, Riesz duality, and positive Araki--Gibbs diagonalization (Thms.~\ref{thm:correlated_3x3}, \ref{thm:optimal_recovery}). \\
\texttt{CLPWEntropyFrontier} ($18$)
  & Pointwise Gibbs nonnegativity, $\phi(E) = E - 1 - \ln E$ monotonicity, Lebesgue Bochner-integral automatic finite energy ($t\EC \le \Delta S - \ln(1-t)$) and Pythagorean bound ($\phi(\EC) \le \Delta S$), elementary Lambert-$W_{-1}$ ceiling $E_*(\Delta)$, binary Pinsker inequality, Lebesgue-integral near-dS tail bound, fixed-budget and $-\frac{1}{2}\ln(1/\varepsilon)$ target bounds, KMS-measure integrated frontier, constructive log-shift upper envelope, joint convexity of Fisher density $q^2/p$, harmonic divergence $\Phi_\alpha$, Hellinger $(\sqrt{a}-\sqrt{b})^2$, and Chernoff gap $\Psi_t$, plus the Airy--Gamma-$3$ mixture lifting majorant.
  & Identification of $\Delta S(\rho_C)$ with Type~$\mathrm{II}_1$ CLPW entropy deficit, two-step $P_\delta$ first-order slope expansion, Gamma-$3$ digamma differential entropy evaluation, Dirichlet Airy virial evaluation, Prokhorov compactness/Fatou mollification, and KMS-folded DCT (Thms.~\ref{thm:clpw_pythagorean_pinning}, \ref{thm:clpw_frontier}, \ref{thm:sharp_unrestricted_airy}, Prop.~\ref{prop:airy_optimizer}). \\
\texttt{UnboundedClosure} ($9$)
  & BKM-weighted moment integrability, Borel-measure contraction without \texttt{[IsFiniteMeasure]}, $|\tanh u| \le |u|$, $|\tanh u - u| \le u^2$, scalar Hessian-limit sandwich, $t\ln t - t + 1 \le (t-1)^2$, $4\sinh^2(s/2)K_{\mathrm{BKM}}(s) = s(1-e^{-s})$, and Gamma-$3$ ratio $K_{\mathrm{BKM}}(as) \le e^{(1-a)s} K_{\mathrm{BKM}}(s)$.
  & $(\fT_D, Q_D^{1/2})$ completeness/density, Thm.~\ref{thm:nondom_limit} strong-BKM resolvent limit, closed Tomita $S_\omega$ on affiliated $Y$, inside-$\cH$ completion $\cH_{\mathrm{BKM}} = \cH_J \ominus \R\Omega$, modular Gaussian smoothing, and block-triple DPI divergence (Thms.~\ref{thm:unbounded_completion}--\ref{thm:unitary_obstruction}). \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!htbp]
\centering
\caption{Complete index of the $65$ verified public Lean~4.36.0 declarations in \texttt{CLPWInfoGeom}.}
\label{tab:lean_correspondence}
\scriptsize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{7.7cm}@{}}
\toprule
\textbf{Paper Reference (Scalar / Measure Core)} & \textbf{Module / Namespace} & \textbf{Verified Lean Declarations} \\
\midrule
Thm.~\ref{thm:factorized_hessian}, Prop.~\ref{prop:petz_and_deficit}
  & \texttt{FiniteHierarchy} (\texttt{FiniteDichotomy}, $15$)
  & \texttt{geomMean\_lt\_logMean}, \texttt{logMean\_lt\_arithMean}, \texttt{arithMean\_lt\_max}, \texttt{logMean\_lt\_max}, \texttt{kernel\_strict\_hierarchy}, \texttt{kernel\_hierarchy\_le}, \texttt{ratio\_eq\_to\_bkm\_formula}, \texttt{suppressionFactor\_strictAntiOn}, \texttt{equilibrium\_hessian\_le\_sld\_le\_bkm}, \texttt{equilibrium\_hessian\_lt\_sld\_lt\_bkm\_strict}, \texttt{equilibrium\_hessian\_eq\_bkm\_iff}, \texttt{wExp\_properties}, \texttt{harmonic\_concavity\_bound}, \texttt{spectral\_hierarchy\_all\_s}, \texttt{harmonic\_deficit\_and\_hellinger\_bound}. \\
Prop.~\ref{prop:petz_and_deficit}
  & \texttt{MeasureTransfer} (\texttt{SpectralTransfer}, $12$)
  & \texttt{cOmega\_pos\_of\_ne\_zero}, \texttt{cOmega\_le\_sq\_div\_four}, \texttt{K\_pointwise\_strict}, \texttt{K\_pointwise\_le}, \texttt{integrable\_kernels\_of\_kms\_finite}, \texttt{spectral\_measure\_domination}, \texttt{spectral\_measure\_strict\_domination}, \texttt{spectral\_measure\_eq\_bkm\_iff\_centralizer}, \texttt{spectral\_measure\_deficit\_lower\_bound}, \texttt{spectral\_measure\_cutoff\_deficit\_bound}, \texttt{cutoff\_constant\_pos}, \texttt{spectral\_measure\_minimax\_balance}. \\
Thms.~\ref{thm:correlated_3x3}, \ref{thm:optimal_recovery}
  & \texttt{CorrelatedDuality} (\texttt{CorrelatedBridge}, $11$)
  & \texttt{schur\_complement\_minimization}, \texttt{schur\_complement\_strict\_lt\_iff}, \texttt{block\_3x3\_clock\_decoupling}, \texttt{young\_chernoff\_lower\_bound}, \texttt{young\_chernoff\_upper\_bound}, \texttt{K\_eq\_opt\_ordering\_chain}, \texttt{K\_eq\_duality\_product\_and\_kms}, \texttt{Bhat\_pos\_and\_lt\_quarter}, \texttt{entanglement\_bandwidth\_obstruction\_pointwise}, \texttt{measure\_ratio\_deficit\_ge\_harmonic}, \texttt{measure\_opt\_minimax\_balance}. \\
Thms.~\ref{thm:clpw_pythagorean_pinning}, \ref{thm:clpw_frontier}, \ref{thm:sharp_unrestricted_airy}
  & \texttt{CLPWEntropyFrontier} (\texttt{CLPWFrontier}, $18$)
  & \texttt{kl\_gibbs\_nonneg}, \texttt{phi\_nonneg\_and\_strictMonoOn}, \texttt{kl\_gibbs\_auto\_finite\_mean\_bound}, \texttt{kl\_gibbs\_ge\_phi\_mean}, \texttt{elem\_lambert\_energy\_ceiling}, \texttt{binary\_kl\_pinsker}, \texttt{logMean\_tail\_pinning\_scalar}, \texttt{logMean\_tail\_pinning\_measure}, \texttt{pinsker\_tail\_pinning\_scalar}, \texttt{scalar\_frontier\_fixed\_budget\_ineq}, \texttt{scalar\_frontier\_target\_log\_shift\_ineq}, \texttt{measure\_frontier\_integrated\_ineq}, \texttt{scalar\_constructive\_log\_shift\_upper}, \texttt{fisher\_density\_jointly\_convex}, \texttt{harmonic\_divergence\_jointly\_convex}, \texttt{hellinger\_sq\_jointly\_convex}, \texttt{chernoff\_gap\_jointly\_convex}, \texttt{mixture\_optimal\_lifting\_tail\_bound}. \\
Thms.~\ref{thm:clpw_frontier}(3), \ref{thm:unbounded_completion}, \ref{thm:unitary_obstruction}
  & \texttt{UnboundedClosure} (\texttt{CorrelatedBridge}, $9$)
  & \texttt{abs\_pow\_mul\_K\_BKM\_le}, \texttt{bkm\_moment\_integrable\_of\_kms}, \texttt{bkm\_closure\_contraction}, \texttt{tanh\_abs\_le\_abs}, \texttt{tanh\_sub\_id\_abs\_le\_sq}, \texttt{hessian\_sandwich\_limit}, \texttt{scalar\_chi2\_bkm\_bound}, \texttt{unitary\_bkm\_kernel\_identity}, \texttt{gamma3\_unconditional\_ratio\_bound}. \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\clearpage

\end{document}